\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.22in,textheight=9.02in,centering,
  headheight=15pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{fancyhdr}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{enumitem}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172F4A}
\definecolor{sea}{HTML}{006A68}
\definecolor{sand}{HTML}{A2471E}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
  pdftitle={A Tight Θ(√p) Gap for Fixed-Split Parallel Quantum Composition},
  pdfauthor={Qian Peng and Peiwei Wu},pdfsubject={Quantum query complexity}}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\OR}{\mathsf{OR}}
\newcommand{\PAR}{\mathsf{PARITY}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\id}{\mathbf 1}
\newcommand{\adv}{\mathcal A}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\ii}{\mathrm i}
\newcommand{\eps}{\varepsilon}
\newcommand{\secref}[1]{Section~\ref{#1}}

\title{\bfseries A Tight $\Theta(\sqrt p)$ Gap for Fixed-Split\\Parallel Quantum Composition}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 24, 2026; expanded December 25, 2026}

\begin{document}
\maketitle
\begin{abstract}
At width $p$, the supremum of the ratio of fixed-split cost to
bounded-error quantum query depth for nonconstant total Boolean block
compositions is $\Theta(\sqrt p)$. A fixed split minimizes $Q_q(f)Q_{\ceil{p/q}}(g)$ over integers $1\le q\le p$,
where $Q_s$ counts rounds of at most $s$ simultaneous bit queries.
We prove $Q_p(f\circ g)\le C S_p$ even with promises, where $S_p$
is this minimum and $C$ is absolute. This answers the parallel composition
question of Carolan, Gilani and Vempati.

Two outer functions of equal arity, each depending on every variable,
have identical integer depths at all widths through $p$. Composing them
with the same $g$ of bounded $Q_p(g)$ gives depths differing by a factor $\Theta(\sqrt p)$. For a fixed nonconstant total inner function $g$ on at most $p$ bits, the worst factor over total outer
functions is $\Theta(Q_a(g))$ at $a=Q_1(g)$. For inner OR of any length $m$ it is
$\Theta(\min\{m,p\}^{1/4})$. With at most $p$ inner bits and
deterministic cost $D_1(g)\le K Q_1(g)$ for fixed $K\ge32$, the sharp
quantum gap is $\Theta(\sqrt{p/\log(2p)})$. The sharp deterministic gap with
$D_p(g)=1$ is $\Theta(\sqrt p/\log(2p))$.
\end{abstract}

\section{Introduction}\label{sec:intro}
Suppose that each input bit of a function $f$ is itself the answer to a
fresh instance of a function $g$. The optimal sequential quantum
algorithm pays, up to constants, the product of the two query
complexities \cite{Rei,LMRSS}. With $p$ queries available in one round,
it can work on many instances of $g$ at once, or spend the entire round
on one instance. How much can it lose by choosing the division once
at the outset?

Let $Q_s(u)$ be the least number of rounds of at most $s$ simultaneous
bit queries that suffice to compute $u$ with error at most $1/3$ on
every legal input. Write $D_s(u)$ for its deterministic counterpart.
We count worst-case query rounds, with no charge for input-independent
operations. An algorithm of depth $T$ has at most $sT$ query slots.
The results impose no uniform time or space bound on local computation.
For composition on disjoint blocks put
\begin{equation}\label{eq:ST}
 S_p(f,g)=\min_{1\le q\le p}Q_q(f)\,Q_{\ceil{p/q}}(g),
 \qquad T_p(f,g)=Q_p(f\circ g).
\end{equation}
The minimum is over integers. The ceiling allows $q\ceil{p/q}$ slots,
which fit in two rounds of width $p$. The definition is a numerical
comparison. A lower bound on $S_p$ need not be a lower bound on an
algorithm whose allocation changes according to a predetermined schedule.

Carolan, Gilani and Vempati ask whether $T_p=\Theta(S_p)$ for Boolean
functions under \emph{Parallel composition theorem} in their ITCS
paper \cite[\S3, p.~31:12]{CGV} and in \S1.2 of its full text.
We prove the upper direction without a logarithmic loss and determine
the largest failure of the converse. Their separate Conjecture~7
concerns deterministic simulation with polynomial overhead in both
width and depth. Our results do not resolve it.

\subsection{Results and the source of the gap}
Throughout, functions in ratios are nonconstant, $\log$ has base two
and $\ln$ denotes the natural logarithm. A promise on the composition
requires every inner block to be legal and its vector of answers to be
legal for $f$. A profile lists the integer depths at widths
$1,\ldots,p$, always at error $1/3$.

\begin{theorem}[Fixed splits and exact profiles]\label{th:main}
For all nonconstant Boolean $f,g$, including functions with promises,
and all positive integers $p$,
\begin{equation}\label{eq:main}
 \frac{S_p(f,g)}{C\sqrt p}\le T_p(f,g)\le C S_p(f,g)
\end{equation}
for an absolute constant $C$. For every integer $p\ge 2^{30}$ there are
total Boolean functions $F,J,F_-,F_+$ of polynomial arity in $p$ with
the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $J$ takes at most $61$ deterministic width-$p$ rounds, and
$S_p(F,J)/T_p(F,J)=\Theta(\sqrt p)$.
\item $F_-$ and $F_+$ have the same arity, and
$Q_q(F_-)=Q_q(F_+)$ as integers for every $1\le q\le p$. Nevertheless,
\[
 T_p(F_-,J)=\Theta(\sqrt p\log p),\qquad
 T_p(F_+,J)=\Theta(p\log p).
\]
\end{enumerate}
\end{theorem}

In part (ii) the common arity counts a selector and one path's
variables ignored by $F_-$. Theorem~\ref{th:relevant} gives another
pair with every variable relevant, of depths $\Theta(p)$ and
$\Theta(p^{3/2})$ after composition with $J$. Even an estimate given
both arities and the entire inner function must return the same value
for the two outer profiles. Its multiplicative error on one is at
least the square root of the ratio. Thus $S_p/p^{1/4}$, whose error
is $O(p^{1/4})$ by \eqref{eq:main}, is optimal up to constants.
This comparison does not require equality at other error thresholds
or at widths above $p$.

\paragraph{Which inner functions allow a large gap?}
For a fixed nonconstant total $g$, let $\mathcal R_p(g)$ be the supremum of
$S_p/T_p$ over nonconstant total outer functions. If $Q_p(g)$ is
bounded, Theorem~\ref{th:fixed} determines $\mathcal R_p(g)$ up to constant
factors from the inner depth at width $\min\{p,Q_1(g)\}$.
In particular, if the whole block fits in one round, evaluate the
inner profile at its own sequential cost. For search blocks, including
blocks too large to read in one round, Theorem~\ref{th:sharpallor} gives
\[
 \mathcal R_p(\OR_m)=\Theta(\min\{p,m\}^{1/4}),\qquad
 \text{optimal profile error}=\Theta(\min\{p,m\}^{1/8}).
\]
The gap can be attained with a monotone outer function.

Two logarithmic factors have different origins. With at most $p$ inner
bits and $D_1(g)\le KQ_1(g)$ for fixed $K\ge32$, the sharp worst-case
quantum ratio is $\Theta_K(\sqrt{p/\log(2p)})$
(Theorem~\ref{th:compact}). With deterministic depth throughout and
$D_p(g)=1$, it is $\Theta(\sqrt p/\log(2p))$
(Theorem~\ref{th:detsharp}). One monotone pair attains the latter
order simultaneously for deterministic, randomized, exact quantum
and bounded-error quantum queries. Its inner function has at most $p$
bits. The larger quantum gap uses a different choice of parameters.

\paragraph{Why a split fails.}
Let the outer function be the XOR of
parity on $N$ bits and the answer at the end of a path of $H$ successive
addresses. At width $q$, parity costs about $N/(2q)$ rounds, while the
path can require $H$ rounds even when $q=p$. With $\OR_p$ inside, a
split paying for both restrictions costs at least a constant times
$\max\{N/q,H\}\sqrt q$. Increasing $q$ helps the first term and hurts
the second. In the composition, the algorithm can finish the parity
blocks before devoting all $p$ queries to each successive step of the
path. The change in allocation can be scheduled in advance.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\node[ink,font=\small\bfseries] at (5.12,2.30) {Independent blocks};
\node[ink,font=\small\bfseries] at (10.52,2.30) {Dependent steps};
\foreach \y/\lab in {1.57/Fixed split,0.42/Two stages}{
 \node[anchor=west,ink,font=\small\bfseries] at (0,\y) {\lab};
 \draw[->,ink,thick] (7.36,\y)--(8.28,\y);
}
\foreach \start/\col in {3.00/sea,8.40/sand}{
 \foreach \k in {0,...,3}{
  \draw[draw=\col,fill=\col!10,rounded corners=1.4pt]
  (\start+1.075*\k,1.28) rectangle ++(1.01,.58);
  \foreach \j in {0,1}
   \fill[\col] (\start+.28+1.075*\k+.45*\j,1.57) circle(2.3pt);
 }
}
\foreach \k in {0,...,7}{
 \draw[draw=sea,fill=sea!10,rounded corners=1.4pt]
 (3+.5375*\k,.13) rectangle ++(.4725,.58);
 \fill[sea] (3.23625+.5375*\k,.42) circle(2.3pt);
}
\draw[draw=sand,fill=sand!10,rounded corners=1.4pt]
 (8.4,.13) rectangle ++(4.235,.58);
\foreach \k in {0,...,7}
 \fill[sand] (8.68+.525*\k,.42) circle(2.3pt);
\end{tikzpicture}
\caption{Eight query slots, shown as dots. Each box reserves slots for
one inner instance. The upper schedule uses four groups of two throughout.
The lower one runs eight narrow computations, then uses a full batch for
one inner call at a time. Each diagram represents an allocation within a batch.}
\label{fig:schedule}
\end{figure}

There are two obstacles to making this argument sharp. First, computing
all the parity inputs with high joint success by separate amplification
can introduce an extra logarithm. Second, a path over a small table may
allow many useful speculative queries. We address the first by searching
for errors across several blocks together. For the second we give two
different constructions. One lets a wide algorithm check a proposed path
at a terminal record. The other uses dense tables and tracks the Fourier
degree already spent on future layers.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.27}
\begin{tabular}{@{}llccc@{}}
\toprule
Outer function & Inner function & $S_p$ & $T_p$ & $S_p/T_p$\\
\midrule
Binary path and parity & $\OR_p$ & $p^{3/4}$ & $\sqrt{pL}$ & $p^{1/4}/\sqrt L$\\
Walsh path and parity & $\OR_p$ & $p^{3/4}L$ & $\sqrt p\,L$ & $p^{1/4}$\\
Binary path and parity & Dense tables $G$ & $p$ & $\sqrt p\,L$ & $\sqrt p/L$\\
Walsh path and parity & Verified path $J$ & $pL$ & $\sqrt p\,L$ & $\sqrt p$\\
\bottomrule
\end{tabular}
\caption{Orders of growth, with $L=\log(2p)$ in this table only.
The binary construction uses $p$ parity bits. The Walsh construction
uses $\Theta(pL)$ parity bits and a path longer by a factor of order $L$.
The row for $G$ holds also for deterministic, randomized and exact
quantum queries.}\label{tab:gaps}
\end{table}

\subsection{Relation to earlier work}
The polynomial and hybrid methods give the two restrictions behind the
short counterexample \cite{BBCMW,BBBV,FGGS}. Parallel search already
exhibits a square-root dependence on the width \cite{Zalka,JMW}.
The question here is how to combine different width dependences within
one computation. Jeffery, Magniez and de Wolf \cite[Theorem~2 in the preprint]{JMW} characterized
parallel depth by a general adversary bound with a difference mask for
each batch. This uses the sequential adversary theory of
H{\o}yer, Lee and \v{S}palek \cite{HLS}, Reichardt \cite{Rei}, and
Lee, Mittal, Reichardt, \v{S}palek and Szegedy \cite{LMRSS}.
A batch answer is a string. The sequential composition rule for Boolean
intermediate values cannot simply treat that string as a Boolean value.
We retain the individual masks, derive the bounds needed here from first
principles, and identify a case of linear inner speedup in which the
fixed split is tight.

Carolan, Gilani and Vempati also prove restricted classical composition
results \cite[full text, Appendix~A]{CGV}. In particular their Theorem~66
assumes deterministic sequential complexity of order the inner arity.
Our dense-table function has much smaller sequential complexity.
We compare the two conventions for the deterministic split in
\secref{sec:detsharp}. Their pointer-chasing bounds
\cite[full text, Appendix~C]{CGV} also distinguish the cost of a path
from the cost of parallel work. Here the path uses independent tables,
and we bound the probability of reaching a later table even in a
superposition of query allocations.
The verified path construction is related to the use of an address to
locate a certificate in cheat sheet functions \cite{ABK,CGV}. Here a
single linear map selects a record. Its high-degree characters hide the
address from any computation that has used too few queries. Walsh
decoding \cite{BV} is followed by explicit verification, so that malformed
rows remain in the domain.

Our lower bound for coded addresses adapts the multiplicative
adversary \cite{Spalek,LR} to uneven batches. For binary addresses
we prove an aggregate lower bound along the dependent path, accounting
for the factor $\sqrt{\log p}$ in the first row of Table~\ref{tab:gaps}.
The matching algorithm uses small-error search \cite{BCWZ}.
Higuchi's search theorem already gives the one-row upper bound
\cite[Theorem~4]{Higuchi}. We give a shorter proof in this regime
using his interference probe \cite[Lemma~15]{Higuchi}.

\paragraph{Two difficulties with a general comparison.}
For an upper bound, a batch of $q$ approximate answers might appear
to require error $O(1/q)$ on each. Instead we control every parity of
those answers. Averaging the parity signs recovers the equality test
for the whole batch. We remove the input-dependent bias before turning
a mean into a phase. The phase must be corrected exactly, since a
constant error multiplied by an unbounded adversary norm would give
no uniform comparison. This also yields a parallel direct sum with
bounded error for the entire output vector (Theorem~\ref{th:direct}).

For the other direction, put $r=\ceil{\sqrt p}$. We prove
$T_p\ge c Q_r(f)Q_r(g)/\sqrt p$. An adversary lifted from $f$ to the
raw inputs has to survive one batch touching as many as $p$ blocks.
Changing its factors one at a time can lose $p$ instead of $\sqrt p$.
We choose one inner witness before the batch is known. After smoothing,
most of the motion at each site is orthogonal to the encoded subspace.
The corresponding local generators have zero compression there. A
spectral tail estimate then permits a charge proportional to the square
root of the sum of their squared norms. The remaining motion is charged
in proportion to the number of raw queries in its block.

\paragraph{Guide to the proofs.}
Section~\ref{sec:basic} gives an elementary disproof.
Sections~\ref{sec:general}--\ref{sec:all} prove the two inequalities
in \eqref{eq:main}. After the adversary formulation, search blocks
provide the simplest instance of the phase and localization estimates.
The upper bound follows in \secref{sec:upperall}, and the balanced
product lower bound in \secref{sec:all}.

For the examples of Theorem~\ref{th:main}, one can pass directly
from \secref{sec:general} to Sections~\ref{sec:sharp}--\ref{sec:profiles}.
The general comparison is needed for the shorter variant and the
full upper bound on the coded path.
Sections~\ref{sec:dense}--\ref{sec:small} give the dense tables,
\secref{sec:or} treats binary addresses over OR, and
\secref{sec:monotone} gives the monotone examples and deterministic
upper bounds. Section~\ref{sec:fixed} combines the results for
fixed inner functions. Appendix~\ref{sec:cert} gives a second
adversary certificate for the binary path. Appendix~\ref{sec:checks}
describes the scope of verification.

\section{An elementary counterexample at every width}\label{sec:basic}
We first prove the failure of the proposed formula without any general
composition theorem. The gap obtained by the algorithm in this section
already diverges. A more careful analysis of the very same functions
gives the first row of Table~\ref{tab:gaps}.

\subsection{Queries, restrictions and comparison states}
All input spaces are finite. Our complex inner products are conjugate
linear in the first argument. A query is the unitary $\ket{i,z}\mapsto\ket{i,z\oplus x_i}$, with
$x_0=0$ at a dummy index. The $s$ registers in a round undergo a tensor
product of these unitaries and may be entangled with each other and with
the workspace. All input-independent operations are free. In particular
a controlled query can route an inactive index to zero while retaining
the original index. A computation with measurements can be purified by
replacing operators $K_a$ with the isometry
$v\mapsto\sum_a\ket a K_a v$ and retaining the records. We keep random
coins and discarded workspace, control later operations on the records
and pad terminated branches. Thus lower bounds for pure states and fixed
round budgets apply to all the algorithms considered here.

Substituting an input bit, its complement, or a constant for each variable
costs at most one query per original slot. Reversibly compute the new
index, route constants to the dummy, insert known flips and undo the
index calculation. This works with repeated variables. In particular,
such projections and restrictions cannot increase depth.

For two unit vectors $v,w$, the difference in probabilities of any
event is at most
$\sqrt{1-|\ip vw|^2}\le\norm{v-w}$. Indeed the difference of their
rank-one projectors has trace zero and nonzero eigenvalues, if any,
$\pm\sqrt{1-|\ip vw|^2}$, as follows by taking the trace of its square.
If two query layers agree outside a set $E$ of index tuples, the norm
of their difference on $v$ is at most $2\norm{\Pi_E v}$, where $\Pi_E$
selects those tuples. The difference vanishes on the complement and
has norm at most two.

We repeatedly compare a true computation with one that uses a different
oracle in each round. If $v_i$ is the \emph{comparison} state just before
round $i$ and $E_i$ contains the differing tuples, the expected distance
between final states after $R$ rounds is bounded by
\begin{equation}\label{eq:hybrid}
 2\sum_{i=1}^R \sqrt{\E\norm{\Pi_{E_i} v_i}^2}.
\end{equation}
For each fixed instance insert the true oracle applied to $v_i$ between
the two post-query vectors. Unitarity propagates the old distance with
coefficient one. Sum the new terms and use Cauchy--Schwarz. The expectation
may include all random choices of both input and comparison oracle.

\begin{lemma}[Parity and search]\label{lem:basics}
For positive $m,q$ and $1\le r\le p$,
\[
 Q_q(\PAR_m)=\ceil{m/(2q)},\qquad
 Q_r(\OR_p)\ge \tfrac16\sqrt{p/r}.
\]
The parity upper bound is exact, with zero error.
\end{lemma}
\begin{proof}
Each bit-query matrix entry has degree at most one in the bits. Amplitudes
after $R$ rounds have degree at most $qR$, and the expected output sign
has degree at most $2qR$ after multilinearization. Its correlation with
$\prod_{i=1}^m(1-2x_i)$ on uniform inputs is at least $1/3$. Every monomial
omitting a bit has zero correlation, giving $2qR\ge m$. For the upper
bound, query a uniform superposition of two indices with answer qubit
$\ket-=(\ket0-\ket1)/\sqrt2$. The relative phase gives the pair XOR by
a measurement in the sum and difference basis. Pair a last single bit
with the dummy, then take $q$ pairs per round.

For search compare the zero input with a single one at uniform position
$i$, using the zero-input comparison state. Each tuple touches at most
$r$ possible positions, so \eqref{eq:hybrid} bounds the mean distance by
$2R\sqrt{r/p}$. The acceptance probability must change by at least
$1/3$ for each $i$.
\end{proof}

\subsection{Paths on independent tables}
For $M=2^b$ and height $h$, take $h-1$ tables with $M$ rows of $b$
bits and a final table with $M$ one-bit rows. The address set is
$\F^b$, with any fixed ordering. Starting at $a_0=0$, let $a_i$ be
row $a_{i-1}$ of table $i$ and return the final bit at $a_{h-1}$.
Write $C_h$ for this function, with $b$ specified at each use.
For $h=1$ only row zero of the final table is needed.

\begin{lemma}[Hidden rows]\label{lem:path}
If $2(h-1)\sqrt{q/M}<1/6$, then $Q_q(C_h)\ge h$.
The same bound holds for a fixed encoding of each successor, provided
the planted rows below are valid and encode the stated path.
\end{lemma}
\begin{proof}
Draw $a_1,\ldots,a_{h-1}$ independently and uniformly and draw an
independent fair bit $z$. Plant the indicated successors at their
predecessors, and $z$ at the final address. Use a fixed background on
all other rows, say zero. The path returns $z$ even when a planted row
agrees with the background.

On call $i$ the comparison oracle uses the first $i$ true layers and the
background thereafter. Immediately before the call its state depends only
on $a_1,\ldots,a_{i-1}$, by induction on the calls. Condition on this
prefix. Each slot of a fixed tuple that names a layer $j>i$ specifies
one candidate for $a_{j-1}$, uniform relative to the comparison state.
Summing over slots and averaging with the squared tuple amplitudes gives
$\E\norm{\Pi_{E_i}v_i}^2\le q/M$. There is no multiplicity for the number
of future layers. For $R<h$, \eqref{eq:hybrid} is less than $1/6$, and
the final comparison state is independent of $z$. Hence the true average
success is less than $2/3$.
\end{proof}

Set, for every integer $p\ge1$,
\begin{equation}\label{eq:binary}
 h=\ceil{\sqrt p},\quad b_0=\ceil{\log(256ph^2)},\quad M=2^{b_0},
 \qquad f=\PAR_p\oplus C_h .
\end{equation}
The operands have disjoint variables. Fixing either one to zero and
using the two lemmas, then computing the two operands in turn, gives
\begin{equation}\label{eq:ordinary}
 \max\{\ceil{p/(2q)},h\}\le Q_q(f)
 \le \ceil{p/(2q)}+(h-1)\ceil{b_0/q}+1
 \quad(1\le q\le p).
\end{equation}
Indeed $2(h-1)\sqrt{p/M}<1/6$. The arity is
$p+(h-1)Mb_0+M$, polynomial in $p$.

\subsection{A verified search trial}
We use the rotation underlying Grover search \cite{Grover,BBHT}. Suppose
a string of length $n$ has weight $l$. Choose $j$ uniformly in
$\{0,\ldots,m-1\}$, perform $j$ iterations starting at the uniform state,
measure a position and check it. The phase on marked positions takes one
XOR query with answer $\ket-$, so the trial costs at most $m$ queries.
For $0<l<n$ set $\sin^2\theta=l/n$, $0<\theta<\pi/2$. In the normalized
marked and unmarked directions the start is
$(\sin\theta,\cos\theta)$. Negating the first coordinate and reflecting
about the start sends $(\sin v,\cos v)$ to
$(\sin(v+2\theta),\cos(v+2\theta))$. Thus success has probability
\begin{equation}\label{eq:trial}
 \frac1m\sum_{j=0}^{m-1}\sin^2((2j+1)\theta)
 =\frac12-\frac{\sin(4m\theta)}{4m\sin(2\theta)}.
\end{equation}
To sum the cosines, multiply each $\cos((4j+2)\theta)$ by
$2\sin(2\theta)$ and telescope the sines. For $m=\ceil{\sqrt n}$ the
probability is at least $1/4$, since $m\sin(2\theta)\ge
2\sqrt{(n-1)/n}\ge1$ when $n\ge2$. At weights $0,n$ the success
probabilities are $0,1$ respectively, also for $n=1$.

Partitioning $p$ bits into $\ceil{p/r}$ groups of at most $r$ bits gives
a phase for the OR of a selected group in two width-$r$ rounds. Read
the group, apply the phase and undo the read. Verification takes one
round. A constant number of trials on groups and Lemma~\ref{lem:basics}
therefore give $Q_r(\OR_p)=\Theta(\sqrt{p/r})$ for $1\le r\le p$.

\begin{theorem}[Elementary disproof]\label{th:basic}
For \eqref{eq:binary} and $g=\OR_p$, put
$A=\ceil{\log_{4/3}(3p)}$. Then
\begin{align}
 S_p(f,g)&\ge\sqrt{ph}/12,\qquad S_p(f,g)=\Theta(p^{3/4}),\label{eq:Sbasic}\\
 T_p(f,g)&\le D_0:=\ceil{\sqrt p}\,A+(h-1)b_0+1.\label{eq:Tbasic}
\end{align}
In particular $S_p/T_p=\Omega(p^{1/4}/\log(2p))$.
\end{theorem}
\begin{proof}
Write $r=\ceil{p/q}\le2p/q$. For each split, the product is at least
\[
 \max\{p/(2q),h\}\,\frac{\sqrt q}{6\sqrt2}
 \ \ge\ \frac{\sqrt{ph}}{12}
\]
by the geometric mean. Conversely $q=h$ costs $O(h\sqrt h)$ by
\eqref{eq:ordinary}, since $b_0=O(h)$.

For the composition, run one search at a time on each of the $p$ parity
blocks, with all $p$ searches in parallel. Use $A$ fresh trials per block
with $m=\ceil{\sqrt p}$. Verification prevents false positives. The
probability of any wrong answer is at most $p(3/4)^A\le1/3$.
Read each of the $(h-1)b_0+1$ needed path bits exactly, by spending
one full round on all $p$ bits of its OR. Store the measured bits for subsequent steps. No reverse computation is required. This costs
$D_0$ rounds and $pD_0$ slots including padding.
\end{proof}

A divergent ratio is a statement about the family as $p$ grows. There
is no assertion of a strict inequality at every small width. If $p=h^2$
and $M=p^3$ is a power of two, the same proof works for large $p$ with
$b_0=3\log p$, because the comparison distance is then at most
$2(h-1)/p$. We return to both parameter choices in \secref{sec:or}.

\section{Composition bounds from joint query masks}\label{sec:general}
The elementary example changes the width allocation. To bound the
worst-case gain we need a lower bound that applies to every
allocation, including coherent superpositions of allocations. We first
prove the parallel adversary characterization in a normalization that
will also be used for predicting addresses.

\subsection{A batch adversary and its vector formulation}
For a Boolean function $u$ on $n$ bits let $\mathcal I_s$ consist of
all subsets of $[n]=\{1,\ldots,n\}$ of size at most $s$. Define
$\Delta_I(x,y)=\id[x_I\ne y_I]$, with coordinates read in increasing
order. Use $\odot$ for the entrywise product and operator norm for
matrices. Write
\begin{equation}\label{eq:adv}
 \adv_s(u)=\max\big\{\norm A:\ A=A^{\mathsf T}\text{ real},\
 A_{xy}=0\ \text{if }u(x)=u(y),\
 \norm{A\odot\Delta_I}\le1\ (I\in\mathcal I_s)\big\}.
\end{equation}
Singleton constraints bound every allowed entry, giving compactness.
A single opposite-output pair shows $\adv_s(u)\ge1$ for nonconstant
$u$. All statements with both costs zero are immediate for constants.

\begin{lemma}[Vector formulation]\label{lem:dual}
The value in \eqref{eq:adv} is the minimum $D$ for real vectors $v_{x,I}$
satisfying
\begin{equation}\label{eq:dual}
 \sum_I\norm{v_{x,I}}^2\le D,\qquad
 \sum_I\Delta_I(x,y)\ip{v_{x,I}}{v_{y,I}}=1
 \quad\text{if }u(x)=0,\ u(y)=1.
\end{equation}
\end{lemma}
\begin{proof}
Let $X_I$ be their positive semidefinite Gram matrices. Write $L(X)$
for the rectangular array on opposite outputs on the left of the
second equation, and $d(X)$ for the vector of diagonal sums in the
first. Consider the cone of pairs $(L(X),d(X)+s')$ with $X_I\succeq0$
and $s'\ge0$ componentwise. It is closed. Indeed bounded diagonal sums
bound every entry by positivity of the two-by-two principal minors, so
any converging sequence of pairs has a subsequence with converging
witnesses. A feasible $D$ exists by assigning each opposite pair to a
distinguishing singleton, putting a one in the corresponding two
symmetric entries, and adding sufficiently large diagonals. Thus the
minimum is attained.

For $D$ below this minimum, the point $(\id,D\id)$, with all-ones
arrays of the indicated shapes, is outside the cone. Its nearest point
in the cone exists by closedness in finite dimension. The vector from
the exterior point to the nearest point defines a linear functional
nonnegative on the cone and negative at the exterior point. Indeed,
differentiate squared distance along each segment from the nearest
point and use both zero and twice that point as endpoints. Write the
functional as $(Y,z)\mapsto d^{\mathsf T}z-2\sum_{xy}W_{xy}Y_{xy}$.
Then $d\ge0$, $2\sum W_{xy}>D\sum_x d_x$, and testing rank-one
$X_I$ gives
\begin{equation}\label{eq:dualblock}
 \begin{pmatrix}
 \diag(d_0)&-W\odot\Delta_I\\
 -(W\odot\Delta_I)^{\mathsf T}&\diag(d_1)
 \end{pmatrix}\succeq0 .
\end{equation}
Here $d_a$ restricts $d$ to output $a$, and the mask is restricted to
the cross block. A zero $d_x$ forces its row or column in $W$ to vanish
by singleton masks. Hence $d$ is nonzero and we may normalize its sum
to one. Conversely \eqref{eq:dualblock} with this normalization gives
$2\sum W_{xy}\le D$ for every feasible $D$, by applying the functional
to the Gram matrices and slack. This proves equality of the minimum
and the supremum of $2\sum W_{xy}$.

On the positive support of $d$ set $U_{xy}=W_{xy}/\sqrt{d_xd_y}$,
extending by zero. Dividing out the diagonal factors in
\eqref{eq:dualblock} gives $\norm{U\odot\Delta_I}\le1$, by minimizing
the quadratic form over its first vector. Thus $U$ is a feasible cross
block in \eqref{eq:adv}, and $2\sum W_{xy}\le
2\norm U\norm{\sqrt{d_0}}\norm{\sqrt{d_1}}\le\norm U$.
Conversely, given a feasible $U$, choose unit left and right singular
vectors for its largest singular value. Flip row and column signs so
these vectors are nonnegative, preserving every constraint. Take
$d_0,d_1$ equal to half their coordinatewise squares and set
$W_{xy}=U_{xy}\sqrt{d_xd_y}$ with the new signs. This realizes $\norm U$.
A symmetric matrix with only the blocks $U,U^{\mathsf T}$ off the
diagonal has norm $\norm U$, proving the lemma.
\end{proof}

\begin{theorem}[Parallel adversary characterization {\cite{JMW}}]\label{th:adv}
With $c_0=(1-2\sqrt2/3)/2$ one has
\[
 c_0\adv_s(u)\le Q_s(u)\le32\adv_s(u).
\]
\end{theorem}
\begin{proof}
For the lower bound choose a feasible $A$ and a real unit eigenvector
$v$ for eigenvalue $\norm A$. Such a sign of the eigenvalue is available
because conjugating by the output sign negates $A$. Introduce an input
register initially in state $\sum_x v_x\ket x$. Use it only to control
the oracle. The expectation of $A\otimes I$ starts at $\norm A$ and
is unchanged by workspace operations. Conditioned on a tuple and the
Hadamard basis labels of its answers, an XOR batch acts by a diagonal
sign $Z$ on the input register, depending only on $x_I$ for some
$|I|\le s$. Hence
\[
 A-ZAZ=A\odot\Delta_I-Z(A\odot\Delta_I)Z
\]
has norm at most two. The controls are orthogonal, so the expectation
changes by at most two per round. At termination separate the correct
and incorrect output components using the input and output registers.
Each diagonal term is zero since $A$ connects only opposite outputs and
leaves the answer record unchanged. Two correct records for opposite
outputs differ, as do two incorrect records because the output is binary. If the mean error is $e\le1/3$, the
cross terms total at most $2\norm A\sqrt{e(1-e)}\le(2\sqrt2/3)\norm A$.
This proves the lower bound.

For the converse use Lemma~\ref{lem:dual} with $D=\adv_s(u)\ge1$.
We describe the two reflections explicitly. In an output space indexed
by the zero-inputs put $\tau=\sum_{u(x)=0}\ket x$. For each $I$ use
a separate space with orthonormal basis consisting of a star and all
possible tuple answers. Put $b_a=\ket *+\ket a$ and $c_a=\ket *-\ket a$,
so $\ip{b_a}{c_{a'}}=\id[a\ne a']$. Define a map $K$ into the output
space by
\[
 K^*\ket x=\bigoplus_I b_{x_I}\otimes v_{x,I}\quad (u(x)=0).
\]
On input $z$ make available in each summand the line spanned by $c_{z_I}$
tensored with the whole vector space for $v_{z,I}$. For $u(y)=1$ the
available vector $w_y=\bigoplus_I c_{y_I}\otimes v_{y,I}$ satisfies
$Kw_y=\tau$ by \eqref{eq:dual}. On each zero-input $x$, $K^*\ket x$
is orthogonal to the available space. Both witness norms squared are
at most $2D$.

Add an always available orthogonal unit vector $\ket o$ to the domain and
extend $K$ to $K'$ by $K'\ket o=\tau/\alpha$, $\alpha=\sqrt{18D}$.
Let $P$ project onto $\ker K'$ and $Q$ onto the extended available
space. For $U=(2Q-I)(2P-I)$ the right reflection is free. The other
takes two rounds, also under control, by loading $z_I$, reflecting about
the indicated subspace and erasing the tuple. Take $m=\ceil{16D}$.
Start at $\ket o$, prepare a uniform clock on $0,\ldots,m-1$, apply
$U^j$ controlled on clock value $j$, then accept on projection onto the
uniform clock. Applying $U$ once for each threshold $j\ge k$, $1\le
k<m$, costs $2(m-1)$ rounds. The acceptance probability is
\[
 \left\|\frac1m\sum_{j=0}^{m-1}U^j\ket o\right\|^2 .
\]
On a one-input $y$, $\ket o-w_y/\alpha$ is fixed by both reflections.
Its normalized squared overlap with $\ket o$ is at least $9/10$ and is
preserved in the average. On a zero-input $x$, put $v=\alpha(K')^*\ket x$.
Then $Pv=0$, $Qv=\ket o$, so $(I-U)v=2\ket o$. The sum telescopes and
its average has norm at most $\norm v/m\le\sqrt{1+36D^2}/m$.
The squared bound is below $1/3$ and $2(m-1)\le32D$.
\end{proof}

\subsection{The masks of a block composition}
Let $x=(x^1,\ldots,x^n)$ be the raw input and write
$\bar x=(g(x^1),\ldots,g(x^n))$. We use $\id$ for the all-ones
matrix whenever the shape is clear.

\begin{corollary}[Joint masks]\label{cor:joint}
Maximize $\norm A$ over real symmetric matrices on raw inputs supported
on $f(\bar x)\ne f(\bar y)$ and satisfying
\begin{equation}\label{eq:joint}
 \left\|A\odot\left(\id-\bigotimes_{i=1}^n
             (\id-\Delta_{I_i})\right)\right\|\le1
 \qquad\left(\sum_i |I_i|\le p\right).
\end{equation}
With promises, restrict the tensor product to the principal submatrix
indexed by legal tuples, including the outer promise on their answers.
The optimum characterizes $T_p$ within the constants of
Theorem~\ref{th:adv}.
\end{corollary}
\begin{proof}
A tuple agrees on two raw inputs precisely when it agrees in every
block. Its equality mask is the tensor product in \eqref{eq:joint}.
Every indicated family of sets can be queried in one batch. This is
exactly \eqref{eq:adv} on the composed function.
\end{proof}

The characterization is the parallel adversary applied to block inputs.
It keeps the geometry of each joint query and can be exponentially
large. We next derive estimates involving only scalar costs.

\begin{lemma}[Sequential lower bound and restrictions]\label{lem:lower}
For nonconstant total Boolean $f,g$,
\begin{equation}\label{eq:lower}
 T_p(f,g)\ge\max\{Q_p(f),Q_p(g),c\,Q_1(f)Q_1(g)/p\},
 \qquad c=c_0/32^2.
\end{equation}
The terms $Q_p(f)$ and $c Q_1(f)Q_1(g)/p$ also hold with promises.
\end{lemma}
\begin{proof}
Choose preimages of zero and one under $g$. Substituting the appropriate
preimage for each bit realizes $f$ by the projections of
\secref{sec:basic}. A nonconstant total $f$ changes on some cube edge,
as is seen by walking between two inputs of distinct values. Fixing all
other coordinates realizes $g$ up to complementation. This edge
argument requires a legal bichromatic edge, which an outer promise
need not provide. The preimage projection and the following product
argument use only the legal fibers.

For the product bound we recall the adversary composition
construction of \cite[Theorem~13]{HLS} and \cite[Lemma~5.2]{LMRSS}.
Take an optimal width-one adversary $A$ for $f$
and divide an optimal width-one adversary for $g$ by $\adv_1(g)$ to
obtain $B$ of norm one. Write $C_{aa}=I$ on the fiber $g^{-1}(a)$ and
$C_{ab}=B_{ab}$ for opposite-output blocks. Define a matrix on fibers
of the answer vectors $z,z'$ by
\begin{equation}\label{eq:lift}
 K_{z,z'}=A_{z,z'}\bigotimes_{i=1}^n C_{z_i z'_i}.
\end{equation}
The two-by-two block matrix $C$ is positive semidefinite since
$\norm{B_{01}}\le1$. Factoring its square root by block columns gives
isometries $V_a$ with $V_a^*V_b=C_{ab}$. Thus $K$ is a compression of
$A\otimes I$ by the map on fiber $z$ sending $\xi$ to
$\ket z\otimes(\bigotimes_i V_{z_i})\xi$. This upper norm bound holds for
any off-diagonal contractions and their transposes, even different ones
in different factors. For the reverse bound let $u_0,u_1$ be a matched
unit singular pair of $B_{01}$ for singular value one. Then $C_{ab}u_b=u_a$,
so the span of the fiber vectors $\bigotimes_i u_{z_i}$ carries $A$.
Hence $\norm K=\norm A$.

Filtering by a raw bit in block $i$ annihilates the identity factors in
that block and leaves cross factors of norm at most $1/\adv_1(g)$.
After multiplying those cross factors by $\adv_1(g)$, use the compression
bound with outer matrix $A\odot\Delta_{\{i\}}$. Therefore
$\adv_1(g)K$ is feasible for the composition, proving
$\adv_1(f\circ g)\ge\adv_1(f)\adv_1(g)$. Serializing every batch gives
$pT_p\ge Q_1(f\circ g)$. Theorem~\ref{th:adv} finishes the proof.
\end{proof}

For total functions the two endpoint splits give the sharp order in
Theorem~\ref{th:main} when either parallel depth is bounded. Indeed
\begin{equation}\label{eq:ceiling}
 \frac{S_p(f,g)}{T_p(f,g)}
 \le C\sqrt{p\min\{Q_p(f),Q_p(g)\}}.
\end{equation}
\begin{proof}[Proof of \eqref{eq:ceiling}]
Multiply the endpoint bounds to obtain
$S_p^2\le Q_1(f)Q_1(g)Q_p(f)Q_p(g)$. By \eqref{eq:lower} the first
two factors have product at most $pT_p/c$, and the larger of the
other two is at most $T_p$. This gives \eqref{eq:ceiling} with
$C=c^{-1/2}$.
\end{proof}

In particular, the exponent is at most $1/2$ if either parallel cost is
bounded, and at most $1/2+o(1)$ if either is $p^{o(1)}$. Every inner
function on at most $p$ bits fits in one round. Dividing the two
endpoint estimates separately by the product bound in \eqref{eq:lower}
also yields
\begin{equation}\label{eq:speed}
 \frac{S_p}{T_p}\le \frac p c
 \min\left\{\frac{Q_p(f)}{Q_1(f)},\frac{Q_p(g)}{Q_1(g)}\right\}
 \le p/c .
\end{equation}
Thus speedup $\Omega(\sqrt p)$ in either factor suffices for the
square-root ceiling, with no restriction on the other factor. For
\eqref{eq:binary}, \eqref{eq:ordinary} gives $Q_1(f)=\Theta(p)$ and
$Q_p(f)=\Theta(\sqrt p)$. Its worst-case gap over all inner
functions has exponent $1/2$, by \eqref{eq:speed} and
Theorem~\ref{th:simul}.

\subsection{Simulating a split without amplifying over outer rounds}
Independent approximation of each outer call would appear to cost a
logarithm in the number of calls. We use the vector formulation to
replace one tuple difference at a time. The following derivation uses
the factorization principle for state conversion \cite{LMRSS}.
It already gives the sharp bound at $q=1$. The proof for all $q$
without any logarithm is deferred to \secref{sec:upperall}.

\begin{theorem}[Upper simulation]\label{th:upper}
For $1\le q\le p$ and $r=\ceil{p/q}$,
\begin{equation}\label{eq:upper}
 T_p(f,g)=O\big(Q_q(f)Q_r(g)\log(2q)\big).
\end{equation}
\end{theorem}
\begin{proof}
Fix an outer set $I$ of size at most $q$. Compute its vector of inner
answers with joint error $\eta\le1/128$ by odd independent repetitions
and majority in each block. With $a$ repetitions and $X$ errors, the
probability of a wrong majority is at most
$2^{-a/2}\E 2^X\le(2\sqrt2/3)^a$. A union bound permits
$a=O(\log(2q))$. Each batch of width $qr\le p+q$ uses at most two
width-$p$ rounds. Copy the vector to fresh registers and reverse the
purified computation. The number $L$ of raw rounds, including the
reverse calls, is $O(Q_r(g)\log(2q))$.

Let $s_x$ denote the resulting unit vector and $e_x$ the ideal vector
with answer $\bar x_I$ and blank workspace. Their inner product is the
success probability, by taking the copying operation between the forward
state and itself with the desired answer projected out. Thus
$\norm{s_x-e_x}\le\sqrt{2\eta}$. Put $H_{xy}=\ip{s_x}{s_y}$,
$E_{xy}=\ip{e_x}{e_y}$ and $D=H-E$.

Call a factorization $M_{xy}=\ip{a_x}{b_y}$ of cost $d$ if both vector
norms are at most $\sqrt d$. Rescaling balances the two maxima, so their
product suffices for $d$. Direct sums add costs and tensor products
multiply costs for entrywise products. Subtracting one argument at a time
gives cost at most $2\sqrt{2\eta}\le1/4$ for $D$, and $\id-E$ has cost
at most two. Entry by entry,
\begin{equation}\label{eq:inverse}
 \id-E=(\id-H)\odot(\id-E)\odot\sum_{a\ge0}D^{\odot a}.
\end{equation}
Here $D^{\odot0}=\id$. On equal ideal answers both sides vanish,
and on unequal answers $D_{xy}=H_{xy}$, giving the geometric identity.
The last two factors together have cost at most $2/(1-1/4)$.
The convergent direct sum can be restricted to the span of the finitely
many vectors used.

To handle $\id-H$, decompose each pre-query state by controls $\gamma$
consisting of the tuple and Hadamard answer labels. Let $a_{x,\gamma}$
be the remaining vectors, $\chi_\gamma(x)$ the signs applied, and
$K_\gamma$ the set of queried raw indices. The decrease of its Gram
matrix in one call is
\[
 \sum_\gamma \Delta_{K_\gamma}(x,y)
 (1-\chi_\gamma(x)\chi_\gamma(y))\ip{a_{x,\gamma}}{a_{y,\gamma}}.
\]
The mask can be inserted since the parenthesis vanishes on agreeing
tuples. The parenthesis factors via $(1,\chi_\gamma(x))$ and
$(1,-\chi_\gamma(y))$. Each side thus has total squared norm at most
two, since $\sum_\gamma\norm{a_{x,\gamma}}^2=1$. Telescope over the
$L$ rounds and take direct sums over controls and times with equal
masks. This gives $\id-H$ as a sum of raw masks times inner products,
with total squared norm at most $2L$ on either side for each input.
Tensoring with the factors from \eqref{eq:inverse} gives the same
representation of $\id-E=\Delta_I(\bar x,\bar y)$ at cost $O(L)$,
valid on all pairs.

Finally tensor these left and right vectors with the outer vectors
$v_{\bar x,I}$ and $v_{\bar y,I}$ in \eqref{eq:dual}, and take direct
sums over $I$ for each raw mask. Use left vectors on zero-inputs and
right vectors on one-inputs. The cross equations now hold for the
composition, with squared budget $O(L\adv_q(f))$. Complex vectors may
be replaced by their real and imaginary parts in direct sum, taking
the real part of each inner product. The equations have real right
sides. Apply Theorem~\ref{th:adv} to conclude.
\end{proof}

\begin{corollary}[Linear inner speedup]\label{cor:linear}
If $Q_p(g)=O(Q_1(g)/p)$ then
\[
 T_p(f,g)=\Theta(S_p(f,g))=\Theta(Q_1(f)Q_1(g)/p).
\]
\end{corollary}
\begin{proof}
For $T_p$ use \eqref{eq:lower} and \eqref{eq:upper} with $q=1$. The
same split upper bounds $S_p$. For its lower bound, serialization gives
$Q_q(f)Q_r(g)\ge Q_1(f)Q_1(g)/(qr)$ and $qr\le2p$.
\end{proof}
In particular the case $p=1$ recovers sequential Boolean composition.

\section{A sharp bound for every outer function over OR}\label{sec:orall}
The elementary example uses OR as its inner function. To see what
any outer function can gain with these blocks, we first study a lift
on the zero and singleton inputs. Its local changes are rotations of
one vector. The same estimates will later control a product of
rotations on higher-dimensional subspaces. As in
Theorem~\ref{th:adv}, the outer domain may carry a promise.

\begin{theorem}[Search blocks of arbitrary length]\label{th:allOR}
For any Boolean outer function $f$ and all positive integers $m,p,q$,
\begin{align}
 Q_p(f\circ\OR_m)&\ge
 \frac{c\,Q_q(f)}{1+p/(q\sqrt m)},\label{eq:orany}\\
 Q_p(f\circ\OR_m)&\ge
 c\sqrt{m/p}\,Q_{\ceil{\sqrt p}}(f)\qquad(m\ge p).\label{eq:orlong}
\end{align}
Here $c>0$ is absolute. Hence for nonconstant $f$,
\[
        S_p(f,\OR_m)/T_p(f,\OR_m)=O(\min\{p,m\}^{1/4}).
\]
Theorem~\ref{th:sharp} attains this order at $m=p$, and
Theorem~\ref{th:sharpallor} attains it for every $m$.
The conclusions also hold for AND.
\end{theorem}

A batch can touch $p$ different blocks. On the subdomain of zero and
singleton inputs, reading $s_i$ positions in block $i$ will rotate an
embedding vector through angle $O(\sqrt{s_i/m})$. For $m=p$ the sum of
these angles can be of order $\sqrt p$. We must charge the effect to a
bounded number of outer batches of width $\ceil{\sqrt p}$. Approximating
a unitary to fixed accuracy does not suffice, since the error could be
multiplied by the norm of the outer adversary.

\subsection{Exact correction of a phase}
Write $D_a$ for the diagonal matrix of a scalar function $a$ on an input
domain and $[A,B]=AB-BA$. A matrix obeys the \emph{width-$q$ masks} if
$\norm{A\odot\Delta_I}\le1$ whenever $|I|\le q$. We need no output
support in the next calculation. A query batch $O$ of width $q$
satisfies $\norm{[A\otimes I,O]}\le2$ under these masks by the sign
calculation of Theorem~\ref{th:adv}. Commutator costs add for products
of contractions by $[A,UV]=[A,U]V+U[A,V]$.

A flag is a distinguished success qubit in a unitary preparation with
probability $\mu$ of being one. Independent preparations use fresh
registers on the same fixed input. The following calculation will also
apply to the more general flags in \secref{sec:upperall}.

\begin{lemma}[A centered probe with an invertible response]\label{lem:phaseprobe}
For an integer $q\ge1$, set $M=2^{28}q$. There are two preparations
with overlap
\begin{equation}\label{eq:response}
 a_q(\mu)=\E\!\left[e^{\ii q\widehat\mu}(1+\ii y-y^2)^q\right]
 =e^{\ii q\mu}w_q(\mu),\qquad y=\mu-\widehat\mu ,
\end{equation}
where $\widehat\mu$ is the empirical mean of $M$ independent flags.
Each preparation uses one group of $M$ flags and one fresh group of
$q$ flags followed by the inverse preparation of the fresh group.
The power series of $w_q$ satisfies
\[
  \|w_q-1\|_*<1/2,\qquad
  \left\|\sum_{j\ge0}b_j\mu^j\right\|_*=\sum_{j\ge0}2^j|b_j|.
\]
If $0\le\mu(x)\le1$ and
$\norm{[A,D_\mu]},\norm{[A,D_{a_q(\mu)}]}\le B$, then
$\norm{[A,D_{\exp(\ii q\mu)}]}\le4B$.
\end{lemma}
\begin{proof}
We use the centered probe from Higuchi \cite[proof of Lemma~5]{Higuchi}.
Retain the preliminary flags and their records coherently, and compute
$\widehat\mu$ into a control. Conditional on that value, let $\Pi$ be
the fresh success projector, $L=\Pi-\widehat\mu I$, and use the known
reflection
\[
 R=\begin{pmatrix} L & (I-L^2)^{1/2}\\ (I-L^2)^{1/2} & -L\end{pmatrix}.
\]
The blocks commute, so $R^*=R$ and $R^2=I$. If $U$ prepares a fresh
flag from zero with the extra qubit zero, then
$U^*RU\ket0=y\ket0+w$, where $w\perp\ket0$ and $\norm w^2=1-y^2$.
Apply $U$, then $(I\pm\ii R)/\sqrt2$, then $U^*$, and on the minus
branch reflect about $\ket0$. The two states are
$((1\pm\ii y)\ket0+\ii w)/\sqrt2$. The inner product of the minus
state with the plus state is
$\big((1+\ii y)^2+1-y^2\big)/2=1+\ii y-y^2$.
Take $q$ independent probes of the same sign and multiply the plus
branch by $e^{\ii q\widehat\mu}$. Orthogonality of the retained records
gives \eqref{eq:response}, with
\[
 w_q(\mu)=\E h(y)^q,\qquad h(z)=(1+\ii z-z^2)e^{-\ii z}.
\]

The norm $\|\cdot\|_*$ is submultiplicative by convolution. For a
Bernoulli variable $X$ with mean $\mu$ let
\[
 g(z)=\E e^{z(\mu-X)}=(1-\mu)e^{\mu z}+\mu e^{(\mu-1)z}.
\]
Both $h$ and $g$ have constant coefficient one and linear coefficient
zero. For $k\ge2$, the norm of the $z^k$ coefficient of $g$ is at most
$(3\cdot2^k+2\cdot3^k)/k!\le5\cdot3^k/k!$. For $h$ its absolute value
is $(k-1)^2/k!$, also within this bound. For either series the sum of
coefficient norms multiplied by the corresponding powers of $R\ge0$
is at most
\[
                 1+5(e^{3R}-1-3R)\le e^{512R^2}.
\]
For $R\le1$ use $e^{3R}-1-3R\le(9/2)e^3R^2$ and $1+x\le e^x$.
For $R\ge1$ the left side is at most $6e^{3R}$.

By independence $\E e^{zy}=g(z/M)^M$. Thus $h(z)^q$ and this
moment series have majorants $e^{512qR^2}$ and $e^{512R^2/M}$,
respectively. Each coefficient is bounded by its majorant divided by
$R^k$. Choosing $R^2=k/(1024q)$ and $R^2=Mk/1024$, respectively, yields
\[
 |[z^k]h(z)^q|\le(1024e q/k)^{k/2},\qquad
 \|\E y^k\|_*\le k!(1024e/(Mk))^{k/2}\quad(k\ge1).
\]
The product is at most $(1024e\sqrt{q/M})^k\le4^{-k}$ by $k!\le k^k$.
Hence the series for $\E h(y)^q$ converges absolutely in this norm
and $\|w_q-1\|_*\le\sum_{k\ge1}4^{-k}=1/3$. Its pointwise identity
on $[0,1]$ follows by expanding each of the finitely many possible
preliminary outcomes.

The geometric series in $1-w_q$ gives $\|1/w_q\|_*\le2$. For
$\norm{D_\mu}\le1$ the commutator of $D_\mu^j$ has norm at most $jB$
by telescoping. Since $j\le2^j$, the commutator of $D_{1/w_q}$ has
norm at most $2B$. Finally $|a_q|\le1$ by its overlap representation
and $\norm{D_{1/w_q}}\le2$. The product
$D_{a_q}D_{1/w_q}=D_{\exp(\ii q\mu)}$ gives the claimed $4B$.
\end{proof}

\begin{lemma}[Phase estimate]\label{lem:phase}
If $A$ is Hermitian and obeys the width-$q$ masks, then for real
coefficients $\theta_i$,
\begin{equation}\label{eq:phase}
 \left\|[A,D_{\exp(\ii\sum_i\theta_i x_i)}]\right\|
 \le C\left(1+q^{-1}\sum_i|\theta_i|\right).
\end{equation}
The same estimate holds for a product of unitaries on separate auxiliary
spaces with the $i$th unitary selected by $x_i$, replacing $A$ by
$A\otimes I$ and $|\theta_i|$ by a bound on the absolute eigenangles
of the relative unitary.
\end{lemma}
\begin{proof}
First suppose $\sum_i|\theta_i|\le q$. Complement the bits with
negative coefficients, introducing a constant phase, and give any
unused weight to a known zero. Dividing weights by $q$ yields a
distribution on literals with mean $\mu(x)$. A coherent draw, retaining
its label, prepares a flag of mean $\mu$ in one bit query. Singleton
masks give $\norm{[A,D_\mu]}\le2$ by linearity, using
$x_i=(1-(-1)^{x_i})/2$. Each preparation in
Lemma~\ref{lem:phaseprobe} uses $M/q+2$ width-$q$ rounds. The diagonal
overlap $D_{a_q(\mu)}$ is the zero-workspace compression of the plus
preparation followed by the inverse minus preparation, controlled by
the input register. This compression intertwines $A$ with $A\otimes I$.
Each query costs at most two in commutator norm and free operations
commute. Thus the commutator of the overlap is bounded by an absolute
constant. The lemma proves the claim for normalized weights. For larger
total weight divide all angles by $\ceil{\sum_i|\theta_i|/q}$ and
telescope the corresponding power.

For a choice between $U_{i,0}$ and $U_{i,1}$ factor out $U_{i,0}$,
which is independent of the input. Diagonalize $U_{i,0}^*U_{i,1}$
in its own space. In the product eigenbasis the remaining operator
is a direct sum of the scalar phases just treated.
\end{proof}

\subsection{Lifting an adversary through search blocks}
Use an optimal outer adversary $A$ at width $q$. On each raw block keep
only zero and the $m$ singletons. Write $u$ for the uniform unit vector
on the singleton space $\mathbb C^m$, and let $V_0$ send the zero-input
basis vector to $u$, while $V_1$ is the identity on singleton labels.
On the fiber with logical input $x$ set
\[
 V:\xi\longmapsto\ket x\otimes\left(\bigotimes_i V_{x_i}\right)\xi,
 \qquad B=A\otimes I,\qquad K=V^*BV.
\]
As in \eqref{eq:lift}, $\norm K=\norm A$ by taking the singleton
vector $u$ in each one-fiber. This is a real symmetric adversary
supported on opposite composed outputs. It may be extended by zeros to
the full domain.

Fix a batch of at most $p$ raw bits. For a subset of the batch let $P$
be its parity sign on raw inputs. On singleton labels in block $i$ it
is a diagonal sign $P_i$ with $s_i$ negative entries, where
$\sum_i s_i\le p$. On the zero symbol the sign is one.
Conjugating $K$ by $P$ amounts to replacing the embeddings by
$V'_0(1)=P_i u$ and $V'_1=I$ in that block. Indeed the embeddings
after applying the raw sign are $u$ and $P_i$ respectively, and a
common change of basis $P_i$ cancels from their Gram matrix.
Choose a rotation taking $u$ to $P_i u$ in their real plane. Its
angle is
\[
 \arccos(1-2s_i/m)=2\arcsin\sqrt{s_i/m}\le\pi\sqrt{s_i/m}
\]
by convexity of $\arcsin$ on $[0,1]$. Use the identity for $s_i=0$
and a sign on the line in the antipodal case. Apply this rotation on
the zero symbol and the identity on the one symbol. For the product
$U$ of these controlled rotations,
\begin{equation}\label{eq:rotate}
 PKP-K=V^*(U^*BU-B)V .
\end{equation}
Since $\sum_i\sqrt{s_i}\le\sum_i s_i\le p$, Lemma~\ref{lem:phase}
bounds the right side by $O(1+p/(q\sqrt m))$ in norm.

For any batch $I$, averaging $PKP$ uniformly over the parity signs of
subsets of $I$ keeps an entry precisely if its two inputs agree on all
of $I$. A differing bit pairs each subset with one of opposite sign.
Thus
\begin{equation}\label{eq:pinch}
 K\odot\Delta_I=K-\E_P PKP .
\end{equation}
Rescale $K$ by the preceding bound and use Theorem~\ref{th:adv} to
obtain \eqref{eq:orany}. In particular $m=p$, $q=\ceil{\sqrt p}$
gives $Q_p(f\circ\OR_p)=\Omega(Q_{\ceil{\sqrt p}}(f))$.

\subsection{Removing the additive constant for long blocks}
Assume $m>p$ and put $q=\ceil{\sqrt p}$, $\eps=\sqrt{p/m}$.
The estimate above still contains an additive constant. To obtain
\eqref{eq:orlong} we need the change \emph{after compression} in
\eqref{eq:rotate} to be $O(\eps)$.

Write $U=e^{\ii\eps H}$ where $H$ is a sum of zero-controlled
Hermitian generators on separate auxiliary spaces, with norms bounded
by $a_i=\pi\sqrt{s_i/p}$. Here $\sum_i a_i\le\pi q$ and
$\sum_i a_i^2\le\pi^2$. There are no antipodal rotations. In the real
plane of a nontrivial rotation we use its real skew-symmetric generator
divided by $\ii\eps$, extended by zero on the orthogonal complement.
Its expectation in $u$ is zero. Lemma~\ref{lem:phase} gives
\begin{equation}\label{eq:Hphase}
                  \norm{[B,e^{\ii\xi H}]}\le C(1+|\xi|)
                      \qquad(\xi\in\mathbb R).
\end{equation}
In applying the lemma, eigenangles can always be reduced to principal
values without increasing their absolute values.

On the range of $V$ we also have a spectral tail bound
\begin{equation}\label{eq:tails}
             \norm{\id[|H|\ge t]V}\le\sqrt2\,e^{-t^2/(4\pi^2)}
                      \qquad(t\ge0).
\end{equation}
Indeed, in each logical fiber only zero symbols contribute and their
registers are a fixed product of copies of $u$, even if the singleton
registers are entangled. The spectral law in that fiber is therefore
a sum of independent centered variables in $[-a_i,a_i]$. Convexity
bounds $\E e^{\lambda X_i}$ by the mean of the endpoint values,
$\cosh(\lambda a_i)\le e^{\lambda^2a_i^2/2}$ by power series. Multiply
and use $\lambda=\pm t/\pi^2$ for the two tails. Taking square roots
and summing squared norms over orthogonal logical fibers gives
\eqref{eq:tails}.

We localize $H$ to bounded spectral intervals. Let $\psi$ be the
fourfold convolution of $\id_{[-1/2,1/2]}$ with itself, and put
$\phi_j(t)=t\psi(t-j)$ for $j\in\mathbb Z$. The translates of $\psi$
sum to one by convolving the almost everywhere unit-interval tiling
with three more unit-mass factors and using continuity. Thus
$\sum_j\phi_j(t)=t$, with each summand supported in $[j-2,j+2]$.
We claim
\begin{equation}\label{eq:localized}
                 \norm{[B,\phi_j(H)]}\le C'(1+|j|).
\end{equation}
With transform $\widehat\psi(\xi)=\int e^{-\ii\xi t}\psi(t)\,\mathrm dt$,
direct integration and convolution give
$\widehat\psi(\xi)=(\sin(\xi/2)/(\xi/2))^4$. Both this function and
its derivative are $O((1+|\xi|)^{-4})$. Hence
$\widehat\phi_j(\xi)=\ii\,\partial_\xi(e^{-\ii j\xi}\widehat\psi(\xi))$
is bounded by $C(1+|j|)(1+|\xi|)^{-4}$. Integrating
\eqref{eq:Hphase} against $|\widehat\phi_j|/(2\pi)$ gives
\eqref{eq:localized} by scalar Fourier inversion on each eigenvalue.
For completeness, insert $e^{-\eta\xi^2}$ into the inverse integral.
The resulting convolution kernel is
$(4\pi\eta)^{-1/2}e^{-t^2/(4\eta)}$, obtained by integrating by parts
to get the differential equation $K'(t)=-tK(t)/(2\eta)$ and evaluating
the Gaussian integral at zero by squaring and using polar coordinates.
This kernel has mass one and vanishing mass outside each neighborhood
of zero as $\eta\downarrow0$. Continuity of $\phi_j$ and absolute
integrability of its transform prove the asserted inversion.

Let $E_j=\id[H\in[j-2,j+2]]$, $C_j=[B,\phi_j(H)]$ and
$V_z=e^{\ii zH}V$ for real $z$. Since $(I-E_j)C_j(I-E_j)=0$,
\[
 C_j=E_jC_j+(I-E_j)C_jE_j,\qquad
 \norm{V_z^*C_jV_z}\le2\norm{E_jV}\,\norm{C_j}.
\]
Use \eqref{eq:tails} with $t=\max(0,|j|-2)$ and
\eqref{eq:localized}. The resulting series over $j$ converges to an
absolute bound independent of $z$. Since $\sum_j\phi_j(H)=H$, it
bounds $\norm{V_z^*[B,H]V_z}$. Now integrate
\[
             \frac{\mathrm d}{\mathrm dz}(V_z^*BV_z)
                         =\ii V_z^*[B,H]V_z
\]
from zero to $\eps$. Each compressed change in \eqref{eq:rotate} has
norm $O(\eps)$. Average by \eqref{eq:pinch}, rescale the adversary by
a constant times $1/\eps$, and use Theorem~\ref{th:adv}. This proves
\eqref{eq:orlong}. The localization step uses only the phase estimate
and the centered spectral tails of this embedding. Such centering is
not automatic for a general inner adversary.

\begin{proof}[Conclusion of Theorem~\ref{th:allOR}]
If $m\le p$, use $q=\ceil{p/\sqrt m}$ in \eqref{eq:orany} and the
same split in $S_p$. Its inner width is at least $\sqrt m/2$, so
the inner cost is $O(m^{1/4})$. If $m\ge p$, use $q=\ceil{\sqrt p}$
in both places. The split costs $O(Q_q(f)\sqrt{m/\sqrt p})$ and
\eqref{eq:orlong} supplies the factor $\sqrt{m/p}$ in the denominator.
The case $m=p$ follows already from \eqref{eq:orany}. Finally,
complementing raw inputs and replacing $f(x)$ by $f(\id-x)$ transfers
the estimates to AND, since bit complementation preserves every depth.
\end{proof}

\section{The upper direction holds without a logarithm}\label{sec:upperall}
Theorem~\ref{th:upper} avoids amplification over the outer depth.
We now remove the remaining logarithm in the batch width. The main
step is to control the sign of a sum of inner answers even when a
bounded-error inner algorithm has a different bias on each input.

\begin{theorem}[Uniform upper bound]\label{th:upperall}
For Boolean $f,g$ with the block promises of \secref{sec:intro},
there is an absolute $C$ such that for every $1\le q\le p$,
\begin{equation}\label{eq:bestupper}
 T_p(f,g)\le C Q_q(f)Q_{\ceil{p/q}}(g),\qquad T_p(f,g)\le C S_p(f,g).
\end{equation}
\end{theorem}

We use a bounded random variable whose expectation removes the bias
of the inner computation exactly. Its preparation uses a variable
number of copies. The second moment of this number will bound an
operator norm on the subspace actually reached. All limits will be
taken in inequalities for fixed finite matrices. The algorithm that
finally computes the composition has bounded worst-case depth.

\subsection{Producing an affine mean on the two acceptance intervals}
\begin{lemma}\label{lem:debias}
Let $a$ be the acceptance probability of a Boolean algorithm with
error at most $1/3$, and let $b$ be the true answer. There is an
absolute $L>1$ such that for every $0\le\beta\le1$ a sequence of
finite flag preparations has means converging uniformly on legal
inputs to $1/2+\beta b/(4L)$. In each preparation a label chosen
independently of the input specifies a number $N$ of independent
copies of the algorithm. The second moment $\E N^2$ is bounded by
an absolute constant, uniformly over the sequence.
\end{lemma}
\begin{proof}
Choose a fixed smooth function $F:[0,1]\to[0,1]$ equal to zero
on $[0,1/3]$ and one on $[2/3,1]$. For example integrate
$\exp(-1/((x-1/3)(2/3-x)))$ on the middle interval from its left
endpoint, normalizing the total integral to one. The integrand and
all its derivatives tend to zero at both endpoints since exponential
decay dominates each power of the inverse distance.

For $T_j(\cos v)=\cos(jv)$ expand
\begin{equation}\label{eq:cheb}
 F(a)=\sum_{j\ge0}c_jT_j(2a-1),\qquad
 |c_j|=O((1+j)^{-20}).
\end{equation}
Indeed $F((1+\cos v)/2)$ is smooth, even and periodic. Integrating
its cosine coefficients by parts twenty times gives the bound, with
boundary terms canceling on a full period. To see equality, the
arithmetic means of the Fourier partial sums are convolutions in
normalized circle measure with
$m^{-1}|\sum_{k=0}^{m-1}e^{\ii kv}|^2$, by expanding the square.
These nonnegative kernels have integral one and are $O(1/m)$ outside
any fixed neighborhood of zero by the geometric formula. Uniform
continuity gives uniform convergence of the means to the function,
and absolute convergence gives the same limit for the series.

For $N_j=64(1+j)^6$, consider the Bernstein averaging operator
\[
        (\mathcal B_N u)(a)=\E_{K\sim{\rm Bin}(N,a)}u(K/N)
\]
on polynomials of degree at most $j$, with $N=N_j$. It preserves
that space because falling factorials $(K)_l$ have expectations
$(N)_l a^l$, by counting ordered distinct successful trials, and
ordinary powers are linear combinations of falling factorials of no
higher degree. A polynomial of degree at most $j$ and uniform norm at
most one on $[0,1]$ has shifted Chebyshev coefficients of modulus at
most two by the cosine integral. The expansion stops at $j$, since
powers of $\cos v$ have no higher frequencies. Each shifted $T_k$ has
derivative bounded by $2k^2$, by differentiating with $2a-1=\cos v$
and using $|\sin(kv)|\le k|\sin v|$ from the addition formula, with
continuity at the endpoints. It follows that
$\norm{u'}_\infty\le4(j+1)^3$. The mean absolute deviation of $K/N$
is at most $1/(2\sqrt N)$ by its variance. Therefore
\[
 \norm{I-\mathcal B_{N_j}}_{\infty\to\infty}\le1/4,\qquad
 u_j=\mathcal B_{N_j}^{-1}\big[T_j(2\,\cdot-1)\big],\qquad
 \norm{u_j}_\infty\le 4/3<2 ,
\]
where the inverse is the norm-convergent geometric series.

Set $L=1+\sum_j|c_j|$. For a finite cutoff $J_0$ choose
$j\le J_0$ with probability $|c_j|/L$ and assign the remaining mass
to a null choice. On label $j$ use $N_j$ copies and let $K$ count
their accepting answers. Prepare a flag of conditional probability
\[
               \frac12+\frac{\beta\,\operatorname{sgn}(c_j)}4
                              u_j(K/N_j).
\]
This lies in $[0,1]$. On the null choice use a fair flag and no copies.
The mean is $1/2+\beta\sum_{j\le J_0}c_jT_j(2a-1)/(4L)$ and tends
uniformly to $1/2+\beta F(a)/(4L)$. The error guarantee gives $F(a)=b$.
Finally $\E N^2\le L^{-1}\sum_j|c_j|N_j^2<\infty$ by
\eqref{eq:cheb}. Label superpositions with square-root amplitudes,
coherent counts and conditional rotations implement these distributions
unitarily, keeping labels and work registers.
\end{proof}

\subsection{A commutator bound for a parity of inner answers}
We prove a slightly more general form allowing more blocks than query
slots. This will handle the full vector of independent answers.

\begin{lemma}\label{lem:innersign}
Let $q,p\ge1$, $r=\ceil{p/q}$ and $D=Q_r(g)$. For any Hermitian $A$
on legal raw inputs obeying the width-$p$ masks, and any set $I$ of
at most $q$ blocks, put $\sigma_I(x)=(-1)^{\sum_{i\in I}g(x^i)}$.
Then
\begin{equation}\label{eq:innercomm}
            \norm{[A,D_{\sigma_I}]}\le C D\max\{1,q/p\}.
\end{equation}
The same bound applies to $\norm{A\odot\Delta_{g,I}}$ for
$\Delta_{g,I}(x,y)=\id[\bar x_I\ne\bar y_I]$.
\end{lemma}
\begin{proof}
A constant $g$ is immediate. Assume $D\ge1$ and write
$\kappa=\max\{1,q/p\}$. Pad $I$ to $q$ positions with known zero
answers and choose one of the positions uniformly. On that position
use Lemma~\ref{lem:debias} for an optimal width-$r$ algorithm, or
the constant zero algorithm on a padded position. For fixed $\beta$
the resulting mean $\mu_{J_0}(x)$ tends to
\begin{equation}\label{eq:affine}
             \mu(x)=\frac12+\frac{\beta}{4Lq}
                                 \sum_{i\in I}g(x^i).
\end{equation}

\emph{Cost on the reached subspace.}
For $b$ simultaneous flags take $b=1,q$ or $2^{28}q$. A label $\lambda$
specifies all positions and copy counts $N_1,\ldots,N_b$, with sum
$K_\lambda$. It does not include any output record. After this label
is fixed, each layer of all chosen copies can be split into batches of
$p$ slots, with idle or known queries padded. The fixed-label unitary
$W_\lambda$ after label preparation needs at most
\[
 D\ceil{rK_\lambda/p}
       \le D\kappa(1+2K_\lambda/q)
\]
rounds, using $r\le2p/q$ for $q\le p$ and $r=1$ otherwise. This also
bounds the inverse cost. Thus the commutator of either unitary with
$A\otimes I$ has norm at most twice the right side.

Set $W=\bigoplus_\lambda W_\lambda$, controlled by the labels.
Let $V$ denote the input-controlled isometry of the actual computation
up to this use of $W$. Suppose the probability of each label is its
initial probability $p_\lambda$ on every basis input. Since the input
register is retained, for \emph{every} input-space vector $v$ the
component of $Vv$ on this label has squared norm $p_\lambda\norm v^2$.
The commutator is block diagonal in the labels. Consequently
\begin{align}
 \norm{[A\otimes I,W]Vv}^2
 &\le 4D^2\kappa^2\sum_\lambda p_\lambda(1+2K_\lambda/q)^2\norm v^2
 \nonumber\\
 &\le C D^2\kappa^2\norm v^2 .\label{eq:second}
\end{align}
Indeed $K_\lambda^2\le b\sum_iN_i^2$, every second moment is bounded
and $b/q\le2^{28}$. The same estimate holds at an inverse use when
its actual prefix has the stated label probabilities.

\emph{Checking the prefixes.}
Use the finite preparation in Lemma~\ref{lem:phaseprobe}. The initial
label preparation $L_0$ for a group is free, and the full preparation
has order $WL_0$. The preliminary flags are kept. Each subsequent
fresh group starts with independent labels. In the fresh probe,
between $W$ and its inverse the controlled reflection acts on the
success flag and an extra qubit using the preliminary mean, leaving the
label untouched. In particular, $W$ and this reflection preserve the
norm in each label subspace, also when the preliminary registers are
in superposition. The inverse has order $L_0^*W^*$, so the free
inverse label preparation occurs only \emph{after} the costly inverse.
The reflection about the initial state is later still.
Thus \eqref{eq:second} applies at every forward and inverse use.

\emph{From preparations to an exact sign.}
Let $S_\pm$ be the two isometries from input space to input and
workspace for the overlap. Telescope
$(A\otimes I)S_\pm-S_\pm A$ through the product of unitaries.
Each summand has the genuine prefix on the right of its commutator
and a norm-one suffix on the left. Free operations contribute zero.
There are only three costly groups, counting the inverse, so
\eqref{eq:second} gives norm $O(D\kappa)$. In the overlap
$S_-^*S_+=D_{a_q(\mu_{J_0})}$ insert $S_-^*(A\otimes I)S_+$ between
the two products defining the commutator. The two isometry bounds
give $\norm{[A,D_{a_q(\mu_{J_0})}]}=O(D\kappa)$. The same argument
with a single flag isometry $S$ and $S^*\Pi S=D_{\mu_{J_0}}$ applies
because $\Pi$ acts only on workspace.

Lemma~\ref{lem:phaseprobe} now gives
$\norm{[A,D_{\exp(\ii q\mu_{J_0})}]}=O(D\kappa)$ uniformly in $J_0$.
Pass to the limit on the finite input domain. Choose the fixed integer
$l=\ceil{4\pi L}$ and use $\beta=4\pi L/l$. By \eqref{eq:affine},
the $l$th power of the limiting phase is
$e^{\ii lq/2}\sigma_I(x)$. Telescoping its $l$ factors gives
\eqref{eq:innercomm}. Finally, average the sign conjugations for all
subsets of $I$ as in \eqref{eq:pinch}, now on the inner answer vectors.
This proves the mask statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:upperall}]
Fix $q\le p$ and $r=\ceil{p/q}$, so $\kappa=1$. Take a feasible adversary $A$ for
$f\circ g$ at width $p$. Take the optimal vectors in \eqref{eq:dual}
for $f$ at width $q$, and define $V_I\ket x=\ket x\otimes v_{\bar x,I}$.
Then
\[
 A=\sum_I V_I^*\big((A\odot\Delta_{g,I})\otimes I_{\rm work}\big)V_I,
 \qquad \left\|\sum_I V_I^*V_I\right\|\le\adv_q(f).
\]
The identity holds entrywise on opposite outputs by the vector equations
and elsewhere by the support of $A$. The norm bound is the diagonal
budget of those vectors. Regard the sum as the compression by the column
operator with components $V_I$ of a block diagonal operator.
Lemma~\ref{lem:innersign} bounds the latter by $C Q_r(g)$. Thus
$\adv_p(f\circ g)\le C Q_r(g)\adv_q(f)$. Apply Theorem~\ref{th:adv}
and minimize over $q$. All uses of the inner algorithm were on legal
blocks. Neither the limit in the proof nor the variable copy count is
used as a stopping rule for the final algorithm.
\end{proof}

\subsection{Direct sums and outer functions of linear sequential cost}
At $p=1$ the vector assertion is the sequential direct-sum theorem of
Lee, Mittal, Reichardt, \v{S}palek and Szegedy
\cite[Corollary~5.3, eq.~(5.1) in the full text]{LMRSS}.
It gives $\Theta(tQ_1(u))$ queries at bounded joint error even for
finite output alphabets. Buhrman, Newman, R{\"o}hrig and de Wolf
\cite[Corollary~3]{BNRW} proved the Boolean upper bound by robust
recovery. Ambainis, Childs, Le Gall and Tani \cite[\S3]{ACLT}
proved a direct sum for the adversary bound. Blanchi \cite{Blanchi}
studies finer sequential asymptotics for fixed $u$ as $t$ grows.

Serializing each width-$p$ round costs at most $p$ queries. The
sequential direct sum therefore gives $\Omega(tQ_1(u)/p)$ rounds
for the vector, and sequential composition with parity
\cite{Rei,LMRSS} gives the same lower bound for parity. This is sharp
for $t\ge p$. For $t<p$ it can fall short. For example, if $p=t^2$
and $u=\OR_p$, then $tQ_1(u)/p=\Theta(1)$ whereas
$Q_t(u)=\Theta(\sqrt t)$ by \secref{sec:basic}.

Our contribution is the uniform dependence on width. We prove the
parallel lower bound with $Q_{\ceil{p/t}}(u)$ and a matching upper
bound that keeps the probability of \emph{any} wrong coordinate at
most $1/3$ without amplifying each copy separately.

\begin{theorem}[Direct sum and parity]\label{th:direct}
For a nonconstant Boolean function $u$ and $t,p\ge1$ put
\[
      \mathcal D_{p,t}(u)=\max\{1,t/p\}\,Q_{\ceil{p/t}}(u).
\]
On $t$ independent blocks, computing the entire vector of $u$-values
with joint error at most $1/3$, or just its parity, takes
$\Theta(\mathcal D_{p,t}(u))$ rounds. For any $t$-bit Boolean outer
function $v$ with $Q_1(v)\ge c t$, where $c>0$ is fixed,
\begin{equation}\label{eq:linearouter}
 Q_p(v\circ u)=\Theta(S_p(v,u))=\Theta(\mathcal D_{p,t}(u)).
\end{equation}
The functions may have individual promises. The vector problem uses
the full product of the inner domain.
\end{theorem}
\begin{proof}
For the upper bound on $S_p(v,u)$ take $q=\min(t,p)$ and read every
outer coordinate in $\ceil{t/q}$ rounds. Theorem~\ref{th:upperall}
then bounds the composition.

To obtain all outputs, put $y_i=u(x^i)$. For each fixed
$s\in\F^t$ consider the Boolean function $s\cdot y$. If $A$ is a
feasible adversary for this function, its conjugate by the output
sign is $-A$, so its commutator with that sign has norm $2\norm A$.
Lemma~\ref{lem:innersign} with $q=t$ and Theorem~\ref{th:adv} give
a common $O(\mathcal D_{p,t}(u))$ depth bound for every $s$, also
when $t>p$. Amplify to error $\eta\le1/100$ by a fixed number of
repetitions. Pad the finitely many purified algorithms to a common
depth, and control every free operation and query routing on $s$.
This makes one controlled unitary, since each padded layer uses the
same bit oracle.

Start with a uniform superposition of $s$. Compute, apply a sign to
the output and uncompute. For fixed $s$ the incorrect component just
before the sign has norm at most $\sqrt\eta$. Hence the state after
uncomputation differs from the ideal signed initial state by at most
$2\sqrt\eta$. Orthogonal controls give the same bound on the whole
superposition. Applying the Walsh transform recovers $\ket y$ in the
ideal case, since $2^{-t}\sum_s(-1)^{s\cdot(y+y')}=\id[y=y']$.
The actual probability of any wrong vector is at most $4\eta$. To use
this as a clean approximate vector oracle, XOR the decoded register
into a target and reverse the preparation. Replacing the prepared
state by its ideal value before and after copying costs at most
$4\sqrt\eta$ in norm, uniformly on each input fiber and hence on their
orthogonal direct sum.

For the lower bound set $r=\ceil{p/t}$ and use the lift
\eqref{eq:lift} with an optimal width-one outer adversary and the
inner adversary normalized at width $r$. Its norm is $\adv_1(v)$.
For a batch of $s_i$ raw bits in block $i$, partition these bits into
groups of at most $r$ within each block. Pinch the lifted matrix to
agreement on each group in turn. In a single step on block $i$, the
change is zero for equal logical symbols there. On the opposite-symbol
factor the change has norm at most $1/\adv_r(u)$ by the width-$r$
mask. Previous agreement filters on that factor commute entrywise
with the new difference mask and can only contract its norm. The other
factors are unchanged contractions with identity diagonal blocks.
Use the compression argument of Lemma~\ref{lem:lower} with the outer
singleton mask at $i$ and the rescaled changed cross block. Each step
therefore costs at most $1/\adv_r(u)$ in operator norm.

The telescoped difference is the full raw mask. For $t\le p$ the number
of steps is at most $\sum_i\ceil{s_i/r}\le p/r+t\le2t$. For $t>p$
it is at most $p$, since $r=1$. Rescaling the lift and applying
Theorem~\ref{th:adv} gives
\[
 Q_p(v\circ u)=\Omega\left(
            \frac{Q_1(v)Q_r(u)}{\min\{p,t\}}\right).
\]
This proves the lower bound in \eqref{eq:linearouter} and also the
corresponding one for $S_p$ by Theorem~\ref{th:upperall}. Apply it to
parity using Lemma~\ref{lem:basics}. Any correct vector yields a correct
parity with no further queries, proving the remaining lower bound.
\end{proof}

Section~\ref{sec:forced} shows how to force this cost at each
successive step of an address path. For the matching upper bound
one can apply Theorem~\ref{th:upperall} once to the entire path.

\section{The optimal bound without depth restrictions}\label{sec:all}
The endpoint argument in \secref{sec:general} loses a factor when both
depths grow and neither function has much parallel speedup. A balanced
split suffices for the full square-root bound.

\begin{theorem}[Balanced product lower bound]\label{th:all}
Let $r=\ceil{\sqrt p}$. For nonconstant Boolean $f,g$, including
functions with promises, one has
\begin{equation}\label{eq:balanced}
 T_p(f,g)\ge\frac{c\,Q_r(f)Q_r(g)}{\sqrt p} .
\end{equation}
In particular,
\begin{equation}\label{eq:range}
 \frac{S_p(f,g)}{C\sqrt p}\le T_p(f,g)\le C S_p(f,g)
\end{equation}
with an absolute constant $C$.
\end{theorem}

Write $D=Q_r(g)$. A raw batch can change the signs on $p$ distinct
factors of the lift \eqref{eq:lift}. Charging $O(1/D)$ for each block
separately would cost $O(p/D)$. We need a total charge $O(\sqrt p/D)$.
For moderate $D$ we can afford the additive constant in
Lemma~\ref{lem:phase}. For larger $D$ even a constant can be too
expensive. We will arrange that most of each change points out of the
embedded space, so that squared norms add. Rotations within those
spaces could instead add coherently across the blocks.

\subsection{A bound using the sequential inner cost}
Let $E_b$ be the space with basis indexed by $g^{-1}(b)$, $b=0,1$.
In the lift \eqref{eq:lift} we allow any contraction $C:E_1\to E_0$
as the cross block, using $C^*$ in the reverse direction. The
compression argument with adjoints shows that the norm of the lift
equals $\norm A$ for $\norm C=1$, where $A$ is the outer adversary.
For the local estimate assume that $A$ is feasible at some positive
width, so $\norm{A\odot\Delta_{\{i\}}}\le1$ at every site.
If the cross block at a single site
$i$ changes by $L$, the lift changes in norm by at most $\norm L$.
For $\norm L>0$, divide the difference by $\norm L$ and use the
compression with outer matrix $A\odot\Delta_{\{i\}}$ and cross block
$L/\norm L$ there. All other sites may have arbitrary contractions.

Complex Hermitian witnesses are allowed. Conjugate by diagonal phases
to make an eigenvector of maximal absolute eigenvalue real. Entrywise
real part now preserves that Rayleigh quotient and cannot increase a
real masked norm, by averaging with the complex conjugate. Thus the
bounds transfer to \eqref{eq:adv}.

\begin{proposition}\label{prop:moderate}
For all positive integers $p,q$ and the functions of Theorem~\ref{th:all},
\begin{equation}\label{eq:moderate}
                    T_p(f,g)\ge c\,\frac{Q_q(f)}{1+p/(qQ_1(g))}.
\end{equation}
\end{proposition}
\begin{proof}
Take an optimal width-$q$ outer adversary $A$ and divide an optimal
width-one inner adversary by $\adv_1(g)$ to obtain a symmetric matrix
$B$ of norm one. Let $e_b:E_b\to E_0\oplus E_1$ be the coordinate
inclusions. Use the embeddings
\[
                   V_0=e_0,\qquad V_1=e^{\ii\pi B/2}e_1 .
\]
Even powers of $B$ have zero cross block. Thus $V_0^*V_1$ is the
cross block of $\ii\sin(\pi B/2)$, of norm one since on a matched
unit singular pair $B$ interchanges the two vectors. The lift $K$
has norm $\norm A$.

For a sign given by a subset of a raw batch, let $P_i$ be its parity
sign on block $i$ and $s_i$ the number of selected positions there.
Conjugation of $K$ replaces $B$ by $P_iBP_i$ at that site, since
$P_i$ preserves the two classes. Telescoping its singleton signs gives
$\norm{P_iBP_i-B}\le2s_i/\adv_1(g)$. We obtain the new second embedding
from $V_1$ by applying
\[
         U_i=e^{\ii\pi P_iBP_i/2}e^{-\ii\pi B/2}.
\]
Scaling both exponents by $t$ and differentiating puts
$\ii\pi(P_iBP_i-B)/2$ between two unitaries. Integrating from zero
to one gives $\norm{U_i-I}\le\pi s_i/\adv_1(g)$. Each principal
eigenangle has magnitude at most $(\pi/2)\norm{U_i-I}$ by the chord
bound for sine. Apply these rotations controlled on the logical one
symbols. The sum of angle bounds is $O(p/Q_1(g))$ by
Theorem~\ref{th:adv}. As in \eqref{eq:rotate} the change of the lift
is a compression of a unitary conjugation difference. The product
form of Lemma~\ref{lem:phase} bounds its norm by
$O(1+p/(qQ_1(g)))$. Average signs by \eqref{eq:pinch}, rescale $K$
and apply Theorem~\ref{th:adv}.
\end{proof}

Fix a sufficiently large absolute $\kappa_0$, specified below. For
$D\le \kappa_0r$, \eqref{eq:moderate} with $q=r$ and $Q_1(g)\ge D$
gives $T_p\ge cQ_r(f)D/(D+p/r)$, proving \eqref{eq:balanced}.
For the rest of the proof set
\[
                     \tau=\kappa_0/D,\qquad 0<\tau\le1/r.
\]

\subsection{An inner witness at several scales}
For $P$ a parity sign on $s$ positions of one block, write $P_b$
for its restriction to $E_b$. We seek a contraction whose change
under each sign is small even in directions nearly preserving norm.
Here is the choice of exponents. At distance $d$ from the spectral
endpoints we will smooth the witness so that its defect is of order
$d^{3/4}$. To divide by this defect and sum dyadically, a velocity
of order $\tau d^{3/4}$ would be borderline. Taking $h\asymp d^{-1/8}$
in the next test gives order $\tau d^{7/8}$ down to the scale
$d^{7/8}=s/r$. The remaining $O(\tau s/r)$ can be summed over the
blocks of a batch.
The imaginary coefficient in the following constraints will control
rotations between the two ends of the spectrum of a Hermitian matrix.

\begin{lemma}\label{lem:complex}
There is a complex rectangular matrix $C:E_1\to E_0$ of norm one
such that for all
$1\le s\le r$, every such $P$ and every power of two $1\le h\le2r$,
\begin{equation}\label{eq:complex}
 \norm{\eta C+\ii(C-P_0CP_1)}
       \le\eta+2\tau(h^{-7}+s/r),\qquad \eta=\tau h .
\end{equation}
\end{lemma}
\begin{proof}
\emph{The dual problem.}
The rows of $C$ are indexed by $g^{-1}(0)$ and its columns by
$g^{-1}(1)$. Maximize $\norm C$ subject to $\norm C\le1$ and
\eqref{eq:complex} with the coefficient $2$ replaced by $1$.
Write $b_*$ for the maximum. Index the tests by $j=(P,h)$, keeping
different subsets as separate labels. Parameters $s,h,P,\eta$ inside
sums refer to the corresponding test. Equivalently $b_*$ is the
minimum of the largest diagonal entry of
\[
                 R+\sum_j[\eta+\tau(h^{-7}+s/r)]Z_j
\]
over Hermitian positive semidefinite matrices $R,Z_j$ on the domain of
$g$, subject to
\begin{equation}\label{eq:complexdual}
 1=R_{xy}+\sum_j\big(\eta-\ii(1-P(x)P(y))\big)(Z_j)_{xy}
                  \qquad(g(x)=0,\ g(y)=1).
\end{equation}

To verify the equivalence, use the cone in Lemma~\ref{lem:dual}
with these cross equations and weighted diagonal sums. The weights
are positive, so the closedness argument applies. Putting the desired
cross entries in $R$ and adding a large diagonal gives feasibility.
For a filter $F$ of cost $w$, pairing a cross equation with $W$ by
$2\operatorname{Re}\sum_{xy}\overline{W_{xy}}\,F_{xy}Z_{xy}$ gives
the upper right block $-W\odot\overline F$ in \eqref{eq:dualblock},
with diagonal blocks multiplied by $w$. The all-ones filter of cost
one forces the same vanishing at zero weights as before. Dividing out
the diagonal factors gives $\norm C\le1$ and
$\norm{\eta C+\ii(C-P_0CP_1)}\le\eta+\tau(h^{-7}+s/r)$, respectively.
The objective is $2\operatorname{Re}\sum W_{xy}$ after normalization.
Independent diagonal phases make both singular vectors nonnegative
without changing these constraints. The last argument of
Lemma~\ref{lem:dual} therefore gives exactly the claimed equality.

Suppose $b_*\le1-1/(8r^2)$ and take a minimizing solution. Put
\begin{equation}\label{eq:deficit}
 \rho=R+\sum_j\eta Z_j,\qquad
 \delta_x=1-\rho_{xx}\ge\frac1{8r^2}
                      +\tau\sum_j(h^{-7}+s/r)(Z_j)_{xx}.
\end{equation}
For $\lambda>0$ define the possibly indefinite matrix
$X_\lambda=\rho-\lambda\sum_j(Z_j-PZ_jP)$. On an opposite-output
pair in the order of \eqref{eq:complexdual} put $H=1-\rho_{xy}$.
Then $\operatorname{Re}H>0$ by Cauchy--Schwarz and
\begin{equation}\label{eq:Xlambda}
                  1-(X_\lambda)_{xy}=(1+\ii\lambda)H .
\end{equation}
Indeed \eqref{eq:complexdual} says
$\sum_j(Z_j-PZ_jP)_{xy}=\ii H$. The sign of this identity uses
the order $g(x)=0,g(y)=1$.
We will use it to represent the constant one by the masks in
\eqref{eq:dual} at cost $O(1/\tau)$. The main risk is to pay
a constant at each of logarithmically many scales. We choose the
parameter $\lambda$ according to the two diagonal deficits and the
scale of an integral.

\emph{An integral on each pair.}
For $0<u\le1$ let $F_u(y)=u/(1+u-y)$, applied entrywise below.
With the cross indices suppressed, elementary integration and
\eqref{eq:Xlambda} give
\begin{align}
 1&=\frac{H}{1+H}+\int_0^1\frac{uH}{(u+H)^2}\,\frac{\mathrm du}{u},
       \label{eq:multiscale}\\
 \frac{uH}{(u+H)^2}
  &=\frac{F_u(\rho)-F_u(X_\lambda)}{\ii\lambda}
                      \left(1+\ii\lambda(1-F_u(\rho))\right).
       \label{eq:resolvent}
\end{align}
Indeed the first factor in \eqref{eq:resolvent} equals
$uH/((u+H)(u+(1+\ii\lambda)H))$. For the term $H/(1+H)$ take
this factor at $u=1$ with multiplier $1+(1+\ii\lambda)H$.
All denominators involving $X_\lambda$ for our choices below are
nonzero by the norm estimates that follow.

Both multipliers have ordinary factorization cost $O(1)$ for
$\lambda\le2$, in the terminology of \secref{sec:general}.
Indeed $\rho$ is a Gram matrix of diagonal at most one and
$F_u(\rho)$ is a convex combination of its entrywise powers, including
the all-ones matrix. Tensoring an ordinary factorization with the
vectors for each mask multiplies their cost by at most that of the
ordinary factorization. It remains to bound the difference quotient.

\emph{Separating the diagonal deficits.}
Group zero-inputs by $a/2<\delta_x\le a$ and one-inputs by
$b/2<\delta_y\le b$ for $a,b\in\{1,1/2,1/4,\ldots\}$. On each
nonempty rectangle choose
\[
 A_0=1+u/a,\qquad A_1=1+u/b,\qquad
 v=\sqrt{A_0/A_1},\qquad L=\max\{1,(A_0A_1)^{1/32}/2\},\qquad
 \lambda=\tau L.
\]
Here $A_0,A_1\le1+8r^2$, so $\lambda\le2$ by $\tau\le1/r$.
Since \eqref{eq:resolvent} holds entrywise, $\lambda$ may depend on
the rectangle and on $u$. This freedom is confined to the contradiction
that bounds $b_*$ from below. Normalizing a single maximizer then gives
one witness $C$ for all signs and scales, fixed before any raw batch
is chosen.

Construct vectors in a direct sum of spaces that have cross inner
product $\rho_{xy}$ before applying signs to the two vectors and
$(X_\lambda)_{xy}$ afterwards. In each summand of weight $w$ use
Gram vectors for its matrix multiplied by $\sqrt w$. The $R$ summand
has weight one and is idle. For $Z_j$ use two summands, one idle
of weight $(\eta-\lambda)_+$ and one active of weight
$\min\{\eta,\lambda\}$, where the active summand applies $P$.
If $\lambda>\eta$, add two more summands each of weight $\lambda-\eta$.
One is active with sign $P$, the other idle with the one-input vectors
negated. In both extra summands scale the zero side by $\sqrt v$
and the one side by $1/\sqrt v$. The extra terms cancel initially.
After the signs the total contribution of label $j$ is precisely
$(\eta-\lambda)Z_j+\lambda PZ_jP$ on this rectangle. Reciprocal
scaling lets us use different norm budgets on the two sides.

For a zero-input $x$ let $m_x$ be the squared norm of this direct sum
and $b_x$ the sum of its squared norms in active summands weighted by
$s/r$. With $z_{xj}=(Z_j)_{xx}$ we have
\begin{align}
 m_x&=1-\delta_x+2v\sum_j(\lambda-\eta)_+z_{xj}
      \le 1-\delta_x+(u+\delta_x)/4,\label{eq:scalemass}\\
 b_x&\le (1+v)L\delta_x .\label{eq:scalecost}
\end{align}
For $L=1$ no extra summands occur. Otherwise only $h<L$ contributes
to the extra mass. Since $L\le L^8h^{-7}$ there, \eqref{eq:deficit}
bounds this mass by $2v L^8\delta_x$. Now
$2vL^8/A_0=(A_0A_1)^{-1/4}/128$ and $A_0\delta_x\le u+\delta_x$.
The active weights at $x$ are at most $(1+v)\tau L$ per label,
giving \eqref{eq:scalecost} by \eqref{eq:deficit}. The bounds at $y$
use $1/v$ and $A_1$ in place of $v$ and $A_0$.

\emph{Charging a word of signs.}
Both arguments of $F_u$ have modulus at most $\sqrt{m_xm_y}<1+u$
on this rectangle. Expand $F_u$ in powers with coefficients
$u/(1+u)^{k+1}$ for $k\ge0$. For the difference of the $k$th powers
take the $k$th tensor power of the direct sum and retain each word of
summand labels. If the active signs in the word involve $m$ positions
with multiplicity, apply them in $\ceil{m/r}$ batches. Every sign
acts as a scalar on each input in the word, preserving its vector norm.

For one such step with queried set $I$, let $\xi_x,\xi'_x$ be the
word vectors before and after the step. The difference of Gram entries
vanishes when $x_I=y_I$. On opposite outputs the difference equals
the Gram entry of $\xi_x\oplus(-1)^{g(x)}\xi'_x$, of squared norm
$2\norm{\xi_x}^2$. Multiplying by $\Delta_I$ therefore gives exactly
the required difference. Telescoping the steps and taking direct sums
over words represents the $k$th difference. This argument is purely
a factorization of entries and requires no input-dependent state
preparation.

The total word mass at $x$ is $m_x^k$. Weighted by $m/r$ it is
$k m_x^{k-1} b_x$, by choosing the contributing letter. Use
$\ceil{m/r}\le1+m/r$ and sum the series, with the constant difference
zero. The squared vector cost at $x$ for $F_u(\rho)-F_u(X_\lambda)$
is at most
\[
  2\left(\frac{u}{1+u-m_x}+\frac{u b_x}{(1+u-m_x)^2}\right).
\]
By \eqref{eq:scalemass} the denominators before squaring are at least
$3(u+\delta_x)/4$. Divide by $\lambda$, put the scalar phase on one
side, and multiply by either bounded factor from \eqref{eq:resolvent}
or the term at $u=1$. The resulting cost is bounded by
\begin{equation}\label{eq:oneside}
 \frac{c_1}{\tau}\frac{u}{u+a}
       \left(\frac1L+\frac1{A_0}+\frac1{\sqrt{A_0A_1}}\right)
 \le\frac{c_2}{\tau}\frac{u}{u+a}A_0^{-1/32}.
\end{equation}
Here $\delta_x/(u+\delta_x)\le1/A_0$, $v/A_0=1/\sqrt{A_0A_1}$
and $1/L\le2(A_0A_1)^{-1/32}$. At $y$ interchange the two classes.

\emph{Summing the costs.}
Balance the two uniform bounds $M_0,M_1$ on squared norms on a
rectangle by scaling the vectors on the zero side by
$(M_1/M_0)^{1/4}$ and those on the one side by its reciprocal.
The resulting bound on either side is their geometric mean
\[
 \frac{c_2}{\tau}w(u,a)w(u,b),\qquad
 w(u,a)=\left(\frac{u}{u+a}\right)^{1/2}(1+u/a)^{-1/64}.
\]
Extend the vectors by zero outside their classes and take direct sums
over rectangles. For fixed $u$, the sum of $w(u,b)$ over dyadic $b$ is
uniformly bounded. Indeed the two tails are bounded termwise by
$(u/b)^{1/2}$ for $b\ge u$ and $(b/u)^{1/64}$ for $b\le u$.
The same estimates give
$\int_0^1 w(u,a)\,\mathrm du/u\le 2+64$ for each fixed $a$.
Thus on each input the total cost of \eqref{eq:multiscale}, including
the separate term at $u=1$, is at most $c_3/\tau$ for an absolute
$c_3$. All factors are measurable by their explicit constructions.
One can sum and integrate the positive semidefinite Gram matrices
separately for each mask. The diagonal bounds imply absolute convergence
of every entry by Cauchy--Schwarz. Taking real parts preserves positivity
over the reals and the final cross equations.

Each opposite-output pair belongs to one rectangle. Its cross
equation therefore receives exactly the two contributions in
\eqref{eq:multiscale}, irrespective of the choices of $\lambda$ on
other rectangles. By Lemma~\ref{lem:dual} and Theorem~\ref{th:adv}
this would imply
$D\le32c_3/\tau$, impossible on taking $\kappa_0>32c_3$. Thus
$b_*>1-1/(8r^2)$. Divide a maximizing matrix by $b_*$. For
$\epsilon=1/(8r^2)$ we have $\epsilon h\le1/(4r)\le s/(4r)$, so
$(h^{-7}+s/r+\epsilon h)/(1-\epsilon)\le2(h^{-7}+s/r)$.
This proves \eqref{eq:complex}.
\end{proof}

\subsection{A smooth path of contractions}
For a contraction $T$ put $D_L(T)=(I-TT^*)^{1/2}$ and
$D_R(T)=(I-T^*T)^{1/2}$. These factors vanish on matched singular
directions of singular value one. The next lemma expresses almost
all of a change as a sum with one of these factors on each side.

Let $C$ be the witness of Lemma~\ref{lem:complex}. Define
\[
 \mathcal B(T)=\begin{pmatrix}0&T\\T^*&0\end{pmatrix},\qquad
 \Phi(x)=\sqrt2\big((1+x)^{3/2}-(1-x)^{3/2}\big)-3x .
\]
The function $\Phi$ is odd, fixes $\pm1$ and is increasing on
$[-1,1]$. Indeed
$\Phi'(x)=(3/\sqrt2)(\sqrt{1+x}+\sqrt{1-x})-3$
is positive in the interior. Its ratio to $\sqrt{1-|x|}$ tends to
$3/\sqrt2$ at both ends and is positive and continuous elsewhere.
Integrating from the nearer endpoint gives
\begin{equation}\label{eq:smoothdef}
             \sqrt{1-\Phi(x)^2}\asymp (1-|x|)^{3/4},
\end{equation}
where $\asymp$ means comparison in both directions by absolute
constants. Write $C_*$ for the upper right block of $\Phi(\mathcal B(C))$.
The diagonal blocks vanish by oddness, since conjugation by
$Z=\diag(I_{E_0},-I_{E_1})$ negates $\mathcal B(C)$. Thus
$\norm{C_*}=1$ by the spectral theorem.

Fix one of the signs $P$ in \eqref{eq:complex} and write
\[
 \eps=s/r,\quad M=(C+P_0CP_1)/2,\quad O=(C-P_0CP_1)/2,\quad
 B=\mathcal B(M),\quad Y=\mathcal B(O).
\]
For $-1\le z\le1$ put $B_z=B+zY$ and let $C_z$ be the upper right
block of $\Phi(B_z)$. The matrices $B_z$ are contractions by convexity.
Thus $C_z$ traces a path of contractions from $C_*$ at $z=1$ to
$P_0C_*P_1$ at $z=-1$, by covariance under conjugation.

\begin{lemma}\label{lem:defects}
The path is continuously differentiable, with one-sided derivatives
at the endpoints. At every point one has
\begin{equation}\label{eq:defects}
  \frac{\mathrm d C_z}{\mathrm dz}
   =D_L(C_z)L_z+N_zD_R(C_z)+E_z,\qquad
   \norm{L_z},\norm{N_z}\le c_4\tau,\quad \norm{E_z}\le c_4\tau\eps .
\end{equation}
\end{lemma}
\begin{proof}
\emph{Near the endpoints of the spectrum.}
Divide \eqref{eq:complex} by $\eta$ and conjugate also by $P_0,P_1$.
This gives $\norm{M\pm(1+2\ii/\eta)O}\le1+2(h^{-8}+\eps/h)$.
Average each matrix with the opposite unperturbed contraction
$M\mp O$. In Hermitian block form the result is
\begin{equation}\label{eq:direction}
               \norm{B\pm\ii ZY/\eta}\le1+h^{-8}+\eps/h.
\end{equation}
In particular $\norm Y=O(\tau)$ by subtraction at $h=1$. The
matrix $\ii ZY$ is Hermitian and $ZB_zZ=-B_z$.

Fix $\eps^{8/7}\le d\le1$. Let $\Pi_d$ be the spectral projection of
$B_z$ onto $|x|\ge1-d$. Choose $h$ a power of two between
$d^{-1/8}$ and $2d^{-1/8}$. This is available since $\eps\ge1/r$.
Then $h^{-8}+\eps/h\le2d$ since $\eps\le d^{7/8}$. For a unit vector
$v$ in the range of $\Pi_d$ put $y=\norm{Yv}$. Squaring both
bounds in \eqref{eq:direction} on $v$ and averaging cancels the cross
term and gives
\[
   y^2/\eta^2\le(1+2d)^2-\norm{Bv}^2\le c_5(d+y).
\]
For the last step $\norm{B_zv}\ge1-d$ and
$\norm{(B-B_z)v}\le y$. Solving this quadratic yields
$y=O(\eta\sqrt d+\eta^2)=O(\tau d^{3/8})=O(d)$, using
$\eta\le2\tau d^{-1/8}$ and $\tau\le1/r\le \eps\le d^{7/8}$. Thus
\begin{equation}\label{eq:nearend}
                    \norm{Y\Pi_d}\le c_6\tau d^{3/8}.
\end{equation}

For $d\le1/2$ let $\Pi_d^\pm$ be the positive and negative pieces of
$\Pi_d$. On a unit vector $v$ in the positive piece,
$\ip{v}{Bv}\ge1-d-y$. Using both upper bounds in
\eqref{eq:direction} gives
$|\ip{v}{\ii ZYv}|\le\eta(3d+y)=O(\eta d)$.
The supremum is the norm of the Hermitian compression to this
piece. Since $\Pi_d^+Z=Z\Pi_d^-$, we have proved
\begin{equation}\label{eq:opposite}
                 \norm{\Pi_d^-Y\Pi_d^+}=O(\tau d^{7/8}).
\end{equation}
This is where the imaginary coefficient in the witness matters.
It controls an opposite-sign block even before smoothing.

\emph{Differentiating the path.}
Put $J_z=(\mathrm d/\mathrm dz)\Phi(B_z)$. We show
\begin{equation}\label{eq:smoothed}
              \norm{\Pi_dJ_z\Pi_d}=O(\tau d^{7/8})
                   \qquad(\eps^{8/7}\le d\le1).
\end{equation}
For $0\preceq A\preceq aI$ the spectral theorem gives
\[
 A^{3/2}=\frac1\pi\int_0^\infty t^{-1/2}A^2(A+tI)^{-1}\,\mathrm dt .
\]
For an eigenvalue $\alpha>0$ substitute $t=\alpha u^2$ and integrate
$2/(1+u^2)$ on the positive half-line. The zero eigenvalue is immediate.
Writing the rational factor as $A-tI+t^2(A+tI)^{-1}$ shows that its
derivative in direction $V$ is
\[
 V-t^2(A+tI)^{-1}V(A+tI)^{-1}.
\]
Its norm is at most $2\min(1,a/t)\norm V$, by subtracting on both
sides and using $\norm{I-t(A+tI)^{-1}}\le\min(1,a/t)$.
After multiplication by $t^{-1/2}$ this is integrable and gives
a bound $O(\sqrt a)\norm V$ for the derivative of the power.
The bound justifies differentiation and continuity along the positive
paths $I\pm B_z$, including one-sided derivatives, by dominated
convergence. At a fixed matrix the integral defines a linear map on
all directions. In an eigenbasis the two resolvents are diagonal.
Hence each block between spectral subspaces depends only on the
corresponding block of the direction, and on a spectral square one
may use the smaller bound for $a$ on that square.

Taking $a=2$ gives $\norm{J_z}=O(\tau)$, enough when $d\ge1/2$.
For $d\le1/2$ apply the full derivative bound to the Hermitian
direction retaining only the two opposite-sign blocks between
$\Pi_d^+$ and $\Pi_d^-$. Its norm is bounded by \eqref{eq:opposite}. On the
positive spectral square write $B_z=I-A$, $0\preceq A\preceq dI$.
In $\Phi(I-A)$ the term involving $A^{3/2}$ has derivative norm
$O(\sqrt d)$ per unit perturbation. The other terms have canceling
linear coefficients at $A=0$. Their derivative is $O(d)$, since
the binomial series of $(2I-A)^{3/2}$ has radius two and the
derivative of $A^k$ has norm at most $kd^{k-1}$ per unit direction.
Oddness gives the same bound on the negative square. Multiplying
$O(\sqrt d)$ by \eqref{eq:nearend} proves \eqref{eq:smoothed}.

\emph{Extracting the factors.}
Let $D_z=(I-\Phi(B_z)^2)^{1/2}$. Take $d=1,1/2,1/4,\ldots$ through
the last $d_*\ge \eps^{8/7}$. For each step $d\to d/2$ put
$S_d=\Pi_d-\Pi_{d/2}$. The difference between successive compressions is
\[
        \Pi_dJ_z\Pi_d-\Pi_{d/2}J_z\Pi_{d/2}
                       = S_dJ_z\Pi_d+\Pi_{d/2}J_zS_d .
\]
On the range of $S_d$, $d/2<1-|x|\le d$, so the inverse of $D_z$
there has norm $O(d^{-3/4})$ by \eqref{eq:smoothdef}. Factor $D_z$
out on the left in the first term and on the right in the second.
By \eqref{eq:smoothed} the coefficient norms are $O(\tau d^{1/8})$,
summable geometrically. The last compression has norm
$O(\tau d_*^{7/8})=O(\tau \eps)$ since $d_*<2\eps^{8/7}$. Starting from
$\Pi_1=I$ in this spectral decomposition gives $J_z=D_zL+ND_z+E$
with the required bounds. The diagonal blocks of $D_z$ are
$D_L(C_z),D_R(C_z)$ and its cross blocks vanish. Taking the upper
right block proves \eqref{eq:defects}.
\end{proof}

\subsection{A sum of centered local generators}
The spectral localization used for search also works for embeddings
with multidimensional ranges. The centering condition must hold as
an operator identity on each such range.

\begin{lemma}\label{lem:centered}
Let $A$ be Hermitian and obey the width-$r$ masks. Let $V$ act on
fiber $x$ by $\xi\mapsto\ket x\otimes(\bigotimes_i V_{i,x_i})\xi$,
where the $V_{i,b}$ are isometries into a common space for each $i$.
Let $H$ act on that logical fiber as the sum of Hermitian operators
$H_{i,x_i}$ on the separate auxiliary factors. Suppose
\[
 V_{i,b}^*H_{i,b}V_{i,b}=0,\qquad \norm{H_{i,b}}\le a_i,\qquad
                  \sum_i a_i^2\le1,\quad\sum_i a_i\le r .
\]
Then $\norm{V^*[A\otimes I,H]V}$ is bounded by an absolute constant.
\end{lemma}
\begin{proof}
For each $i$ the two local exponentials at frequency $\xi$ differ
in norm by at most $2|\xi|a_i$, by comparison with the identity.
Thus the relative eigenangles are bounded by $\pi|\xi|a_i$.
Lemma~\ref{lem:phase} for products gives \eqref{eq:Hphase} with
$B=A\otimes I$. By the secant line for $e^{\lambda t}$ on
$[-a_i,a_i]$ and the zero compression,
\[
 V_{i,b}^*e^{\lambda H_{i,b}}V_{i,b}
      \preceq\cosh(\lambda a_i)I\preceq e^{\lambda^2a_i^2/2}I.
\]
This includes $a_i=0$ directly. Tensor the positive inequalities
and sum over orthogonal logical fibers. The result
$V^*e^{\lambda H}V\preceq e^{\lambda^2/2}I$ holds on entangled
vectors as well. Taking $\lambda=\pm t$ bounds
$\norm{\id[|H|\ge t]V}$ by $\sqrt2\,e^{-t^2/4}$ for $t\ge0$.
Use the functions $\phi_j$ of \eqref{eq:localized} with this $H$.
The Fourier argument there uses only \eqref{eq:Hphase}. For
$E_j=\id[H\in[j-2,j+2]]$ the compressed commutator is bounded by
$2\norm{E_jV}C'(1+|j|)$, as in the proof of \eqref{eq:orlong}.
Summing this convergent bound proves the lemma.
\end{proof}

\subsection{Integrating the changes in the lift}
\begin{proof}[Proof of Theorem~\ref{th:all}]
It remains to prove \eqref{eq:balanced} in the regime $\tau\le1/r$.
Take an optimal width-$r$ outer adversary $A$ and the lift $K$ with
cross block $C_*$ from Lemma~\ref{lem:defects}. Fix the parity sign of
any subset of a raw batch. If $s_i$ positions are selected in block
$i$, the sign acts there by the restrictions $P_{i,0},P_{i,1}$, and
$\sum_i s_i\le p$. Conjugation of the lift replaces each cross block by
$P_{i,0}C_*P_{i,1}$, leaving equal-symbol blocks fixed.

For sites with $s_i>r$ split each sign into $\ceil{s_i/r}$ pieces.
By integrating \eqref{eq:defects} over length two each changes the
cross block by $O(\tau)$, also after earlier sign conjugations. The
local estimate for the lift bounds the total cost by $O(\tau p/r)$
since $\ceil{s_i/r}\le2s_i/r$ there. Hold these sites fixed.

For $1\le s_i\le r$ use the paths $C_i(z)$ of Lemma~\ref{lem:defects}
simultaneously from $z=1$ to $z=-1$. Differentiate the lift one
factor at a time. The remainders in \eqref{eq:defects} cost in total
$O(\tau\sum_i s_i/r)=O(\tau p/r)$ after lifting, by the same local
estimate. We bound the rest of the derivative jointly. At one site
write $T=C_i(z)$ and denote its remaining velocity by
\begin{equation}\label{eq:velocity}
             D_L(T)L_i+N_iD_R(T),\qquad \norm{L_i},\norm{N_i}=O(\tau).
\end{equation}

Choose isometries $V_0,V_1$ with $V_0^*V_1=T$ as in \eqref{eq:lift}. Write
\[
 (I-V_1V_1^*)V_0=U_0D_L(T),\qquad
 (I-V_0V_0^*)V_1=U_1D_R(T)
\]
by polar decomposition. Indeed the squared moduli are the stated
squares, and dividing on their positive eigenspaces and setting the
map to zero on the kernels gives the partial isometries. Put
$W_1=U_0L_i$ and $W_0=U_1N_i^*$. Then
\[
 V_b^*W_b=0,\qquad V_0^*W_1=D_L(T)L_i,\qquad
 W_0^*V_1=N_iD_R(T).
\]
For example $V_0^*U_0=D_L(T)U_0^*U_0=D_L(T)$ since the range of
$U_0$ is orthogonal to that of $V_1$. The Hermitian operators
$H_{i,b}=-\ii(W_bV_b^*-V_bW_b^*)$ have zero compression to $V_b$
and satisfy $\ii H_{i,b}V_b=W_b$. The velocities of
$e^{\ii aH_{i,b}}V_b$ at $a=0$ therefore give precisely
\eqref{eq:velocity} on differentiating their cross block. The
equal-symbol blocks remain identities.

Assemble all these embeddings into $V$ at the current $z$, using
zero generators for fixed sites. The corresponding derivative of
the lift is $\ii V^*[A\otimes I,H]V$, by the product rule. Only this
derivative at $a=0$ is needed, so no continuity of the chosen embeddings
in $z$ is assumed. At most $p$ sites contribute and each local norm
is at most $c_7\tau$. Dividing the generators by $c_7\sqrt p\,\tau$
makes the squared bounds sum to at most one and their sum at most
$\sqrt p\le r$. Lemma~\ref{lem:centered} bounds the joint derivative
by $O(\sqrt p\,\tau)$.

Integration over an interval of length two costs $O(\sqrt p\,\tau)$.
The remainders and larger sites cost $O(\tau p/r)$ in all.
Averaging the signs by \eqref{eq:pinch} now gives
$\norm{K\odot\Delta_I}\le C'\sqrt p\,\tau$ for every raw batch $I$.
Rescale $K$, use $\norm K=\adv_r(f)$ and apply Theorem~\ref{th:adv}.
Substitution of $\tau$ proves \eqref{eq:balanced}.

For $r\ge2$, $p\ge(r-1)^2+1$ implies $\ceil{p/r}\ge r-1\ge r/2$.
Thus a width-$r$ inner batch takes at most two rounds at width
$\ceil{p/r}$. The split at $r$ costs at most $2Q_r(f)Q_r(g)$, also
when $r=1$. Combine \eqref{eq:balanced} with
Theorem~\ref{th:upperall} to obtain \eqref{eq:range}, proving the
uniform inequalities in Theorem~\ref{th:main}.
\end{proof}

\section{A sharp square-root separation}\label{sec:sharp}
To attain the ceiling, we want a path of height about $\sqrt p$ that
can be followed cheaply even with one query at a time. Reading a binary
address bit by bit would add a logarithm at every step. We encode each
address so that a tentative successor can be learned at constant cost,
then verify the entire proposed path by one search. The inner function
will have an additional way to locate its last record by reading a
separate string.

\subsection{Two codes with different roles}
We use a binary linear map to spread information over many inputs and
a Walsh encoding to read an address. All linear operations below are
over $\F$ and $|v|$ denotes Hamming weight.

\begin{lemma}[Linear map]\label{lem:matrix}
For integers $a\ge1$ and $k\ge16a$ there is an $a\times k$ binary
matrix $B$ with $|B^{\mathsf T}v|\ge k/4$ for every nonzero $v\in\F^a$.
\end{lemma}
\begin{proof}
For independent uniform entries and fixed $v\ne0$, the weight $Z$ is a
sum of $k$ independent fair bits. Hence
$\Pr(Z<k/4)\le3^{k/4}\E 3^{-Z}=(3^{1/4}\cdot 2/3)^k$.
The union bound is less than one, since $2\cdot3^4\cdot 2^{16}<3^{16}$.
\end{proof}
Whenever such a map is needed, fix the first one in lexicographic order
passing this finite condition. This specifies the functions without
input-dependent advice. No running-time guarantee for finding the maps
is needed in the query model.

For the rest of this section set
\begin{equation}\label{eq:sharp}
 p\ge2^{30},\quad d=\ceil{\log\sqrt p},\quad
 h=2^d,\quad t=4d,\qquad \sqrt p\le h<2\sqrt p.
\end{equation}
The word for $a\in\F^d$ is $(a\cdot u)_{u\in\F^d}$. On a valid word
one phase query with uniform index, followed by the Walsh transform
with entries $h^{-1/2}(-1)^{u\cdot a'}$, gives amplitude
$h^{-1}\sum_u(-1)^{(a+a')\cdot u}=\id[a=a']$ at $a'$. The equality
follows by pairing terms in any coordinate on which the labels differ.
An address of $jd$ bits uses $j$ such words concatenated.

\begin{definition}[Validated path]\label{def:validated}
The function $P_{H,j}$ has $H-1$ pointer layers and one terminal bit
layer, each with $h^j$ rows. A pointer row has $jh$ bits. Start at zero.
If a visited pointer row is not the exact encoding of an address,
return zero. Otherwise follow the indicated successors and return the
addressed terminal bit.
\end{definition}

\begin{lemma}\label{lem:validated}
For any fixed positive error bound below $1/2$, the serial cost of
$P_{H,j}$ is $O(jH+\sqrt{jHh})$. If $h^j\ge256pH^2$, then
$Q_q(P_{H,j})\ge H$ for $1\le q\le p$.
\end{lemma}
\begin{proof}
Decode each tentative successor by $j$ queries and measurements.
Read the proposed final bit. Search the $(H-1)jh$ visited coordinates
for any discrepancy with the proposed encodings. Each comparison uses
one raw bit, with at most two queries for a clean phase. A constant
number of trials from \eqref{eq:trial} suffices. An empty list requires
no test. Every valid path decodes exactly. If all comparisons pass, the
proposed path is the unique valid one, so a zero-input with proposed
terminal bit one necessarily has a discrepancy. This proves the upper
bound even for arbitrary malformed words. The lower bound follows from
Lemma~\ref{lem:path} on planted valid paths.
\end{proof}

\subsection{An inner function with two ways to find the record}
Let $b=12d$, $m=16b=192d$ and $n=m\floor{p/m}$. Since $d\ge15$,
$m\le h$ (check $d=15$ and double $h$ at each step), and $p/2\le n\le p$.
Split a separate string $x$ of $n$ bits into $m$ equal groups. Let
$s(x)$ be the vector of their parities and fix a $b\times m$ matrix $B$
from Lemma~\ref{lem:matrix}. The address
\[
                    a_*(x)=Bs(x)\in\F^b
\]
is uniform for uniform $x$. Indeed each of its nonconstant characters
$(-1)^{v\cdot a_*(x)}$ is the parity sign on at least $n/4$ coordinates.
Its expectation is zero, and expanding an equality indicator in
characters gives uniformity.

Use $h-1$ pointer layers as in $P_{h,12}$. In place of a bit at each
terminal address $a$ store a record with one bit, a list
$u_1,\ldots,u_{h-1}$ of $b$-bit addresses and a string $y$ of length $n$.
The value of $J$ is one precisely when the record at $a=a_*(x)$ passes
all three tests below.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Its bit is one and $u_{h-1}=a$.
\item With $u_0=0$, row $u_{i-1}$ of layer $i$ is exactly the Walsh
encoding of $u_i$ for $1\le i<h$.
\item Within each group $y_i=y_{i-1}\oplus x_i$, taking the predecessor
to be zero at a group start. The vector of group-end values of $y$
has image $a$ under $B$.
\end{enumerate}
These tests make sense at \emph{any} record. The last forces its
address to be $a_*(x)$, and the second forces the unique valid path.
This allows verification at a record located without reading
all of $x$. The definition covers every input. Its arity is
\[
 n+h^{12}\big(12h(h-1)+1+(h-1)b+n\big)=O(p^7).
\]

\begin{theorem}[Width profile of the verified path]\label{th:J}
For every $1\le r\le p$,
\begin{equation}\label{eq:J}
 \min\{h,n/(8r)\}\le Q_r(J)
 \le C\min\{h,\ceil{p/r}\}
\end{equation}
for an absolute constant $C$. At width $p$ there is a deterministic
$61$-round evaluation and a clean
exact XOR oracle using at most $122$ rounds.
\end{theorem}
\begin{proof}
\emph{Wide evaluation.}
Read $x$, then its indicated record, then all pointer rows specified by
the list. The three sizes are at most $p$, $1+(h-1)b+n\le3h^2$ and
$12h(h-1)$, respectively. Since $h^2<4p$, at most $1+12+48=61$
rounds suffice at width $p$, and at most $61\ceil{p/r}$ at width $r$.
To implement a query on a superposition of block indices, perform all
computations reversibly with the block index retained, XOR the result
into the answer and run backwards. This explains the factor two.

\emph{Narrow evaluation.}
Decode a tentative path in $12(h-1)$ queries, obtaining a proposed
terminal address $a$. Read the $m$ group ends in its record and test the
image under $B$. With these values and all tentative addresses retained,
make an array of violation predicates. Check the record bit, compare
each list bit to the tentative list, compare all visited pointer bits
to the proposed encodings, and check the $n$ recurrences. Include a
known flag for any failed endpoint or image check. The array length
is bounded by
\[
 1+(h-1)b+n+12h(h-1)+1\le P:=16h^2 .
\]
Pad with zeros. Each predicate uses at most three raw bits, so a phase
on this array costs at most six queries including erasure. On a one-input
the path is exact and all tests pass. On a zero-input every possible
tentative path has a violation, by the consistency of any passing record.
Applying \eqref{eq:trial} a constant number of times gives $O(h)$
queries.

\emph{Hiding the terminal address.}
Choose uniform $x$, and independently choose $h-2$ uniform successors
$a_1,\ldots,a_{h-2}$. Set $a_{h-1}=a_*(x)$. Plant their encodings at
the predecessors, and plant at $a_{h-1}$ the true list and running
parities with an independent fair terminal bit. All other rows and
records are zero. The function equals the fair bit. The comparison oracle
always exposes $x$ and on round $i$ exposes the true layers through $i$,
counting the terminal records as layer $h$.

Suppose $R<h$ and $2Rr<n/4$. Before call $i\le R$, condition on the
successors through $i-1$. Every pointer layer used so far is then fixed.
In particular the pointer encoding $a_*(x)$ has not yet been exposed.
Each comparison amplitude has degree at most $(i-1)r$ in $x$ and each
tuple probability $w(x)$ has degree at most $2(i-1)r$. For every fixed
terminal address $a$,
\begin{align*}
 \E_x w(x)\id[a_*(x)=a]
 &=2^{-b}\sum_{v\in\F^b}(-1)^{v\cdot a}
                  \E_x w(x)(-1)^{v\cdot a_*(x)}\\
 &=h^{-12}\E_x w(x).
\end{align*}
Every nonconstant term vanishes because a monomial of $w$ misses a bit
of the parity. This controls the averaged squared mass even though the
state itself may depend on $x$. The locations of hidden nonterminal
rows are independent uniform addresses relative to this comparison.
Sum over tuples and use the union bound over $r$ slots in
\eqref{eq:hybrid}. The distance is at most
$2R\sqrt{r/h^{12}}<1/6$ since $144h^2p<h^{12}$. The comparison never
accesses the terminal bit, contradicting success. This proves the lower
bound.
\end{proof}

\subsection{Joint verification of many blocks}
A parity error can arise from a single missed violation. Repeating a
separate search to high confidence on every block would cost too much.
Instead, one serial computation, called a lane, processes $t$ blocks.
After a short randomized phase, a descending sequence of exact searches
finishes all remaining groups at once.

\begin{lemma}[Search by groups]\label{lem:lane}
Given $t$ groups of at most $P$ bits, a serial quantum algorithm
identifies all groups containing a one using $O(t\sqrt P)$ phase or
verification calls. The probability that its entire list is incorrect
is at most $e^{-3t}$. A group is reported only after verifying a mark.
\end{lemma}
\begin{proof}
Pad to $N_0=tP$ entries and mask a reported group by known zeros for
subsequent calls. First perform $64t$ fresh trials. Each trial, with
equal probabilities, either samples a uniform position or uses
\eqref{eq:trial} with $m=\ceil{\sqrt P}$. Verify every proposed index.
Whenever at least $t$ ones remain, conditional success is at least
$1/8$. For weight above $N_0/2$ this follows from the sampling branch.
For weight between $t$ and $N_0/2$, $\sin(2\theta)\ge\sqrt{2/P}$
and the search branch suffices.

For analysis count an artificial success at each trial starting with
fewer than $t$ ones. If $S$ is the resulting success count, the
conditional expectation of $2^{-X}$ for each success indicator $X$ is
at most $15/16$. Iteration gives
\[
 \Pr(S<t)\le 2^t\E 2^{-S}\le2^t(15/16)^{64t}
 \le (2e^{-4})^t< e^{-3t}.
\]
If at least $t$ ones remain at the end there were no artificial successes,
and $t$ successes would have deleted all groups. Thus the displayed
bound controls this event. The first part uses at most $64t\ceil{\sqrt P}$
calls.

For the second part we detail the exact search at a guessed weight $j$
\cite{BHMT}. Put
\begin{equation}\label{eq:exact}
 a_j=\left\lceil\frac\pi4\sqrt{N_0/j}\right\rceil,\qquad
 \lambda_j=\frac{N_0}{j}\sin^2\!\left(\frac{\pi}{4a_j+2}\right)\le1,
\end{equation}
where $\sin v\le v$ gives the inequality. Adjoin a flag with known
probability $\lambda_j$ of being set, and mark only flagged ones.
Reflect about this enlarged starting state, which costs no query.
At weight exactly $j$, the starting angle is $\pi/(4a_j+2)$, so after
$a_j$ iterations the angle is $\pi/2$. The measured position is then
marked with certainty. Verify it even when the guess could be wrong.

Use these searches for $j=t,t-1,\ldots,1$ in order. If the count
before a step is at most $j$, it is at most $j-1$ afterwards, since
equality forces discovery and deleting a group cannot increase the
count. This proves the claim on the good event from the first part.
Using $\sum_{j=1}^t j^{-1/2}\le2\sqrt t$ by integration gives at most
$(\pi/2)t\sqrt P+2t$ calls in the second part.
\end{proof}

For $t$ copies of $J$, first decode and read group ends in every copy,
at cost $t(12(h-1)+m)$. Conditional on all tentative measurements,
the arrays have the promised interpretation on every input. Use
Lemma~\ref{lem:lane} with $P=16h^2$, charging at most six queries per
call. Thus a lane obtains all $t$ answers in $O(th)$ queries with
joint failure at most $e^{-3t}$. For $t$ copies of $\OR_p$ the raw
strings themselves are the groups, so the same bound holds.

\subsection{The sharp examples}
Set $H=th$ and
\begin{equation}\label{eq:F}
             F=\PAR_{tp}\oplus P_{H,12}.
\end{equation}
The condition $h^{12}\ge256pH^2$ follows from $p\le h^2$, $t\le h$
and $h\ge2^{15}$. Lemmas~\ref{lem:basics} and~\ref{lem:validated},
applied to restrictions and then to the separate computations, give
\begin{equation}\label{eq:profileF}
 \max\{\ceil{tp/(2q)},H\}\le Q_q(F)
 =\Theta(\max\{tp/q,H\})\qquad(1\le q\le p).
\end{equation}
The upper bound runs the validated path serially, since $H\ge h$.

\begin{theorem}[Sharp gap and its OR counterpart]\label{th:sharp}
For \eqref{eq:sharp} and \eqref{eq:F},
\begin{align}
 S_p(F,J)&\ge tp/64,\qquad S_p(F,J)=\Theta(tp),&
 T_p(F,J)&=\Theta(H),\label{eq:sharpJ}\\
 S_p(F,\OR_p)&=\Theta(\sqrt{tpH}),&
 T_p(F,\OR_p)&=\Theta(H).\label{eq:sharpOR}
\end{align}
The resulting gaps have orders $\sqrt p$ and $p^{1/4}$, respectively.
\end{theorem}
\begin{proof}
For $r=\ceil{p/q}$, \eqref{eq:J} gives $Q_r(J)\ge\min\{h,q/32\}$,
since $n\ge p/2$ and $r\le2p/q$. For $q\le32h$ multiply $q/32$
by $tp/(2q)$. For $q>32h$ use $hH=th^2\ge tp$. The endpoint $q=1$
costs $O(tp)$ by the deterministic wide algorithm. For $\OR_p$,
the inner cost is $\Theta(\sqrt q)$. The geometric mean of the two
terms in \eqref{eq:profileF} gives the lower bound after multiplying
by $\sqrt q$, and $q=\ceil{p/h}$ attains it within a constant factor.

In either composition run $p$ lanes in parallel on the parity inputs.
They take $O(th)$ rounds with joint failure at most $pe^{-3t}$.
In fact
\begin{equation}\label{eq:laneprob}
 4096p e^{-3t}\le4096p\,16^{-t}<1/12
\end{equation}
since $e^3>16$, $16^t=h^{16}$ and $p\le h^2$. For the path use
Lemma~\ref{lem:validated} with twelve independent trials, for failure at
most $(3/4)^{12}<1/12$. Replace each bit call by the clean width-$p$
oracle for $J$, or by two rounds for $\OR_p$ to read and erase a block.
The serial path costs $O(H)$ rounds including the reverse queries.
The two error probabilities sum to less than $1/3$.
Finally $T_p\ge Q_p(F)\ge H$ by restriction. Since $p/h=\Theta(\sqrt p)$,
division gives the stated ratios.
\end{proof}

This proves part (i) of Theorem~\ref{th:main}. The Walsh example for
$\OR_p$ changes both the encoding and the numbers of parity inputs and
layers. To index this family by every $p\ge1$, use
$d=\max\{1,\ceil{\log\sqrt p}\}$ in the definition of $F$ below the
threshold. The functions remain nonconstant and finite, so absolute
constants in the order bounds can cover those finitely many widths.

\begin{proposition}[An OR upper bound for these profiles]\label{prop:or}
Suppose $H\le N\le pH$ and $Q_q(u)=\Theta(\max\{N/q,H\})$ uniformly for
$1\le q\le p$. Then $S_p(u,\OR_p)/T_p(u,\OR_p)=O(p^{1/4})$.
\end{proposition}
\begin{proof}
The split $q=\ceil{N/H}$ costs $O(\sqrt{NH})$, while
\eqref{eq:lower} gives $T_p=\Omega(\max\{H,N/\sqrt p\})$.
The maximum is at least the geometric mean of these two quantities.
\end{proof}

\subsection{Shorter extremal examples}
The preceding proof avoids the general comparison. With the parallel
direct sum we can shorten both parts of the outer function.

\begin{corollary}\label{cor:short}
With \eqref{eq:sharp} let $F_0=\PAR_p\oplus P_{h,12}$. Then
\[
 T_p(F_0,J)=\Theta(\sqrt p),\quad
 T_p(F_0,\OR_p)=\Theta(\sqrt p),\quad
 S_p(F_0,J)=\Theta(p),\quad S_p(F_0,\OR_p)=\Theta(p^{3/4}).
\]
\end{corollary}
\begin{proof}
The two restrictions and Lemmas~\ref{lem:basics} and~\ref{lem:validated}
give $Q_q(F_0)=\Theta(\max\{p/q,h\})$ for $q\le p$. For $J$ multiply
by the lower bound $\min\{h,q/32\}$ from Theorem~\ref{th:sharp}.
For $q\le32h$ the product is $\Omega(p)$ by the first term, and
otherwise by $h^2\ge p$. The split at one matches this. For $\OR_p$
multiply by $\Theta(\sqrt q)$ and balance at $q=\ceil{p/h}$.

For either inner function $g$, Theorem~\ref{th:direct} computes
the parity in $\Theta(Q_1(g))=\Theta(h)$ rounds by
Theorem~\ref{th:J} or Lemma~\ref{lem:basics}. The validated path takes
$O(h)$ rounds by Lemma~\ref{lem:validated} and the clean full-width
inner calls. Constant repetition reduces each error below $1/6$.
The lower bounds follow by restriction to $F_0$.
\end{proof}

\section{How a coded path forces a width allocation}\label{sec:forced}
The next construction uses a different rule for an address. Instead
of checking that a row is a codeword, we apply a linear map to all its
bits. A query algorithm trying to skip ahead has to predict this linear
image. It could give almost the whole batch to a few blocks and very
little to the others. A lower bound that assumes an equal division
would therefore miss precisely the issue at stake.

\subsection{A prediction estimate for unequal batches}
Let $u$ be a nonconstant Boolean function, possibly with a promise.
For $t$ independent
copies, width $p$, and $r=\ceil{p/t}$, put $D=\adv_r(u)$. Divide an
optimal adversary by $D$ to get $B$ of norm one with unit eigenvector
$v$ at eigenvalue one. Use the distribution $\Pr(x)=|v_x|^2$ on each
copy, retaining the signs of $v$ in the input register. The output sign
matrix $Z=\diag((-1)^{u(x)})$ satisfies $ZBZ=-B$. Hence $Zv$ belongs
to the negative eigenspace at $-1$, so $\ip v{Zv}=0$ and the output
is fair.

\begin{lemma}[Predicting parities]\label{lem:predict}
After $a$ width-$p$ rounds with these inputs, the absolute correlation
of any predicted sign with the parity sign of $m$ specified outputs
is at most
\begin{equation}\label{eq:parpred}
                  \exp(4a\min\{t,p\}/D)\,3^{-m/2}.
\end{equation}
The predictor may have arbitrary independent side information.
\end{lemma}
\begin{proof}
Put $\Lambda=2I-B$. Then $I\preceq\Lambda\preceq3I$ and
$\Lambda v=v$. For a query sign $P$ on $s$ positions in one copy,
factor it into $\ceil{s/r}$ signs on at most $r$ positions each.
Conjugation by one such sign changes $B$ in norm by at most $2/D$ by
the mask argument in Theorem~\ref{th:adv}. Telescoping conjugations
and using $\Lambda\succeq I$ gives
\[
 P\Lambda P\preceq \Lambda+(2\ceil{s/r}/D)I
 \preceq(1+2\ceil{s/r}/D)\Lambda .
\]
On fixed tuple and answer-basis controls let the widths be $s_i$.
Then $\sum_i\ceil{s_i/r}\le p/r+t\le2t$ and this sum is also at most
$\sum_i s_i\le p$. Tensor the positive inequalities and use $1+x\le e^x$.
The resulting bound by $e^{4\min\{t,p\}/D}\Lambda^{\otimes t}$ for the conjugated
observable holds on every orthogonal control space. Workspace operations
commute with this input observable. Its initial expectation is one,
so its final expectation is at most $e^{4a\min\{t,p\}/D}$.

The sign $Z$ interchanges the $\lambda$ and $-\lambda$ eigenspaces of
$B$. Thus
\[
 \norm{\Lambda^{-1/2}Z\Lambda^{-1/2}}
 \le\max_{|\lambda|\le1}\big((2-\lambda)(2+\lambda)\big)^{-1/2}
 =1/\sqrt3 .
\]
For an unselected copy use $\norm{\Lambda^{-1}}\le1$. A predicted sign
is represented by a workspace contraction, also for a randomized
measurement. If $L=\Lambda^{\otimes t}$ and $Z_M$ is the product sign
on the selected copies, the correlation on the final state $\psi$
is $\ip{\psi}{(Z_M\otimes A)\psi}$ for such a contraction $A$.
Insert $L^{1/2}$ on both sides of
$L^{-1/2}Z_ML^{-1/2}$. The absolute value is bounded by $3^{-m/2}$
times the expectation of $L$, proving \eqref{eq:parpred}. Independent
ancillary systems may be included in the workspace throughout.
\end{proof}

Take $\ell\ge1$, $t\ge16\ell$, and an $\ell\times t$ matrix $C$ from
Lemma~\ref{lem:matrix}. A guess $\widehat y$ of
$y=C(u_1,\ldots,u_t)^{\mathsf T}$ satisfies
\begin{equation}\label{eq:guess}
 \Pr(\widehat y=y)\le 2^{-\ell}+e^{-t/10}
                  \qquad (a\le D\max\{1,t/p\}/128).
\end{equation}
Indeed the equality indicator is $2^{-\ell}\sum_{z\in\F^\ell}
(-1)^{z\cdot(\widehat y+y)}$. Each nonzero term uses a parity of at
least $t/4$ outputs. By \eqref{eq:parpred} its expectation is at most
$\exp(t/32-t\ln(3)/8)<e^{-t/10}$. For instance
$\ln 3=2\int_0^{1/2}(1-x^2)^{-1}\,\mathrm dx>
1+1/12$ by retaining $1+x^2$ in the integrand. A proposed address
in a slot of an entangled query tuple is a valid guess in this argument.

\subsection{A succession of prediction problems}
Define $R_{h,t,\ell}$ by a path with $2^\ell$ possible rows in each
layer. It starts at zero. The first $h-1$ addressed rows are $t$-bit
strings, and the successor of a row $z$ is $Cz$. The terminal row
holds one bit. All strings are legal. Here $h$ and $t$ are free parameters,
independent of \eqref{eq:sharp}. In an attempted shortcut, even a
single slot addressing the next row constitutes a prediction of its
whole $\ell$-bit address. We can therefore charge time in windows of
successive calls, one window per pointer layer.

\begin{samepage}
\begin{theorem}[Forced split]\label{th:forced}
Let $u$ be nonconstant and Boolean. For $h\ge2$ and $t\ge16\ell$ set
$r=\ceil{p/t}$, $D=\adv_r(u)$, $\kappa=\max\{1,t/p\}$ and
$w=1+\floor{\kappa D/128}$. If
\begin{equation}\label{eq:window}
 2(h-1)w\sqrt{p(2^{-\ell}+e^{-t/10})}<1/6 ,
\end{equation}
then
\begin{equation}\label{eq:forced}
 Q_p(R_{h,t,\ell}\circ u)>(h-1)w=\Omega(h\kappa Q_r(u)).
\end{equation}
The matching upper bound $O(h\kappa Q_r(u))$ holds even without
\eqref{eq:window}.
\end{theorem}
\end{samepage}
\begin{proof}
Choose a known preimage of zero as background for every inner block.
At the addressed row of each pointer layer plant a fresh independent
product sample of the $t$ copies used in Lemma~\ref{lem:predict}.
Its outputs determine the next address. The address is uniform since
the outputs are independent fair bits and $C$ has full row rank.
Use a preimage of a fresh fair bit at the addressed terminal row.
The input can equivalently be generated by sampling all row contents
first, then placing them recursively.

Divide $(h-1)w$ calls into $h-1$ consecutive windows of length $w$.
Pad any shorter algorithm. The comparison oracle in window $j$ exposes
the true layers through $j$ and uses background elsewhere. Conditional
on earlier layers, the location of the fresh row in layer $j$ is fixed.
Before each call of this window at most $w-1\le\kappa D/128$ batches have
accessed that row, and none did earlier. Given the prefix, all other
data in the comparison calls are fixed. One such batch can be simulated
by a batch on the $t$ copies with reversible routing to dummy indices
for known values.

For a particular slot let $A$ be the event that the slot names layer
$j+1$ in the computational basis. The probability of $A$ and a correct
address, plus $2^{-\ell}\Pr(A^{\mathrm c})$, is at most the right side
of \eqref{eq:guess}. This is the predictor that guesses uniformly on
$A^{\mathrm c}$. In more distant layers the exceptional address is
uniform and independent of the comparison state because it is determined
by still unexposed fresh outputs. Their total contribution is covered
by $2^{-\ell}\Pr(A^{\mathrm c})$. This is an estimate of squared tuple
mass, with no measurement performed in the comparison run.

A union bound over slots followed by \eqref{eq:hybrid} gives exactly
the left side of \eqref{eq:window}. The terminal bit is absent from the
comparison, proving the strict lower bound. Moreover $w>\kappa D/128$ and
$D\ge Q_r(u)/32$ by Theorem~\ref{th:adv}.

For the upper bound, take $q=\min\{t,p\}$. Before composition a
deterministic algorithm reads a row in $\ceil{t/q}$ rounds, so
$Q_q(R_{h,t,\ell})\le(h-1)\ceil{t/q}+1\le2h\kappa$.
Apply Theorem~\ref{th:upperall} to
the whole path. The inner width is $\ceil{p/q}=r$. This avoids
amplifying over either rows or entries. When $t\le p$ and an exact
inner algorithm of depth $O(Q_r(u))$ is available, direct simulation
already suffices since $tr\le2p$.
\end{proof}

\section{Identical integer profiles and different compositions}\label{sec:profiles}
We now use a selector to conceal a costly path from \emph{every} entry of
the outer profile. The selector itself has to be read. Even one extra
round could spoil an integer equality at a width that divides the
parity cost exactly.

\subsection{A selector with no rounding loss}
Take two paths $U,V$ on disjoint variables and two selector bits $s,z$.
On additional variables use $\PAR_N$. Define two functions by
\begin{equation}\label{eq:select}
\begin{array}{c@{\qquad}ccc}
 &s=0&s=1,\ z=0&s=1,\ z=1\\ \hline
 f_-&\PAR_N&U&U\\
 f_+&\PAR_N&U&V
\end{array}
\end{equation}
Both functions have the same declared arity. The selector $z$ and
the variables of $V$ are dummy inputs for $f_-$.

\begin{lemma}[Exact selector budget]\label{lem:selector}
Suppose $Q_q(U)\ge H_0$. Suppose also that within
$B_q=\max\{\ceil{N/(2q)},H_0\}$ rounds an exact strategy can read the
selectors and, when $s=1$, compute the designated path for each
function. Then $Q_q(f_-)=Q_q(f_+)=B_q$.
\end{lemma}
\begin{proof}
The two common restrictions give the lower bound. With probability
$1/3$ compute and return parity exactly, ignoring the selectors. With
probability $2/3$ use the selector strategy, returning a fair guess if
$s=0$. For $s=0$ success is $1/3+(2/3)(1/2)=2/3$, and for $s=1$ the
second strategy alone guarantees success at least $2/3$. Both branches
fit the budget, with no selector cost in the parity branch.
\end{proof}

\subsection{The sharp pair}
Return to \eqref{eq:sharp}. In \eqref{eq:select} take
\begin{equation}\label{eq:pair}
 H'=4th,\qquad N'=4096tp,\qquad
 N=N',\qquad U=P_{H',32},\qquad V=R_{th,h,12d}.
\end{equation}
Write $F_-,F_+$ for these functions. There is room for the matrix
of $V$ because $h\ge192d$. The largest table has $h^{32}$ rows and
all remaining parameters are polynomial in $p$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth,
 box/.style={rounded corners=3pt,draw=ink!55,minimum height=7.6mm},
 lab/.style={font=\small\bfseries,text=ink}]
\node[lab] at (3.25,3.11) {Common branches};
\node[lab] at (7.03,3.11) {Last branch};
\node[lab] at (10.97,3.11) {Depth with $J$};
\node[font=\footnotesize,ink] at (3.25,2.63) {$s=0$ or $(s,z)=(1,0)$};
\node[font=\footnotesize,ink] at (7.03,2.63) {$(s,z)=(1,1)$};
\foreach \y/\f in {1.84/{F_-},.67/{F_+}}{
 \node[ink] at (.51,\y) {$\f$};
 \node[box,minimum width=37mm,fill=ink!4] at (3.25,\y)
   {$\PAR_{N'}\ \text{or}\ P_{H',32}$};
 \draw[->,ink,thick] (8.57,\y)--(9.33,\y);
}
\node[box,draw=sea,fill=sea!7,minimum width=27mm] at (7.03,1.84) {$P_{H',32}$};
\node[box,draw=sand,fill=sand!7,minimum width=27mm] at (7.03,.67) {$R_{th,h,12d}$};
\node[box,draw=sea,fill=sea!7,minimum width=30mm] at (10.97,1.84) {$\Theta(th)$};
\node[box,draw=sand,fill=sand!7,minimum width=30mm] at (10.97,.67) {$\Theta(th^2)$};
\end{tikzpicture}
\caption{The common restrictions determine both uncomposed profiles
exactly. On the last branch of $F_+$ each successor is a linear image of
$h$ inner outputs. After composition this branch determines the cost
of $F_+$.}\label{fig:pair}
\end{figure}

\begin{theorem}[Identical profiles]\label{th:pair}
For all $p\ge2^{30}$ and every integer $1\le q\le p$,
\begin{align}
 Q_q(F_-)=Q_q(F_+)&=\max\{\ceil{N'/(2q)},H'\},\label{eq:equal}\\
 S_p(F_-,J)=S_p(F_+,J)&=\Theta(tp),\label{eq:equalS}\\
 T_p(F_-,J)&=\Theta(th),\qquad T_p(F_+,J)=\Theta(th^2).\label{eq:equalT}
\end{align}
\end{theorem}
\begin{proof}
Since $h^{32}\ge256p(H')^2$, Lemma~\ref{lem:validated} gives the
required restriction. When $q\ge32h+2$, read the selectors and first
entire row of $U$ together. Continuing $U$ costs at most $H'$ rounds in
total, checking encodings classically. Starting $V$ after the selectors
costs at most $2+th\ceil{h/q}\le H'$. At smaller widths allow two
rounds for the selectors and one for the terminal bit. Both paths fit
$3+H'\ceil{32h/q}$ rounds. This is at most $N'/(2q)$ since
\[
 3q+H'(32h+q)\le3(32h+1)+4th(64h+1)\le2048tp .
\]
For the last inequality use $h^2<4p$, $h\ge2^{15}$ and $t\ge1$.
Lemma~\ref{lem:selector} proves \eqref{eq:equal}. The common profile dominates $\max\{tp/(2q),th\}$, so
the split lower bound in Theorem~\ref{th:sharp} applies unchanged.
The split $q=1$ gives the matching upper bound for \eqref{eq:equalS}.

For $F_-$, evaluate selectors exactly. The parity branch uses $4096$
successive sets of $p$ lanes. Equation~\eqref{eq:laneprob} covers all
sets together. The other branch uses the serial validated path with
the clean oracle for $J$. Both cost $O(th)$ rounds, while restriction
gives at least $H'$.

For $F_+$ restrict to $V$. To apply Theorem~\ref{th:forced}, use height
$th$, row length $h$, address length $12d$ and $r=\ceil{p/h}$. In
particular $r\le2p/h$ and \eqref{eq:J} gives $Q_r(J)\ge h/32$.
For an explicit upper bound, split each batch of the deterministic
$61$-round evaluation into at most $h$ pieces. Thus for
$D=\adv_r(J)$,
\[
 h/1024\le D\le 61h/c_0,\qquad w=1+\floor{D/128}\le20h
\]
using $c_0>1/36$. Since $h/10\ge12\ln h$ for $h\ge2^{15}$, the
left side of \eqref{eq:window} is at most
$40\sqrt2\,t/h^3<1/6$, where $t\le h$.
This verifies the window condition throughout the stated range.
Consequently $Q_p(V\circ J)=\Omega(th^2)$. Conversely, the exact
integer formula at $q=1$ and the clean oracle yield an $O(tp)$
algorithm by direct substitution. As $p\le h^2<4p$, this proves
\eqref{eq:equalT} and part (ii) of Theorem~\ref{th:main}.
\end{proof}

\paragraph{Error of any profile estimate.}
Write $\mathcal Q_p(u)=(Q_1(u),\ldots,Q_p(u))$. A positive estimate
$E$ from $p,\mathcal Q_p(f),\mathcal Q_p(g)$ has multiplicative error
$\max\{E/T_p,T_p/E\}$. For two true answers $a\le b$ giving the same
data, at least one error is at least $\sqrt{b/a}$, since
$(E/a)(b/E)=b/a$. Theorem~\ref{th:pair} gives
$\Omega(p^{1/4})$. This exponent is optimal even without a depth bound.
The matching upper bound follows from the two uniform inequalities
in Corollary~\ref{cor:exponent}. Theorem~\ref{th:relevant} below
also removes the unused variables in this obstruction.

\begin{corollary}[Sharp gap and optimal scalar estimate]\label{cor:exponent}
Let $R(p)$ be the supremum of $S_p/T_p$ over all pairs of nonconstant
total Boolean functions of arbitrary finite arities. Then
\[
        c\sqrt p\le R(p)\le C\sqrt p,\qquad
        \lim_{p\to\infty}\frac{\ln R(p)}{\ln p}=\frac12 .
\]
For the profile estimates of \secref{sec:profiles},
\[
 \inf_E\ \sup_{f,g}\max\{E/T_p,T_p/E\}=\Theta(p^{1/4}).
\]
This holds also if both arities and the entire inner function are
supplied, or if $Q_p(g)$ is capped at any fixed $K\ge61$.
\end{corollary}
\begin{proof}
Use Theorem~\ref{th:sharp} for $p\ge2^{30}$ and two identity functions
for smaller widths. Equation~\eqref{eq:range} gives the upper bound
for the ratio. Taking logarithms gives the limit.
By \eqref{eq:range}, $S_p/p^{1/4}$ has error $O(p^{1/4})$.
Theorem~\ref{th:pair} gives the matching lower bound even with the
additional data and the cap, since $Q_p(J)\le61$.
\end{proof}

\section{A one-round inner function on at most \texorpdfstring{$p$}{p} bits}\label{sec:dense}
The verified path uses many more than $p$ bits. We now give a construction
whose entire input can be read in a single width-$p$ round. The resulting
separation has one logarithm in the denominator but the faster algorithm
is deterministic. The challenge is to use small tables without allowing
a search for exceptional rows. We fill the tables with independent bits
and arrange that a hidden layer nearly randomizes a pair of words.
Later layers act by permutations, so even knowledge of the entire suffix
does not remove this uncertainty.

\subsection{Selecting one bit from each bank}
For now choose arbitrary integers $h\ge1$, $W\ge1024$ and $b$ satisfying
\begin{equation}\label{eq:dparam}
 2^b\ge16W(2h)^{12},\quad
 k=16b,\quad L=kW,\quad c=L/512,\quad
 \delta=(2h)^{-6},\quad \mathcal V=\F^b .
\end{equation}
A table has $k$ banks of $W$ positions each. Use an instance $B$ of
Lemma~\ref{lem:matrix} with $b$ rows and $k$ columns. We also need a
selector $D(a)$ that takes one position in each bank for each
$a\in\mathcal V$. We treat it both as a set and as a list in bank order.

\begin{lemma}[Sampling property]\label{lem:sampling}
The selector can be fixed so that every $E\subseteq[L]$ of size at most
$L/256$ satisfies
\begin{equation}\label{eq:sample}
 \Pr_{a\ {\rm uniform}}\big\{|D(a)\cap E|\ge k/8\big\}\le\delta^2 .
\end{equation}
\end{lemma}
\begin{proof}
Draw independent uniform positions for each bank and address. For fixed
$E$, its bank densities $d_i$ have average at most $1/256$. With
$Z=|D(a)\cap E|$, the exponential moment and the arithmetic-geometric
mean inequality give
\[
 \Pr(Z\ge k/8)\le16^{-k/8}\prod_i(1+15d_i)
 \le 2^{-k/2}(271/256)^k\le 2^{-k/4}=2^{-4b},
\]
using $271^4<2\cdot256^4$. The probability that any such $E$ has
$16W$ or more bad addresses is at most
$2^L(2^b\,2^{-4b})^{16W}=2^{-2L}<1$, by choosing the addresses and
using independence. Fewer than $16W$ among $2^b$ addresses suffice
by \eqref{eq:dparam}. Fix the lexicographically first such selector.
\end{proof}

For a table $X$ write $U_X(a)=BX[D(a)]$. Layer $i$ of the function
$G=G_{h,W,b}$ has two tables $X_i,Y_i$. Starting at $(0,0)$, update
the pair $(a,d)\in\mathcal V^2$ at this layer by
\begin{equation}\label{eq:updates}
 a'=a+U_{X_i}(d),\qquad d'=d+U_{Y_i}(a'),\qquad
 (a,d)\gets(a',d').
\end{equation}
Return the first bit of the final first word. Every layer is a permutation
for any fixed tables. Given $(a',d')$, first recover $d=d'+U_{Y_i}(a')$
and then $a=a'+U_{X_i}(d)$. Should the first updated word alone be
uniform, the second update still needs a separate argument. Its selected
positions depend on that first word.
All $2hL$ bits are counted, including the unused last $Y_h$.

\begin{theorem}[Dense-table profile]\label{th:G}
For every integer $r\ge1$,
\begin{equation}\label{eq:G}
 \max\left\{1,\frac{hk}{8r},\frac{h}{1+r/c}\right\}
 \le Q_r(G)\le
 \min\left\{2h\ceil{k/r},\ceil{2hL/r}\right\}.
\end{equation}
In particular the order is $\max\{1,hk/r,\min\{h,hL/r\}\}$ with
absolute constants. Both upper bounds are deterministic.
\end{theorem}
Following the path or reading everything gives the upper bounds. For a
projection, identify every bit of each bank in each $X_i$ with one new
variable unique to that bank and layer. Set all $Y_i$ to zero.
The selected vector now ignores the address, giving parity on
$h|B^{\mathsf T}e_1|\ge hk/4$ bits. This proves the first two lower
bounds. The order claim follows from \eqref{eq:G} by using the first
upper bound when $r\le L$ and the second otherwise, since
$h/(1+r/c)$ is within absolute factors of $\min\{h,hL/r\}$.
We prove the remaining lower bound in the next three steps.

\subsection{A layer with few relevant Fourier coordinates}
Let a state be a vector-valued function of the independent uniform table
bits with squared norm the average of its squared pointwise norms. This
is the Hilbert space of the algorithm with a uniform input register
adjoined. On one table use either the value representation or the
orthonormal basis of Walsh characters
$\chi_E(X)=(-1)^{\sum_{i\in E}X_i}$. Orthogonality follows by summing
over a free bit and the number of characters equals the dimension.
In particular a change of basis preserves the sum of squared norms
for vector coefficients.

In the Hadamard basis of answer registers, a fixed tuple with fixed
answer labels multiplies by a character on at most $r$ bits, canceling
even repetitions. In the Fourier basis this shifts the labels by
symmetric difference with that set. The controls are orthogonal.
Input-independent workspace operations commute with all projections
on input space used below.

Write $E_{X_i},E_{Y_i}$ for the two Fourier labels in layer $i$, and
$d_i=|E_{X_i}|+|E_{Y_i}|$ for its degree. To test layer $j$, express
all earlier layers in the value basis, so its incoming pair $(a,d)$ is
determined. The test is
\begin{equation}\label{eq:pass}
                         |E_{X_j}\cap D(d)|<k/8 .
\end{equation}
Let $\mathcal U_j$ impose both \eqref{eq:pass} and $d_j\le L/256$,
and let $P_j$ be its orthogonal projector. The test commutes with
Fourier conditions on layers $j$ and later. It need not commute with
Fourier conditions on earlier layers. Let $Z_G$ be multiplication by
$(-1)^G$.

\begin{lemma}[Hidden layer]\label{lem:hidden}
For $v\in\mathcal U_j$ and $i>j$, the projection of $v$ onto
$d_i\le L/256$ and failure of \eqref{eq:pass} at $i$ has norm at most
$2\delta\norm v$. The assertion also holds if both conditions at $i$
are evaluated on the same fixed shifts of its two Fourier labels.
Moreover,
\begin{equation}\label{eq:local}
                         \norm{P_jZ_GP_j}\le3\delta .
\end{equation}
\end{lemma}
\begin{proof}
Fix values of the prefix before $j$. For the first assertion fix the
values of intervening layers $j+1,\ldots,i-1$ and a Fourier label pair
at $i$. For \eqref{eq:local} fix values of all later tables instead.
All these operations select orthogonal slices outside layer $j$ and
preserve its defining conditions. Work in one slice and continue to
write $v$ for the restricted vector. All estimates are homogeneous
in its norm.

\emph{First update.}
Even for each fixed Fourier label of $Y_j$, the squared mass at the
first updated word $a'$ is uniform. To see this, multiplication by
a nontrivial character $(-1)^{u\cdot a'}$ is, up to a fixed sign,
multiplication by an $X_j$ character on at least $k/4$ positions in
$D(d)$, by the distance of $B$. Two allowed $X_j$ labels use strictly
fewer than $k/8$ of these positions each. Their symmetric difference
cannot equal this support, so the inner product with the multiplied
vector vanishes. Expanding each indicator of a value of $a'$ in
characters proves the asserted uniformity, including for vector-valued
coefficients.

\emph{Second update.}
In the $X_j$ value and $Y_j$ Fourier bases discard all components with
$|E_{Y_j}\cap D(a')|\ge k/8$. Since $|E_{Y_j}|\le L/256$, uniformity
for each such label and \eqref{eq:sample} bound the discarded squared
mass by $\delta^2\norm v^2$. Write $w$ for the retained vector. For
each fixed $X_j$, the same character argument in $Y_j$ now gives
uniform squared mass for $d'$. At every $a'$ the discard could only
decrease mass. Thus for each $(u,z)\in\mathcal V^2$,
\begin{equation}\label{eq:mass}
 \norm{\id[(a',d')=(u,z)]w}^2\le\frac{\norm v^2}{|\mathcal V|^2},
 \qquad 0\le\norm v^2-\norm w^2\le\delta^2\norm v^2 .
\end{equation}
The loss is measured after the first update. No commutation of the
successive tests is assumed.

For the first assertion, fixed intervening layers permute the pairs.
If the shifted labels satisfy the size condition, the fraction of pairs
whose second word fails the test at $i$ is at most $\delta^2$ by
\eqref{eq:sample}. If they do not, the joint projection is zero.
Equation~\eqref{eq:mass} therefore bounds the projected norm on $w$ by
$\delta\norm v$. Restoring $v-w$ adds at most $\delta\norm v$.
Sum the squares over the slices.

For the compression bound, the sign of the final first bit is balanced
over uniform outgoing pairs because the entire fixed suffix permutes
them. In \eqref{eq:mass} the pointwise deficits from uniform mass
$\norm v^2/|\mathcal V|^2$ are nonnegative and total at most
$\delta^2\norm v^2$. Thus $|\ip w{Z_Gw}|\le\delta^2\norm v^2$.
Replacing both occurrences of $w$ by $v$ changes this form by at most
$2\delta\norm v^2$. Summing over slices and taking the Hermitian
Rayleigh quotient gives \eqref{eq:local}.
\end{proof}

\subsection{Accounting for queries to later layers}
The state can already depend on later tables when a new layer is
reached. We charge for this dependence by putting a cost on the total
degree beyond each possible prefix. For a complete Fourier label let
\begin{equation}\label{eq:score}
 u_s=s+c^{-1}\sum_{i>s}d_i,\qquad 0\le s\le h .
\end{equation}
For a real budget $0\le\beta<h$, define the cut $j$ to be one plus
the \emph{last} $s$ with $u_s\le\beta$, or leave the label unassigned
if none exists. Since $u_h=h$, any cut is in $[h]$. The event of
cut $j$ says $u_{j-1}\le\beta$ and $u_s>\beta$ for every $s\ge j$.
It therefore depends only on the Fourier labels from $j$ onwards.
In particular
\begin{equation}\label{eq:crossing}
         u_j>\beta\ge u_{j-1},\qquad
         u_j-u_{j-1}=1-d_j/c,\qquad d_j<c .
\end{equation}
An early crossing would not give the same suffix description when the
scores decrease later.

Let $P_{\beta,j}$ impose cut $j$ and the test \eqref{eq:pass} there.
The two conditions commute by the suffix description. Although different
tests may fail to commute, the ranges for distinct $j$ lie in orthogonal
Fourier cut spaces. Thus $P_\beta=\sum_jP_{\beta,j}$ is a projector,
and each summand has range in $\mathcal U_j$. At budget zero the initial
constant vector has cut one and passes.

\begin{lemma}[Advance of the cut]\label{lem:advance}
For a width-$r$ batch $O$ and $\beta'=\beta+1+r/c<h$,
\[
              \norm{(I-P_{\beta'})O P_\beta}\le2h\delta .
\]
Consequently after $R$ rounds with $\beta_R=R(1+r/c)<h$, the final
unit vector $v$ satisfies
\begin{equation}\label{eq:leak}
                    \norm{(I-P_{\beta_R})v}\le2hR\delta.
\end{equation}
\end{lemma}
\begin{proof}
On incoming cut $j$, $u_j\le\beta+1$. For each fixed query control the
shift changes $u_j$ by at most $r/c$, so $j$ is affordable at the new
budget. Every shifted label therefore has a cut $i>j$. This holds for
the entire cut range because the shift is a permutation of Fourier
labels for each control.

Fix a proposed outgoing cut $i>j$ and a control. In the value basis
through layer $i-1$ and Fourier basis from $i$ onwards, the new cut
and failure of its test are diagonal. Queries to earlier layers only
multiply by a phase here. They do not change the projected norm.
The remaining queries shift labels by fixed sets. Pull the conditions
back across these shifts. By \eqref{eq:crossing}, they require in
particular that the shifted degree at $i$ is below $c$ and the shifted
test fails. Drop all other outgoing cut conditions. Lemma~\ref{lem:hidden}
on the \emph{pre-query} vector now gives norm at most $2\delta$ times
the incoming norm. Orthogonal controls allow summation of these
squared bounds.

The possible failing components at distinct outgoing cuts are orthogonal.
For a block operator with at most $h$ incoming and $h$ outgoing spaces
and block norms at most $b'$, each output component has norm
at most $b'\sum_j\norm{v_j}$, whose square
is at most $(b')^2h\sum_j\norm{v_j}^2$. Summing over outputs gives operator
norm at most $hb'$. Apply this with $b'=2\delta$. An existing failing component
propagates with norm at most its previous norm, and workspace operations
commute with $P_\beta$. Induction gives \eqref{eq:leak}. The argument
does not measure a cut during the computation.
\end{proof}

\subsection{Interference between different cuts}
Small bias on each individual cut does not bound the bias on a
superposition. The missing estimate comes from the low degree of the
output sign in any one layer, even with every other table fixed.

\begin{lemma}[Cross terms]\label{lem:offdiag}
For $0\le\beta<h$,
\begin{equation}\label{eq:global}
                         \norm{P_\beta Z_G P_\beta}\le5h\delta .
\end{equation}
\end{lemma}
\begin{proof}
Fix the other layers in the value basis. In layer $j$, $k$ selected
bits of $X_j$ determine which $k$ bits of $Y_j$ are needed. Expand
over all first bit patterns by indicators of degree at most $k$.
For a given pattern the final sign depends on only $k$ second bits,
so its Fourier degree in that layer is at most $2k$. Consequently
multiplying a vector of degree below $c$ there by $Z_G$ yields degree
at most $c+2k\le L/256$, since $W\ge1024$. This holds on the full
space by summing over the other layer values.

Take unit vectors $v_\ell,v_j$ from cuts $\ell<j$, with their tests
passed. In $\ip{Z_Gv_j}{v_\ell}$ we may first project $v_\ell$ to
$d_j\le L/256$ by the degree bound and \eqref{eq:crossing}. Its
component failing the test at $j$ has norm at most $2\delta$ by
Lemma~\ref{lem:hidden} at $\ell$. Its passing part belongs to
$\mathcal U_j$, as does $v_j$, so \eqref{eq:local} bounds the
remaining contribution by $3\delta$. This proves a $5\delta$ bound
on each off-diagonal block by Hermitian symmetry. The diagonal blocks
are bounded by $3\delta$. The block estimate of Lemma~\ref{lem:advance}
gives \eqref{eq:global}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:G}]
Suppose $R(1+r/c)<h$. The final output sign measurement is a workspace
contraction $A$ independent of the input register. Replace $v$ by
$P_{\beta_R}v$ on both sides of the correlation with $Z_G\otimes A$.
By \eqref{eq:leak} this costs at most $4hR\delta$. The contraction
commutes with the input projectors, so \eqref{eq:global} yields
\[
 |\ip v{(Z_G\otimes A)v}|\le5h\delta+4hR\delta
 \le9h^2(2h)^{-6}<1/3 .
\]
Worst-case error at most $1/3$ requires correlation at least $1/3$ even
on average over the uniform tables. This contradiction gives the last
lower bound of \eqref{eq:G}.
\end{proof}

\section{A simultaneous separation in four models}\label{sec:small}
We specialize the dense-table result and return to the original binary
outer function \eqref{eq:binary}. Write $D_s$, $R_s$ and $Q^E_s$ for
deterministic, randomized with worst-case error at most $1/3$, and
exact quantum round complexities. Each dominates $Q_s$ and is at most
$D_s$. Classical algorithms can be simulated coherently with their
randomness retained. For any of these measures the fixed-split and
composition costs mean \eqref{eq:ST} with the same measure throughout.

\begin{theorem}[One-round inner evaluation]\label{th:simul}
For every integer $p\ge2^{56}$ put
\begin{equation}\label{eq:strong}
 h=\ceil{\sqrt p},\quad b=\ceil{16\log(2p)},\quad k=16b,\quad
 W=\left\lfloor\frac{p}{2kh}\right\rfloor,\quad g=G_{h,W,b}.
\end{equation}
The inner arity is at most $p$. With $f$ as in \eqref{eq:binary},
simultaneously for $Q,D,R,Q^E$,
\begin{align}
 S_p(f,g)&\ge p/8194,\qquad S_p(f,g)=\Theta(p),\label{eq:simS}\\
 hk/8&\le T_p(f,g)\le 2hk+(h-1)b_0+1.\label{eq:simT}
\end{align}
Thus $T_p=\Theta(\sqrt p\log p)$ and $S_p/T_p=\Theta(\sqrt p/\log p)$.
\end{theorem}
\begin{proof}
Here $h\le2\sqrt p$ and $k\le272\log(2p)$. The quantity
$\sqrt p/(1088\log(2p))$ exceeds $1025$ at $2^{56}$ and increases
thereafter by differentiation. Hence $W\ge1024$. Also
$16W(2h)^{12}\le 2^{28}p^7\le(2p)^{16}\le2^b$. Rounding down loses
at most half, giving $p/(4h)\le L=kW\le p/(2h)$. This verifies
\eqref{eq:dparam} and $2hL\le p$.

For $r=\ceil{p/q}$, \eqref{eq:ordinary} and \eqref{eq:G} imply
\[
 Q_q(f)Q_r(g)\ge
 \max\{p/(2q),h\}\,\frac{h}{1+4096h/q}\ge p/8194 .
\]
Indeed $512r/L\le4096h/q$. For $q\le h$ use
$ph/[2(q+4096h)]$, and for $q\ge h$ use $h^2/4097$.
This quantum lower bound holds for every measure under consideration.
The split $q=1$ costs $O(p)$ even deterministically by reading the
parity bits, following the path and using $D_p(g)=1$.

In the true composition, follow \eqref{eq:updates} on the $p$ parity
blocks simultaneously, one query per block per round. Then read the
entire inner input for each required outer path bit in one round. This
deterministic algorithm has the depth in \eqref{eq:simT} and uses
\[
                      2hkp+2hL((h-1)b_0+1)
\]
bit calls before padding. Conversely, fix the outer path and perform
the bank projection from Theorem~\ref{th:G} independently in every
parity block. The result contains parity on at least $phk/4$
independent variables. Lemma~\ref{lem:basics} forces at least $hk/8$
rounds, even with bounded quantum error.
\end{proof}

Thus the exponent $1/2$ in \eqref{eq:ceiling} is already attained up
to a logarithm when the entire inner input fits in a round. The
logarithm-free bound of Theorem~\ref{th:sharp} uses a larger inner
input and bounded-error quantum algorithms for its narrow computations.

\subsection{Identical profiles with a one-round inner function}
For an inner function on at most $p$ bits we can give an additional
comparison of the profiles at widths \emph{above} $p$. Use
\eqref{eq:strong} and the selector \eqref{eq:select} with
\begin{equation}\label{eq:smallerpair}
\begin{gathered}
 t=h,\quad \ell=\ceil{10\log p},\quad H=4h,\quad N=8p,\quad
 b_C=\ceil{20\log p},\\
 U=C_H\text{ with }b_C\text{-bit addresses},\qquad V=R_{h,h,\ell}.
\end{gathered}
\end{equation}
Let $n_V=((h-1)h+1)2^\ell$ be the arity of $V$.

\begin{theorem}[A common profile with one-round inner evaluation]\label{th:smallpair}
For the parameters of \eqref{eq:smallerpair},
\begin{align}
 Q_q(f_-)=Q_q(f_+)&=\max\{\ceil{4p/q},4h\}
                  &&(1\le q\le p),\label{eq:smallprofile}\\
 T_p(f_-,g)&=\Theta(\sqrt p\log p),&
 T_p(f_+,g)&=\Theta(p).\label{eq:smallT}
\end{align}
Both fixed splits have order $p$. The two outer profiles are within
absolute constant factors of one another at every positive width.
\end{theorem}
\begin{proof}
We have $h^2\le2p$, $b_C\le21\log p$, $\ell\le11\log p$ and
$h\ge16\ell$. For the last inequality and the logarithmic comparisons
below, $\sqrt p/\log p$ is increasing for $p\ge2^{56}$ and is at least
$2^{28}/56$. Since $n_V\le4p^{11}$ and $H^2\le32p$,
$2^{b_C}\ge p^{20}\ge256n_VH^2$. Thus the ordinary path forces
$H$ rounds through width $n_V$, by Lemma~\ref{lem:path}.

For $q\ge b_C+2$ the selectors fit with the first ordinary address.
The ordinary path then takes at most $H$ rounds in total. For smaller
$q$ the cost is at most $3+H\ceil{b_C/q}\le4p/q$, since
\[
 3q+H(b_C+q)\le 3(b_C+1)+H(2b_C+1)\le4p .
\]
Indeed the last left side is at most $410\sqrt p\log p$ using
$H\le8\sqrt p$. For $V$ at any width the cost is at most
$3+h\ceil{h/q}\le 2h+2p/q\le\max\{4h,4p/q\}$.
Apply Lemma~\ref{lem:selector}. In fact the equality through $p$
continues through $n_V$. For still larger widths compute $f_-$ and
add at most two rounds to read all of $V$ and the selectors, overriding
the result when needed. Conversely $f_-$ is obtained by fixing $z=0$
in $f_+$, retaining any unused variables. This proves the all-width
comparison.

For $f_-$ after composition, compute the selectors, use eight batches
of the parity algorithm of Theorem~\ref{th:simul} when needed, and
read the ordinary addresses one bit at a time by full batches.
The parity projection there also gives the lower bound. For $f_+$
use the restriction $V\circ g$. At $r=\ceil{p/h}$ we have $k\le r\le h$
by \eqref{eq:strong} and $W\ge1024$. As $L\ge p/(4h)$ and
$r\le2p/h$, \eqref{eq:G} gives $Q_r(g)=\Theta(h)$, with a deterministic
upper bound $2h$.

For clarity, $\adv_r(g)\le p$ here. Order the at most $p$ coordinates
and partition every differing pair by its first difference. Each
resulting part of a feasible matrix is its singleton-filtered matrix
with only equal-prefix blocks retained. Such a block diagonal compression
has norm at most one, so the triangle inequality proves the claim.
Thus $w\le1+p/128\le p$, and $e^{-h/10}\le p^{-10}$. The left side of
\eqref{eq:window} is at most $2h p\sqrt{2p^{-9}}\le4p^{-3}<1/6$.
Theorem~\ref{th:forced} gives $\Omega(h^2)$ and its exact upper
algorithm costs $O(h^2)$. The other branches have already been bounded.
Finally \eqref{eq:smallprofile} dominates the restrictions used in
\eqref{eq:simS}, while $q=1$ costs $O(p)$.
\end{proof}

The same argument with a common estimate for two true answers gives
worst-case multiplicative error $\Omega(p^{1/4}/\sqrt{\log p})$ here.
Theorem~\ref{th:compact} improves this to $\Omega((p/\log p)^{1/4})$
by changing the height, bank size and outer function.
Theorem~\ref{th:pair} removes the loss for bounded inner depth.

\section{The cost of ordinary binary addresses over OR}\label{sec:or}
We return to the binary construction of Theorem~\ref{th:basic}.
Its path has $\Theta(\sqrt p)$ steps and each row has
$b=\Theta(\log p)$ independent OR outputs. Giving a whole round
to each bit takes $b$ rounds per row. We show that $\Theta(\sqrt b)$
rounds per step suffice in the high-confidence computation and are
necessary in aggregate.

\begin{theorem}[Sharp binary-address gap]\label{th:binarysharp}
For the unmodified family \eqref{eq:binary} with $g=\OR_p$,
\[
 T_p(f,g)=\Theta\big(\sqrt{p\log(2p)}\big),\qquad
 \frac{S_p(f,g)}{T_p(f,g)}
   =\Theta\left(\frac{p^{1/4}}{\sqrt{\log(2p)}}\right).
\]
The same orders hold for $p=h^2$ a power of two with $M=p^3$.
\end{theorem}

\subsection{Predicting an ordinary address}
In this section $b=b_0$ from \eqref{eq:binary}, or $b=3\log p$ on the
indicated subsequence. The lower bound uses Lemma~\ref{lem:predict}'s
method with a different observable. There is no distance guarantee
for the identity encoding. In particular a character can ask for just
one output bit, so we sum bounds over \emph{all} character weights.

\begin{lemma}\label{lem:star}
Independently in each of $b$ blocks use the zero string with probability
$1/2$ and an equiprobable singleton otherwise. After
$a\le\sqrt b/630$ width-$p$ rounds, any guess of the $b$ OR outputs
succeeds with probability at most $2^{-2b/3}$. Independent side
information is allowed.
\end{lemma}
\begin{proof}
On the input space indexed by zero and the $p$ singletons let $u$ be
the uniform unit vector on the singletons and put
\[
 B=\ket0\bra u+\ket u\bra0,\qquad
 v=(\ket0+u)/\sqrt2,\qquad
 \Lambda=\frac{I-\alpha B}{1-\alpha},\quad \alpha=63/65 .
\]
The squared coordinates of $v$ give the input law. We have $Bv=v$,
$\Lambda v=v$, $\Lambda\succeq I$ and $ZBZ=-B$ for the OR sign $Z$.
On the pair of eigenspaces at $\lambda,-\lambda$ of $B$, the norm
of $\Lambda^{-1/2}Z\Lambda^{-1/2}$ is
$(1-\alpha)/\sqrt{1-\alpha^2\lambda^2}\le1/8$.

A query sign $P$ touching $s$ positions fixes $\ket0$ and changes $u$
by a vector of norm at most $2\sqrt{s/p}$. The matrix $PBP-B$
has that vector as its only off-diagonal column and its transpose
as the corresponding row, so its norm has the same bound. It follows
that $P\Lambda P\preceq(1+63\sqrt{s/p})\Lambda$.
As $\sum_i\sqrt{s_i/p}\le\sqrt b$ by Cauchy--Schwarz, the product
observable has expectation at most $\exp(63a\sqrt b)$ by the proof
of Lemma~\ref{lem:predict}. A character of weight $m$ has correlation
at most this times $8^{-m}$. Summing the equality expansion gives
\[
 \Pr(\text{correct word})\le
 e^{63a\sqrt b}2^{-b}\sum_{m=0}^b\binom bm8^{-m}
 \le (e^{1/10}\,9/16)^b\le(5/8)^b\le2^{-2b/3},
\]
since $e^{1/10}<10/9$ and $(5/8)^3<1/4$.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{th:binarysharp}]
Fix the parity part and plant a path as in Lemma~\ref{lem:path}.
Realize each bit of each addressed row, including the terminal bit,
by the independent block distribution in Lemma~\ref{lem:star}. Place
zeros everywhere else. Use windows of
$w=1+\floor{\sqrt b/630}$ calls, exposing through layer $j$ in
window $j$. As in the proof of Theorem~\ref{th:forced}, before each
call the next exceptional address has guessing probability at most
$2^{-2b/3}$. Uniform guessing when a slot does not name the next layer
covers the still later addresses, whose probabilities are $2^{-b}$.

There is a further saving. Even when the slot specifies a hidden
exceptional row correctly, the specified raw bit is one with probability
$1/(2p)$. Indeed, for each hidden layer separately its incoming address
and the comparison state use no contents of the fresh row in that layer.
One may condition on the earlier planted data and the proposed index
for that layer, and then average its independent contents. Thus the
expected squared mass of differing tuples after summing over $p$ slots
is at most $2^{-2b/3}/2$. The full distance through $(h-1)w$ rounds is
at most
\[
           2(h-1)w\,2^{-b/3}/\sqrt2=o(1),
\]
because $2^b\ge256ph^2$ in \eqref{eq:binary}, or $2^b=p^3$ in the
second case, and $w=O(\sqrt{\log p})$. The simulated computation
never sees the final fair bit. For large $p$ its distance from the
true computation is below $1/6$, proving the lower bound
$\Omega(h\sqrt b)$.
\end{proof}

\subsection{High confidence with one query per block per round}
For the rest of the proof let $K=\ceil{\ln(12p)}$ and take $p$
sufficiently large. On a parity block of length $p$, perform the exact
searches \eqref{eq:exact} tuned to $j=1,\ldots,K$, always checking
the measured position. This costs at most $(\pi/2)\sqrt{pK}+2K$
queries. If the weight lies in this range we find a mark with certainty.
To cover weights at least $K$, use $8K$ fresh trials mixing a uniform
sample and \eqref{eq:trial} with equal probabilities and
$m=\ceil{\sqrt{p/K}}$. At weights at most $p/2$ in this range,
$m\sin(2\theta)\ge\sqrt2$ and at larger weights the sample suffices.
Thus each trial succeeds with probability at least $1/8$ and the
additional cost is at most $8K\ceil{\sqrt{p/K}}$ queries. This uses the
small-error search method of Buhrman et al.\ \cite{BCWZ}. All $p$ blocks run concurrently
in $O(\sqrt{p\log p})$ rounds, with total failure at most
$p(7/8)^{8K}\le pe^{-K}\le1/12$.

\subsection{High confidence at the width of an address row}
The upper bound in Lemma~\ref{lem:row} also follows from Higuchi's unrestricted search bound
\cite[Theorem~4]{Higuchi}. Take $N=p$, minimum positive weight one,
$W=\floor{p/b}$ and $s=\ln(12p)$. For large $p$ the three depth terms
are $1$, $\sqrt{p/W}=O(\sqrt b)$ and $\sqrt{ps}/W=O(b\sqrt{\log p/p})$.
Run $b$ searches concurrently in $bW\le p$ slots. A union bound gives
error at most $be^{-s}=b/(12p)$. Our $\Omega(h\sqrt b)$ lower bound
above concerns the whole dependent path, where future rows can be queried.

We give a shorter proof for $b=\Theta(\log p)$ using Higuchi's
interference probe \cite[Lemma~15]{Higuchi}. At small positive weights
the probe amplitude is close to a nontrivial root of unity, so a finite
geometric sum nearly cancels the amplitude of reporting zero.

\begin{lemma}[One row]\label{lem:row}
For either choice of $b$ in Theorem~\ref{th:binarysharp}, all $b$ OR
outputs of a fixed row can be computed in $O(\sqrt b)$ rounds of width
$p$ with joint error at most $b/(12p)$ for all sufficiently large $p$.
\end{lemma}
\begin{proof}
Let $r$ be the largest odd integer at most $\sqrt b$ and put
\[
            \rho=r^2/p,\qquad m=\floor{\pi/\rho+1/2}.
\]
We have $r\ge\sqrt b/3$ and may suppose $K\rho\le1/16$,
$1/\rho\le m\le4/\rho$, and $12\cdot19600 K^4 b^2\le p$, since
$b,K=O(\log p)$.

\emph{The probe.}
For one OR of weight $l$, let $u$ be the uniform initial vector and
$P$ the projector onto the marked positions. Let $A$ consist of
$(r-1)/2$ Grover iterations and put $\Pi=A^*PA$. With
$\theta=\arcsin\sqrt{l/p}$, we have $x=\ip u{\Pi u}=\sin^2(r\theta)$.
This also holds for $l=0,p$. Define
\[
 S=I+(\ii-1)\Pi,\qquad R=\ket u\bra u+\ii(I-\ket u\bra u).
\]
Both are unitary. Resolving $S u$ along $u$ and its orthogonal complement
and using $\Pi^2=\Pi$ gives the overlap
\begin{equation}\label{eq:probe}
 z=\ip u{SRSu}=[1+(\ii-1)x]^2+\ii(\ii-1)^2x(1-x)
                =1+2\ii x-(2+2\ii)x^2 .
\end{equation}
In particular $|z|\le1$ and $z=1$ at weight zero. A controlled $S$ uses
$A$, a marked phase $\ii$ by query, phase and inverse query, then $A^*$.
This is at most $r+1$ bit calls including controls via the dummy.
The probe costs at most $2(r+1)$ calls.

\emph{Coherent average.}
Prepare $m-1$ registers in the state $u$ and a uniform selector
$s\in\{0,\ldots,m-1\}$. Controlled on $s$, apply the probe to the first
$s$ registers in parallel. This can be done by computing the independent
control flags $\id[j\le s]$ reversibly, then uncomputing those flags.
Undo the known state preparations and test whether all registers have
returned to their initial values. Report absence on that event. Its
amplitude is
\begin{equation}\label{eq:geom}
                         \frac1m\sum_{s=0}^{m-1}z^s .
\end{equation}
The common selector is essential. Sampling $s$ would average
probabilities and would give no cancellation.

\emph{Small weights.}
For $1\le l\le K$ set $y=l/p$ and $a=l\rho=r^2y\le1/16$. We claim
\begin{equation}\label{eq:roundroot}
                     |z-e^{2\pi\ii l/m}|\le70a^2.
\end{equation}
Indeed $0\le\arcsin\sqrt y-\sqrt y\le y^{3/2}$, by integrating
$(1-v^2)^{-1/2}-1\le2v^2$ on $0\le v\le1/4$.
Thus $\theta\le2\sqrt y$ and
$|r^2\theta^2-a|\le3r^2y^2\le3a^2$. Also
$|\sin^2 v-v^2|\le v^4/3$, using $|v-\sin v|\le |v|^3/6$ by
integrating $1-\cos v\le v^2/2$. Consequently
$|x-a|\le(3+16/3)a^2\le9a^2$ and $x\le4a$. With
$|e^{2\ii a}-1-2\ii a|\le2a^2$ by two integrations, \eqref{eq:probe}
gives
\[
 |z-e^{2\ii a}|\le 2|x-a|+2\sqrt2\,x^2+2a^2\le68a^2 .
\]
Rounding $m$ changes the angle by at most
$2l|\pi-m\rho|/m\le l\rho/m\le a^2$, proving \eqref{eq:roundroot}.
Since $1\le l<m$, the geometric sum for $e^{2\pi\ii l/m}$ is zero.
For numbers in the closed unit disk, taking the $s$th power increases
their distance by at most a factor $s$, by telescoping. Hence
\eqref{eq:geom} has modulus at most $35m a^2\le140l^2\rho$.
The probability of absence is at most
\[
                 19600K^4 b^2/p^2\le 1/(12p).
\]

\emph{Larger weights.}
In addition run $\ceil{8/\rho}$ fresh parallel trials, each an equal
mixture of a sample and \eqref{eq:trial} with iteration count uniform
on $0,\ldots,r-1$. All candidates are verified. Each trial succeeds
with probability at least $\min\{1,l\rho\}/8$. For $l>p/2$ use the
sample. For $0<l\le p/2$ and $r\sin(2\theta)\ge1$ use
\eqref{eq:trial}. Otherwise $2\theta\le\pi/2$ and
$\sin(2\theta)\ge4\theta/\pi$ imply $\theta<\pi/(4r)$.
All angles $(2j+1)\theta$ are then below $\pi/2$. The search branch
alone has average success at least
\[
 \frac{4\theta^2}{\pi^2}\,\frac1r\sum_{j=0}^{r-1}(2j+1)^2
 =\frac{4\theta^2}{\pi^2}\frac{4r^2-1}{3}
 \ge \frac{4}{\pi^2}l\rho .
\]
Taking the mixture proves the bound. For $l\ge K$ all trials miss
with probability at most $\exp(-\min\{l,1/\rho\})\le e^{-K}$.
Report a one if either procedure reports a one. Both procedures
are exact at zero, and the two weight ranges each give error at most
$1/(12p)$.

\emph{Width accounting.}
Across all $b$ outputs the total width, even if both procedures are
allocated simultaneously, is at most
\[
 b(m-1+\ceil{8/\rho})\le13b/\rho\le117p .
\]
Split each batch into at most $117$ width-$p$ batches with no intervening
processing. This realizes the tensor product even on entangled inputs.
The depth is at most $117(2(r+1)+r)$ including erasure and candidate
checks. A union bound over the outputs proves the lemma.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:binarysharp}]
Use the serial searches in parallel on the parity blocks and
Lemma~\ref{lem:row} at each of the $h-1$ path steps. Conditional on all
earlier rows being correct, the next required row is fixed and all tests
can use fresh workspaces. Read the terminal OR exactly in one full
batch. The error is at most $1/12+(h-1)b/(12p)\le1/3$ for large $p$,
and the total depth is
$O(\sqrt{p\log p}+h\sqrt b)=O(\sqrt{p\log p})$. Together with the
lower bound and \eqref{eq:Sbasic} this proves both orders. For the
finite initial range use \eqref{eq:Tbasic} and nonconstancy, increasing
absolute constants if necessary. At $p=1$ in the second family take the address to be the empty word,
so the path consists of the terminal bit alone.
\end{proof}

\section{Monotonicity and product lower bounds}\label{sec:monotone}
The XOR in the basic example makes the two restrictions transparent.
Neither a nonmonotone outer function nor a nonmonotone inner function
is necessary. We first show this, then compare a general deterministic
lower bound with a quantum bound under an additional hypothesis on
the outer adversary.

\subsection{A monotone pair}
Fix a deterministic binary decision tree for a total Boolean function
$u$. Replace every input bit by two coordinates. Whenever the tree
visits this bit, decode $01$ as zero and $10$ as one. On $00$ return
zero immediately and on $11$ return one immediately. Write $u^\uparrow$
for the resulting function, which depends on the chosen tree.
It is total and monotone. For coordinatewise ordered inputs follow
their common execution until the first distinct pair read. Either the
smaller pair is $00$ or the larger pair is $11$, since $01$ and $10$
are incomparable. This proves the order of the answers even when
the other execution continues. On the valid slice each coordinate
is the original bit or its complement, so $Q_q(u^\uparrow)\ge Q_q(u)$
for all $q$. The fixed tree can be run with at most twice as many
deterministic bit reads.

\begin{theorem}[Monotone separation]\label{th:monotone}
For all $p\ge2^{60}$ there are monotone total Boolean functions of
polynomial arity, with at most $p$ inner bits, having
$S_p=\Theta(p)$ and $T_p=\Theta(\sqrt p\log p)$ simultaneously for
the four measures of Theorem~\ref{th:simul}.
\end{theorem}
\begin{proof}
Keep $h,b,k$ from \eqref{eq:strong} and $b_0$ from \eqref{eq:binary}.
Use $W=\floor{p/(4kh)}$, $L=kW$. Then
$p/(4kh)\ge\sqrt p/(2176\log(2p))>1025$ throughout this range,
and \eqref{eq:dparam} holds as before. In particular
$p/(8h)\le L\le p/(4h)$. Apply the two-coordinate construction to
the path-following trees for $C_h$ and $G_{h,W,b}$, taking bits in
their natural order within a step. Set
\[
 f^\uparrow=\mathsf{MAJ}_p\wedge C_h^\uparrow,\qquad
 g^\uparrow=G_{h,W,b}^\uparrow,
\]
with disjoint operands and majority threshold $a=\ceil{p/2}$.
The inner arity is $4hL\le p$. Fixing a one-input to either outer
operand exposes the other.

For majority take the incidence matrix on Hamming neighbors of weights
$a-1$ and $a$, together with its transpose in the opposite block.
The two degrees are $p-a+1$ and $a$. The norm is
$\sqrt{(p-a+1)a}\ge p/2$, attained on constant unit vectors on the
two sides. For the upper bound, a nonnegative matrix of row sums at
most $R$ and column sums at most $C$ has norm at most $\sqrt{RC}$,
by applying weighted Cauchy--Schwarz in each row and summing. Each
width-$q$ mask leaves both sums at most $q$. Theorem~\ref{th:adv}
therefore gives $Q_q(\mathsf{MAJ}_p)=\Omega(p/q)$.

For $r=\ceil{p/q}$ the product is at least a constant times
$\max\{p/q,h\}h/(1+8192h/q)$ by the two valid-slice projections and
\eqref{eq:G}. Splitting at $q=h$ as in Theorem~\ref{th:simul} gives
$\Omega(p)$. The endpoint $q=1$ costs $O(p)$ deterministically.
To evaluate the composition, run the chosen narrow trees on the
$p$ majority blocks in parallel, then use full-width inner reads for
each coordinate visited by the encoded path tree. The deterministic
depth is $O(hk+hb_0)$. Conversely the majority restriction gives
$Q_1(f^\uparrow)=\Omega(p)$ and the bank projection through the valid
slice gives $Q_1(g^\uparrow)=\Omega(hk)$. Equation~\eqref{eq:lower}
forces $\Omega(hk)$ rounds. This proves all four claims.
\end{proof}

The same monotone outer function with inner $\OR_p$ also gives an
elementary quantum disproof. Its two restrictions force
$S_p=\Omega(p^{3/4})$ as in Theorem~\ref{th:basic}. Run the verified
searches of that theorem for the majority inputs and use two full
OR reads per visited binary pointer bit. This costs
$O(\sqrt p\log(2p))$ rounds with error at most $1/3$.

\subsection{A deterministic ceiling independent of depth}
\begin{theorem}[Deterministic product bound]\label{th:det}
For nonconstant total Boolean functions,
\[
 D_p(f\circ g)=\Omega(D_p(f)D_p(g)),\qquad
 \frac{\min_{1\le q\le p}D_q(f)D_{\ceil{p/q}}(g)}
      {D_p(f\circ g)}=O(\sqrt p).
\]
\end{theorem}
\begin{proof}
Write $d=D_p(g)$, $T=D_p(f\circ g)$. Consider a restricted inner
problem of deterministic depth $d'>0$. For any prescribed batch,
some consistent reply leaves depth at least $d'-1$, since otherwise
that batch followed by optimal continuations would give a shorter tree.
An adversary can therefore preserve both possible outputs through the
first $d-1$ nonempty batches to a block. All replies depend only on the
transcript. If $d=1$ the first assertion follows by restriction.

Otherwise let $w=\floor{d/2}$ and divide the $T$ raw rounds into windows
of at most $w$ rounds. Simulate an optimal deterministic raw algorithm
on a logical input to $f$. At the start of a window read the logical
bits of all uncommitted blocks that have received at least $d-w$
nonempty batches. Commit each such block to any preimage consistent
with its transcript and the newly read bit. This is possible inductively.
At the preceding boundary an uncommitted block remaining after
commitments had at most $d-w-1$ batches, and it then received at most
$w$ more. In the first window every block starts at zero batches.

Within the window use the fixed preimages on committed blocks and
the depth-preserving replies elsewhere. Uncommitted blocks still admit
both outputs at its end. Thus even if the algorithm halts in this
window, the simulated transcript extends to a raw input realizing all
the actual logical bits. Its output must equal $f$ of that input.
The total number of commitments is at most $pT/(d-w)$, since each
charged batch uses at least one slot. Grouping logical queries at each
boundary into batches of $p$ costs in total at most
\[
                    T/(d-w)+\ceil{T/w}=O(T/d)
\]
logical rounds, using $T\ge d$ by restriction and $w\ge d/3$.
This proves the first assertion.

Sequentially, defer the logical query in each block until its
$D_1(g)$th raw query and then commit in the same manner. On some
logical input at least $D_1(f)$ commitments are necessary, so
$pT\ge D_1(f\circ g)\ge D_1(f)D_1(g)$. Multiplying the two endpoint
estimates for the deterministic split and using both product bounds
proves the second assertion.
\end{proof}
\subsection{The sharp deterministic gap for a one-round inner function}
\label{sec:detsharp}
The logarithm in Theorem~\ref{th:simul} comes from reading addresses.
To show that deterministic computation cannot avoid this loss, we
exploit lookahead twice. We query a whole subtree inside one block,
then apply the same idea to the logical queries that a simulation
may need during a window.

\begin{theorem}\label{th:detsharp}
Write $S_p^D,T_p^D$ for the two costs in \eqref{eq:ST} with $D$ in
place of $Q$. Over nonconstant total Boolean functions with $D_p(g)=1$,
\[
       \sup_{f,g}\frac{S_p^D(f,g)}{T_p^D(f,g)}
             =\Theta\!\left(\frac{\sqrt p}{\log(2p)}\right).
\]
The same order holds if both functions must be monotone and $g$ has
at most $p$ variables. In particular this is the largest order of a
gap attainable by one such pair simultaneously in the four models of
Theorem~\ref{th:simul}.
\end{theorem}
\begin{proof}
The lower bounds are Theorems~\ref{th:simul} and~\ref{th:monotone}.
We prove the upper bound for sufficiently large $p$. Put
\[
 T=T_p^D(f,g),\qquad a=D_1(g)\le p,\qquad d=D_a(g),\qquad
 L=\log p,\qquad z=\sqrt p/L .
\]
We will use the elementary simulation
\begin{equation}\label{eq:look}
     D_r(g)\le\ceil{a/\floor{\log(r+1)}} .
\end{equation}
Query all nodes in the next $\floor{\log(r+1)}$ levels of a binary
decision tree at once. There are at most $r$ nodes.

\emph{Two preliminary bounds.}
The split at one and $pT\ge D_1(f)a$ give $S_p^D/T\le p/a$.
Also $S_p^D/T\le4d$. Indeed, on each block defer commitment until
the batch that brings its cumulative number of slots to at least $a$.
Before that batch answer by the sequential adversary in
Theorem~\ref{th:det}, serializing the prescribed slots. The earlier
transcript determines which blocks cross the threshold. Read their logical bits,
fix consistent preimages and answer the batch. At outer width
$q_0=\ceil{p/a}$ the total cost is at most $T+pT/(a q_0)\le2T$.
The inner width $\ceil{p/q_0}$ is at least $a/2$.

Thus we may assume $a\le\sqrt p L$ and $d>100z$. In particular
$\log a\ge L/3$ for large $p$ and \eqref{eq:look} gives
$d\le 4a/L+1$. Hence $a\ge\sqrt p$ and $adL/p>100$.
Put
\[
 k=\floor{\frac{L}{64}\min\{1,ad/p\}},\qquad
 q=\ceil{pk/d}.
\]
Then $1\le k\le d/4$, $q\le p$ and $q\ge \sqrt p/L$.

\emph{Simulating a window.}
Partition the raw computation into windows of at most $k$ rounds.
Maintain on each uncommitted block the sum $b$ of
$\ceil{s/a}$ over past batches putting $s$ slots there. The adversary
for width $a$ keeps residual depth at least $d-b$ by answering a
batch in groups of size at most $a$. At the beginning of a window
commit every remaining block with $b\ge d/2$. During the window,
commit a block just before answering any batch that would bring
$b$ to at least $d$. Thus before every commitment both answers are
possible. Fix all choices of adversarial replies and of consistent
preimages deterministically. As in Theorem~\ref{th:det}, each
completed transcript is consistent with the given logical input.

Across the computation the sum of all charges is at most $pT$, since
$\ceil{s/a}\le s$ for integral $s\ge0$. The commitments at window
boundaries therefore require at most $2pT/d$ logical bits in total.
For a commitment \emph{inside} a window the new charge in that window,
including the triggering batch, exceeds $d/2$. These batches charge
at most $k$ plus their number of slots divided by $a$, so this block
uses at least $ad/4$ slots in the window. Along any branch the number
of these logical queries is at most
\[
                      4pk/(ad)\le L/16 .
\]
After the boundary answers are known, unroll the simulation for
\emph{both} answers at each such query, ordering simultaneous
commitments arbitrarily. All other operations are determined by the
transcript. Each branch can be completed to a legal input since $f$ is total
and the uncommitted blocks admit either output.
The resulting binary tree has fewer than $2^{L/16}$
internal nodes, so all these logical queries fit in one width-$q$
round. This argument bounds the depth on each branch before counting
the union of its possible queries with those on other branches.

If $T\ge k$, rounding the boundary costs up once per window and
including the tree queries gives
\[
        D_q(f)\le 2pT/(dq)+2\ceil{T/k}=O(T/k).
\]
The inner width $r=\ceil{p/q}$ is at least $d/(2k)$ since
$q\le 2pk/d$. Thus $r\ge 50\sqrt p/L^2$ and $\log r=\Omega(L)$.
By \eqref{eq:look} and $k\ge (L/128)\min\{1,ad/p\}$,
\[
 \frac{S_p^D}{T}=O\!\left(\frac{a}{kL}\right)
   =O\!\left(\max\left\{\frac{a}{L^2},\frac{p}{dL^2}\right\}\right)
   =O(z).
\]
If $T<k$, there is only one window and no initial commitment.
The entire outer computation fits in one round of width
$q'=\ceil{2^{L/16}}$. A width-$p$ algorithm for $g$ takes at most
$q'$ rounds at width $\ceil{p/q'}$, so $S_p^D\le q'=O(z)$.
This proves the bound also for short computations. Bounded values
of $p$ are covered by Theorem~\ref{th:det} after changing the constant.
\end{proof}

The deterministic conjecture in the full text of
\cite[Conjecture~68]{CGV} indexes the split by the inner width
$1\le r\le M$, where $M$ is the inner arity. In our examples $M\le p$.
For such $r$, put $q=\ceil{p/r}$. Then $\ceil{p/q}\ge r/2$, so
$D_q(f)D_r(g)\ge S_p^D/2$ by serialization into two batches.
Thus the examples refute that formulation as well.

Both simulations use a classical transcript. Measuring which blocks
occur in a quantum batch could disturb later interference.

\subsection{A quantum criterion using nearby input pairs}
\begin{proposition}\label{prop:nearby}
Suppose a nonnegative feasible outer adversary $A$ at width $p$ has
$\norm A\ge c Q_p(f)$ and is supported on pairs differing in at most
$k$ coordinates. For any nonconstant Boolean inner function $g$,
\[
 Q_p(f\circ g)=\Omega\big(Q_p(f)Q_p(g)/k\big)
\]
with a constant depending only on $c$. For constant $k$ this implies
$S_p/T_p=O(\sqrt p)$ with no depth condition on $g$.
\end{proposition}
\begin{proof}
Use \eqref{eq:lift} with the inner adversary normalized at width $p$.
For a raw batch, retain only the entries agreeing on that batch.
This operation, called pinching here, is averaging sign conjugations
as in \eqref{eq:pinch}. On a rectangular factor use the corresponding
left and right signs, so the operation still contracts the norm.
It leaves identity factors unchanged. In an opposite-symbol factor
it replaces the original contraction by one at distance at most
$1/\adv_p(g)$, by the inner mask for the selected positions.

In a given pair of logical fibers, telescope the difference of the
two tensor products. At most $k$ factors change on the support of $A$,
and none change when the logical inputs agree on the set $I$ of
touched blocks. Thus the scalar matrix of block norms of the difference
is entrywise bounded by
$(k/\adv_p(g))(A\odot\Delta_I)$. An operator matrix is bounded in
norm by the matrix of its block norms, by applying the latter to the
vector of component norms. Entrywise domination preserves this bound
for nonnegative matrices by taking absolute values of test vectors.
Since $|I|\le p$, the raw masked norm is at most $k/\adv_p(g)$.
Rescaling and applying Theorem~\ref{th:adv} proves the product bound.
Combine it with \eqref{eq:lower} and the two endpoint splits.
\end{proof}

Parity and majority satisfy the criterion with $k=1$. For parity the
cube adjacency has norm the arity by regularity and a width-$p$ mask
leaves degree at most $p$. For majority use the incidence calculation
above. These bounds match the read-all upper bound within constants
when the arity is at least $p$, and a single edge suffices otherwise.
Taking entrywise magnitudes of an arbitrary signed adversary need not
preserve the mask bounds, which explains the sign hypothesis.

\section{Extremal gaps for a fixed inner function}\label{sec:fixed}

So far both functions could vary when maximizing the gap. We now
fix the inner function and optimize only over the outer function.
Write
\[
   \mathcal R_p(g)=\sup_f S_p(f,g)/T_p(f,g),
\]
where $g$ is nonconstant and total and the supremum is over
nonconstant total Boolean outer functions. When $Q_p(g)$ is bounded,
one more entry of the inner profile, at a width determined by its
sequential cost, governs this supremum.

\begin{theorem}[Fixed inner function]\label{th:fixed}
Let $b=Q_p(g)$, $a=\min\{p,Q_1(g)\}$ and $x=\ceil{Q_1(g)/b}$.
With absolute constants,
\begin{equation}\label{eq:fixed}
            c\,Q_x(g)/b\le \mathcal R_p(g)\le C\,Q_a(g).
\end{equation}
A monotone outer function of polynomial arity in $p$ attains the
lower bound. If $b\le K$ the answer is $\Theta_K(Q_a(g))$. When
the entire block fits in a round we have $a=Q_1(g)$ and $b=1$.
\end{theorem}

For the upper bound choose $t=\ceil{p/a}$ and $r=\ceil{p/t}$.
We have $a/2\le r\le a$ by $p/a\le t\le 2p/a$, and $tQ_1(g)\ge p$.
Proposition~\ref{prop:moderate} gives $T_p\ge c' Q_t(f)$,
while this split costs at most $2Q_t(f)Q_a(g)$.
For the reverse direction we first make a prescribed width $t$
optimal up to a constant. The outer function combines $pt$ independent
bits with $p$ dependent steps. The two costs cross when $q=t$.

\begin{lemma}\label{lem:tune}
Suppose $1\le t\le p$ and $Q_q(f)\asymp p\max\{1,t/q\}$ for
$1\le q\le p$. For $r=\ceil{p/t}$ one has
\begin{equation}\label{eq:tune}
                      S_p(f,g)\asymp p Q_r(g).
\end{equation}
For $p\ge2^{30}$ every such $t$ admits a monotone outer function of
polynomial arity with this profile and
\begin{equation}\label{eq:cheap}
 c'\max\{p,t Q_1(g)\}\le T_p(f,g)
                   \le C'\big(p Q_p(g)+t Q_1(g)\big).
\end{equation}
\end{lemma}
\begin{proof}
Use $q=t$ for the upper bound in \eqref{eq:tune}. For $q\ge t$ the
inner cost is at least $Q_r(g)$. For $q<t$ a batch of width
$\ceil{p/q}$ can be divided into $\ceil{t/q}$ batches of width $r$,
since the latter have at least $p/q$ slots in total. Thus the inner
cost is at least $Q_r(g)q/(2t)$. The lower bound in \eqref{eq:cheap}
follows from \eqref{eq:lower}.

Take the AND of majority on $pt$ bits with the monotone extension
of $P_{p,12}$ from \secref{sec:monotone}, using $h$ from
\eqref{eq:sharp}. Specify the tree by reading a whole visited pointer
row in a fixed order before testing its Walsh encoding. A pair $00$
or $11$ terminates the computation when first read, as in the definition
of the extension. With only valid pairs, a malformed row returns zero.
The valid slice and $h^{12}\ge256p^3$ force at least $p$ rounds at
every width through $p$. The majority restriction costs
$\Omega(pt/q)$ by the incidence argument of Theorem~\ref{th:monotone}.

We claim that the extended path still costs $O(p)$ serial quantum
queries. Tentatively decode the successors using the first bit of
each pair. On the visited rows, call a position bad if its pair is
invalid or its first bit disagrees with the proposed encoding.
Until the first invalid pair or malformed row, decoding is exact.
That first defective row, if present, must contain a bad position
for every measurement outcome. Thus finding the first row with a bad
position suffices. Read that entire row in tree order to determine the
output. If there is no such row, read the terminal pair.

For detail, test the whole list of $n=12h(p-1)$ positions for a bad
one, then repeatedly test the left half of the current interval,
retaining that half on success and the other half on failure.
Use $O(j+1)$ fresh verified trials of \eqref{eq:trial} at level $j$
starting at zero, for conditional error at most $2^{-j-5}$ along a
correct execution. Pad to a power of two. The sum of query costs is
$O(\sqrt n\sum_{j\ge0}(j+1)2^{-j/2})=O(\sqrt n)$, and the sum of
errors is below $1/3$. Together with decoding and the final read this
proves the claim. Computing majority by reading all its bits now
gives the required outer profile.

In the composition, Theorem~\ref{th:direct} computes majority in
$O(tQ_1(g))$ rounds. For the extended path use
Theorem~\ref{th:upperall} at outer width one, at cost $O(p Q_p(g))$.
Constant repetition on each operand suffices.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:fixed}]
Serialization gives $Q_1(g)\le pb$, so $1\le x\le a$. Set
$t=\ceil{p/x}$. Then $tQ_1(g)\le2pb$ and $\ceil{p/t}\le x$.
Lemma~\ref{lem:tune} gives split cost $\Omega(pQ_x(g))$ at depth
$O(pb)$. For the finitely many smaller widths take the identity
outer function, since $Q_x(g)\le pb$. Finally $Q_x(g)\ge Q_a(g)$.
\end{proof}

\paragraph{Why bounded inner depth matters.}
When $b$ grows, neither $Q_a(g)/b$ nor $Q_x(g)/b$ gives a general
upper bound up to a constant. For $p\ge2^{30}$ let
\[
           g=\PAR_p\vee P_{h,12},\qquad f=\OR_p
\]
on disjoint inputs with $h$ as in \eqref{eq:sharp}. The restrictions
and Lemma~\ref{lem:validated} give
$Q_s(g)\asymp\max\{p/s,h\}$ for $s\le p$. Thus $a\asymp p$ and
$b\asymp h$. Both $Q_a(g)$ and $Q_x(g)$ have order $b$.
Yet the split cost is
\[
    S_p(f,g)\asymp\min_{1\le q\le p}\sqrt{p/q}\max\{q,h\}
                   \asymp p^{3/4},
\]
by balancing at $q=h$. In the composition take the OR of the parity
answers separately from the OR of the path answers. The former costs
$O(\sqrt p)$ by the split at one, the latter $O(h)$ by the split at
$p$, both by Theorem~\ref{th:upperall}. A constant number of repetitions
suffices for their union. Restriction to $g$ gives the reverse bound,
so $T_p(f,g)\asymp\sqrt p$ and the ratio grows as $p^{1/4}$.

\subsection{Exact profiles without unused variables}
The two functions in \eqref{eq:select} have the same declared arity
because one of them ignores an entire branch. We now use that branch
to address a data bit. This makes every variable relevant while
leaving the inexpensive composition affordable. We vary the row
length of the expensive branch to treat several inner functions at once.

\begin{theorem}\label{th:relevant}
Let $p\ge2^{30}$, let $d,h$ be as in \eqref{eq:sharp}, and let
$\lambda=2^{\floor{d/2}}$. For any integer
$\max\{192d,\lambda\}\le t\le p$ there are total Boolean
$A_-,A_+$ of the same polynomial arity in $p$, with every variable
relevant in each function, such that
\begin{equation}\label{eq:relevant}
   Q_q(A_-)=Q_q(A_+)=\max\{\ceil{2048pt/q},4p\}
                        \qquad(1\le q\le p).
\end{equation}
For every nonconstant total Boolean $g$, writing $r=\ceil{p/t}$,
both split costs have order $pQ_r(g)$ and $A_-$ satisfies
\eqref{eq:cheap}. If $Q_p(g)\le K$ for a fixed $K$, then
\[
                 T_p(A_+,g)=\Theta_K(p Q_r(g)).
\]
\end{theorem}
\begin{proof}
Use the selectors of \eqref{eq:select} with $N=4096pt$.
Take $U$ to be a validated path of height $4p$ with $64$ Walsh words
of length $\lambda$ per row, and $V=R_{p,t,12d}$. Delete all but
row zero of the first layer of both paths. This does not affect any
query bound since deleted bits were unused and may be simulated by
zeros. Choose the matrix of $V$ with no zero column, replacing zero
columns by arbitrary nonzero columns in Lemma~\ref{lem:matrix}.
This cannot decrease a character weight.

Keep $A_+$ as in \eqref{eq:select}. For $A_-$ replace the last branch
by an address function $W$ on precisely the variables of $V$.
Their number is
\[
           n_V=t+((p-2)t+1)h^{12}\le h^{16}.
\]
Take $l=\ceil{\log n_V}\le16d$ address bits followed by $n_V-l$
data bits indexed from zero. An out-of-range address selects the data bit of index one. Every data bit is accessible, and flipping any address bit
at address zero changes the selected index. For $U$ and $V$ every
retained row can be reached by setting earlier rows, by valid
encoding or by surjectivity of the linear map. Flipping any bit of
a valid pointer word in $U$ invalidates it, since Walsh distance
is $\lambda/2>1$. In $V$ it changes the successor, whose two possible
continuations can be assigned distinct final bits. Terminal bits,
parity bits and both selectors are relevant by their respective
restrictions. This proves the arity assertion.

Since $\lambda^{64}\ge h^{28}\ge256p(4p)^2$, the common path forces
$4p$ rounds. For $q\ge64\lambda+2$ read its first row together with
both selectors. For smaller $q$ its cost including selectors is at
most $3+4p\ceil{64\lambda/q}$, which fits the parity budget since
\[
        3q+4p(64\lambda+q)\le 2048pt .
\]
The two alternative branches each cost at most $3+p\ceil{t/q}$
including selectors, since $l\le t$. This is at most
$3+p+pt/q\le\max\{4p,2048pt/q\}$. The proof of
Lemma~\ref{lem:selector} now gives \eqref{eq:relevant}. That proof
uses only the common restrictions and exact strategies on all
nonparity branches.

Apply Lemma~\ref{lem:tune} for the split and the lower bound in
\eqref{eq:cheap}. For $A_-$ the selectors, $U$ and $W$ together
require $O(p)$ serial queries before composition by
Lemma~\ref{lem:validated}. Use Theorem~\ref{th:upperall} at width
one for each and Theorem~\ref{th:direct} for parity, reducing the
error on each result by constant repetition. This proves the upper
bound in \eqref{eq:cheap}.

For $A_+$ the common split gives the upper bound. Restrict to
$V\circ g$. Since $Q_r(g)\le tK$, the window length in
Theorem~\ref{th:forced} is $O_K(p)$. Also $e^{-t/10}\le h^{-12}$.
Thus the left side of \eqref{eq:window} is
$O_K(p^2\sqrt p/h^6)=O_K(p^{-1/2})$. The lower bound follows
for sufficiently large $p$ depending only on $K$. For smaller $p$
use $T_p\ge4p$ and $Q_r(g)\le Kp$.
\end{proof}

With $g=J$ and $t=h$, the costs of $A_-$ and $A_+$ are
$\Theta(p)$ and $\Theta(p^{3/2})$ by \eqref{eq:J}.
Thus excluding all dummy variables preserves the sharp profile
obstruction of Corollary~\ref{cor:exponent}.

\subsection{Search blocks of every length}
\begin{theorem}\label{th:sharpallor}
For all positive integers $m,p$, put $u=\min\{m,p\}$. Then
\[
 \mathcal R_p(\OR_m)=\Theta(u^{1/4}).
\]
This order holds even for monotone outer functions. With the inner
function fixed to $\OR_m$, the optimal worst-case multiplicative
error of a profile estimate is $\Theta(u^{1/8})$, even given the
outer arity and restricted to outer functions with every variable
relevant. The same assertions hold for AND.
\end{theorem}
\begin{proof}
Theorem~\ref{th:allOR} gives the upper bound on the gap. Together
with Theorem~\ref{th:upperall} it gives the estimate $S_p/u^{1/8}$.
Take $p\ge2^{30}$, $t=\ceil{p/\sqrt u}$, $r=\ceil{p/t}$ and
$B=\max\{1,\sqrt{m/p}\}$. Then $t\ge\sqrt p>h/2$, so
Theorem~\ref{th:relevant} applies. Since $r\asymp\sqrt u$,
the search bounds of \secref{sec:basic} give
\[
  Q_p(\OR_m)\asymp B,\qquad tQ_1(\OR_m)\asymp p B,
       \qquad Q_r(\OR_m)\asymp B u^{1/4}.
\]
Thus $x\asymp\sqrt u$ in Theorem~\ref{th:fixed}, which gives the
monotone example even for $m>p$. The functions of
Theorem~\ref{th:relevant} have common split cost
$\Theta(p B u^{1/4})$, and $T_p(A_-,\OR_m)=\Theta(p B)$.
It remains to prove the matching larger depth for $A_+$ uniformly
in $m$. When $m$ is arbitrarily large, the window in
\eqref{eq:window} could be too long for that estimate.

Use the restriction to $V$ and plant the zero-or-singleton distribution
of Lemma~\ref{lem:star} with length $m$ in each addressed block,
including the terminal block. Use zero background. On one star use the
observable $2I-B_{\rm star}$, where $B_{\rm star}$ is the normalized
star in that lemma. A sign on $s_i$ positions changes the observable
in norm by at most $2\sqrt{s_i/m}$. Hence the proof of
Lemma~\ref{lem:predict} bounds the correlation with a character on
$j$ outputs after $a'$ batches by
\[
            \exp(2a'\sqrt{tp/m})\,3^{-j/2},
\]
since $\sum_i\sqrt{s_i/m}\le\sqrt{tp/m}$. Take windows of length
$w=1+\floor{\sqrt{mt/p}/64}$. Before each call in a window,
$a'\le w-1$, so the exponent is at most $t/32$.
Every nontrivial character of the next address has $j\ge t/4$.
As in \eqref{eq:guess}, the probability of predicting the entire
address is at most
$h^{-12}+e^{-t/10}\le2h^{-12}$.

Conditional on naming a hidden planted row, a slot still sees a one
with probability only $1/(2m)$, since that row's contents are fresh
given its location and the comparison state. Apply the same argument
separately to each possible hidden layer as in
Theorem~\ref{th:binarysharp}. The hybrid distance is at most
\[
  2(p-1)w\sqrt{p/m}\,h^{-6}
     \le 2p\big(\sqrt{p/m}+\sqrt t/64\big)h^{-6}<1/6.
\]
Therefore the depth exceeds $(p-1)w=\Omega(p B u^{1/4})$.
The two equal profiles force error $\Omega(u^{1/8})$.
For smaller $p$, the identity outer function and the trivial error
lower bound one suffice uniformly in $m$. Passing to
$f^*(x)=1-f(\id-x)$ preserves monotonicity, relevance and every
depth, and transfers both comparisons to AND.
\end{proof}

\subsection{A sharp bound when a sequential decision tree is competitive}
Reading a whole decision subtree in one batch improves the quantum
comparison when a classical tree witnesses the sequential cost.
Here the two different logarithmic losses can be separated.

\begin{theorem}\label{th:compact}
Fix $K\ge32$. Over nonconstant total Boolean pairs with inner arity
at most $p$ and $D_1(g)\le KQ_1(g)$, we have
\[
  \sup_{f,g} S_p/T_p=\Theta_K\!\left(\sqrt{p/\log(2p)}\right),
  \qquad
  \inf_E\sup_{f,g}\max\{E/T_p,T_p/E\}
     =\Theta_K\!\left((p/\log(2p))^{1/4}\right).
\]
The gap is attained with both functions monotone. The estimation
lower bound allows knowledge of the inner function and both arities,
with all outer variables relevant.
\end{theorem}
\begin{proof}
Set $a=Q_1(g)\le p$. By Theorem~\ref{th:fixed}, \eqref{eq:look}
and the read-all algorithm, the gap is at most a constant times
\[
 Q_a(g)\le\min\left\{\ceil{Ka/\floor{\log(a+1)}},\ceil{p/a}\right\}.
\]
The first bound suffices for $a\le\sqrt{p\log(2p)}$ (use $a$ itself
if $a<p^{1/4}$), and the second suffices above this point. Taking
the geometric mean of the resulting lower bound on $T_p$ and
Theorem~\ref{th:upperall} gives the estimation upper bound.

For sufficiently large $p$ retain $b=\ceil{16\log(2p)}$ and $k=16b$
but rebalance the dense tables. Set
\[
      s=\floor{\sqrt{p/(4k)}},\qquad g=G_{s,s,b}^{\uparrow}.
\]
Here both the height and the bank size are $s$. We have $s\ge1024$,
$16s(2s)^{12}\le2^b$ and $4ks^2\le p<4k(s+1)^2$.
The valid slice and the path-following tree give
$sk/8\le Q_1(g)\le D_1(g)\le4sk$, by Theorem~\ref{th:G}.
At $r=\ceil{p/s}=\Theta(ks)$ that theorem gives $Q_r(g)=\Theta(s)$.
The lower bound uses $s/(1+512r/(ks))$, and the upper bound reads
the whole input. Apply Lemma~\ref{lem:tune} and
Theorem~\ref{th:relevant} with $t=s$, which exceeds both $192d$ and
$2^{\floor{d/2}}$ for all sufficiently large $p$. Since $sQ_1(g)=\Theta(p)$
and $Q_p(g)=1$, the monotone example and $A_-$ have depth $\Theta(p)$
and split cost $\Theta(ps)$. The matching $A_+$ has depth $\Theta(ps)$.
This gives both lower bounds. Bounded widths are covered by identity
functions.
\end{proof}

The restriction on sequential costs is needed in the upper-bound
argument. Without it we can still reduce both extremal problems
to the same question about a single function.

\begin{corollary}\label{cor:compact}
Let $g$ range over nonconstant total Boolean functions on at most $p$
bits and put $M(p)=\max_g Q_{Q_1(g)}(g)$. In this class the worst gap
is $\Theta(M(p))$ and the optimal profile error is $\Theta(\sqrt{M(p)})$,
even given both arities and $g$ and requiring every outer variable
to be relevant. We have
\[
             c\sqrt{p/\log(2p)}\le M(p)\le C\sqrt p .
\]
\end{corollary}
\begin{proof}
Theorem~\ref{th:fixed} gives the gap for unrestricted outer functions,
and Theorems~\ref{th:compact} and~\ref{th:all} give the displayed bounds.
The estimate $S_p/\sqrt{M(p)}$ suffices by Theorem~\ref{th:upperall}.
Take a maximizing $g$, set $a=Q_1(g)$ and $t=\ceil{p/a}$. Reading
the whole input gives $t\ge M(p)$, so Theorem~\ref{th:relevant}
applies for all sufficiently large $p$. Its inner width $r$ lies
between $a/2$ and $a$, hence $Q_r(g)\asymp M(p)$. Since $ta\le2p$
and $Q_p(g)=1$, the two depths are $\Theta(p)$ and $\Theta(pM(p))$
at common split cost $\Theta(pM(p))$. This gives both lower bounds
with all variables of each outer function relevant. Identity functions
cover the remaining widths.
\end{proof}

\clearpage
\appendix
\section{A second certificate for the binary path}\label{sec:cert}
For large tables Lemma~\ref{lem:path} gives a sharp integer bound.
Here we sum the nested prefix projections $E_j$ to obtain an adversary
of norm $h$. Their mutually orthogonal increments $D_j$ control the
effect of one batch.

\begin{proposition}\label{prop:prefix}
For the ordinary path of \secref{sec:basic}, of height $h$ with $M$ rows,
\[
                   \adv_q(C_h)\ge\frac{h}{4+4h\sqrt{q/M}} .
\]
\end{proposition}
\begin{proof}
Restrict to the planted paths of Lemma~\ref{lem:path} with zero
background. On each output side use the same index
$a=(a_1,\ldots,a_{h-1})$. Distinct paths give distinct inputs since
the first differing successor is read from a common predecessor.
Let $E_j$ average the suffix after the first $j$ symbols, for
$0\le j<h$. Its entries are $M^{-(h-1-j)}$ on equal prefixes and zero
elsewhere. These are orthogonal projections onto nested spaces.
Use $K=\sum_{j=0}^{h-1}E_j$ as the cross block. It has norm $h$,
attained on the constant vector.

For a parity sign on at most $q$ raw positions let $U_0,U_1$ be its
two diagonal restrictions. We bound $U_0K-KU_1$. The last summand
$E_{h-1}=I$ costs at most two. For $j<h-1$ take the sign $P_j$
through layer $j+1$, common to both outputs. For $b=0,1$,
\[
                    \norm{(U_b-P_j)E_j}\le2\sqrt{q/M}.
\]
Indeed $E_jv$ is constant on each suffix fiber. Every selected
position in a later layer names the planted row on at most a $1/M$
fraction of that fiber. Take a union bound on the squared mass and
use that signs differ by at most two. Adjunction gives the same
estimate in reverse order.

Put $D_j=E_j-E_{j-1}$ with $E_{-1}=0$. These are mutually orthogonal
projections. Multiplication by $P_j$ sends the range of $E_j$ into
that of $E_{j+1}$, so
$P_jE_j-E_jP_j=D_{j+1}P_jE_j-(D_{j+1}P_jE_j)^*$.
Let $L_j$ be the event that a queried position in layer $j+1$ names
row $a_j$, with $a_0=0$. Outside $L_j$ the truncated sign depends
only on the first $j$ symbols, and $L_j$ itself is determined by them.
Hence $D_{j+1}P_jE_j=D_{j+1}P_j\id_{L_j}E_j$.

Write $q_i$ for the number of selected positions in layer $i$.
Decomposing $E_jv=D_jv+E_{j-1}v$ in the direct sum over $j$ gives
\[
 \left(\sum_{j<h-1}\norm{\id_{L_j}E_jv}^2\right)^{1/2}
 \le\left(\sum_{j<h-1}\norm{D_jv}^2\right)^{1/2}
  +\left(\sum_{1\le j<h-1}\frac{q_{j+1}}M\norm{E_{j-1}v}^2\right)^{1/2}
 \le(1+\sqrt{q/M})\norm v .
\]
The second term uses the uniform next symbol after averaging by
$E_{j-1}$. Orthogonality of the ranges of $D_{j+1}$ bounds the norm
of the sum of the forward terms by $1+\sqrt{q/M}$. Including their
adjoints and the preceding errors yields
\[
 \norm{U_0K-KU_1}\le 2+4(h-1)\sqrt{q/M}+2(1+\sqrt{q/M})
                      \le4+4h\sqrt{q/M}.
\]
Multiply on the right by $U_1$ and average over subsets of a fixed
batch as in \eqref{eq:pinch}. This bounds every masked norm.
Rescale and extend by zero to the full domain.
\end{proof}

\clearpage
\section{Scope of verification}\label{sec:checks}

\paragraph{Finite calculations.}
The accompanying program uses integer and rational arithmetic for its
tests. It verifies filtered cube, star and product-of-star matrices
by positive row scaling and eigenvectors. For the path matrices of
Appendix~\ref{sec:cert} it tests the squared norm inequality on a grid
of step $1/16$ by integer Schur complements. It also checks conditional
hidden-row counts, search probabilities, Walsh and parity identities,
and selected width and error budgets. The tests of \eqref{eq:probe}
and \eqref{eq:resolvent} use complex rationals. The latter and the
checks of \eqref{eq:scalemass} concern scalar identities. Further
checks compute the first ten centered moments in Lemma~\ref{lem:phaseprobe}
by falling factorials and minimize the number of slots for small
window charges in Theorem~\ref{th:detsharp}. The tests of
\secref{sec:fixed} include both rounding thresholds and search blocks
much longer than the batch width.

The small Fourier example separates reversibility, degree and retained
mass. It uses three banks of two bits, a cutoff of one coordinate
and a singleton hit fraction of $1/2$. At that size the theoretical
cutoff $L/256$ would allow only the empty set. The example does not
instantiate Lemma~\ref{lem:sampling}. The general operator estimates,
the constructions at unbounded widths and the optimality claims are
analytic. The program is unnecessary for the proofs.

\paragraph{Formal scope.}
A separate Lean~4 development proves an unbounded ratio in a finite
real Gram-matrix model with subset XOR queries. Its outer function
combines parity with a binary path and its inner function is another
binary path, readable in one round. For every pair of integers $C,N>0$
it gives a width $p>N$ and nonconstant total functions with
$S_p>C T_p>0$. The bridge to the usual complex query model is
analytic. Split amplitudes into real and imaginary parts, extend
a Gram-preserving map on the span to an isometry with extra workspace,
and route the selected indices reversibly. Repeated indices in an
XOR batch reduce to a single occurrence by an invertible change of
basis on the answer bits. The development does not formalize this
model equivalence, the sharp rate, the identical-profile constructions,
the general composition inequalities or the fixed-inner and
deterministic extremal results.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript preparation and editing.

\end{document}